\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage{iftex}
\ifPDFTeX\usepackage[utf8]{inputenc}\fi
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,mathtools,mathrsfs}
\usepackage{booktabs,array,microtype}
\usepackage[a4paper,left=28mm,right=28mm,top=27mm,bottom=28mm,headheight=14pt]{geometry}
\usepackage[dvipsnames]{xcolor}
\definecolor{citeblue}{RGB}{0,62,168}
\definecolor{linkred}{RGB}{168,24,36}
\definecolor{urlgreen}{RGB}{0,104,74}
\usepackage[colorlinks=true,citecolor=citeblue,linkcolor=linkred,urlcolor=urlgreen,
 bookmarksnumbered=true,pdflang={en},
 pdftitle={Lower densities for Bernoulli residues and Fermat quotients with moving targets},
  pdfauthor={Santiago Pineda Montoya},pdfkeywords={Bernoulli numbers, Fermat quotients, determinants, prime densities, rational targets}]{hyperref}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{doi:\nolinkurl{#1}}}
\allowdisplaybreaks[2]
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{introtheorem}{Theorem}

\newtheorem{introcorollary}[introtheorem]{Corollary}

\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\Z}{\mathbb Z}
\newcommand{\Zp}{\mathbb Z_p}
\newcommand{\vp}{v_p}
\theoremstyle{definition}

\usepackage{tikz}
\usetikzlibrary{arrows.meta,positioning,calc}
\begin{document}

\title[Densities for Bernoulli residues and Fermat quotients]{Lower densities for Bernoulli residues\\ and Fermat quotients with moving targets}
\author{Santiago Pineda Montoya}
\address{Independent Researcher, Medell\'in, Colombia}
\date{December 27, 2026}
\begin{abstract}
For each cutoff we compare the residues of $B_{p-3}$ or
the Fermat quotient $q_p(2)$ with a single rational number of
logarithmic height $o(X)$. The lower relative proportions of
defined disagreements exceed $0.29463231208360215$ and $0.23158$,
respectively. For the zero Fermat target we obtain lower bounds
$0.33676769703892715$ in natural density and $0.47458264893787679$
with weight $(\log p)/p$. A rational correction to the evaluation
matrix and a difference equation control the rank at all scales.
We refine the numerical certificates for Ogarko's inequalities
using overlapping dilations and an estimate for the omitted
integral. We also determine sharp terminal-interval bounds within
specified comparison classes.
\end{abstract}
\maketitle
\setcounter{tocdepth}{1}
{\small\tableofcontents}

\section{Introduction}\label{sec:start}

Write $\pi(X)$ for the number of primes at most $X$.
The Bernoulli numbers $B_j$ are defined by
$z/(e^z-1)=\sum_{j\ge0}B_jz^j/j!$.
For each prime $p>5$ consider the two elements of $\mathbb F_p$
\[
        b_p=B_{p-3}\bmod p,\qquad
        f_p=q_p(2)=\frac{2^{p-1}-1}{p}\bmod p .
\]
The first expression is defined by reduction at $p$, justified
by the power series in Section~\ref{sec:densitytargets}.
For $c=h/k$ in lowest terms, $k>0$, write
$H(c)=\log(2+|h|+k)$. We count a prime as a match only if $p\nmid k$
and the residue equals $h/k\bmod p$. An exception is a defined
comparison which is not a match. Denominators are treated separately.

\begin{introtheorem}\label{th:main}
Choose one of the sequences $\xi_p=b_p$ or $\xi_p=f_p$.
For each $X$ let $c_X=h_X/k_X$ be a single rational number for
all primes $p\le X$, with $H(c_X)=o(X)$. Put
\[
 E(X,c_X)=\#\{5<p\le X:p\text{ prime},\
       p\nmid k_X,\ k_X\xi_p\ne h_X\text{ in }\mathbb F_p\}.
\]
The following strict bounds hold separately:
\[
 \liminf_{X\to\infty}\frac{E(X,c_X)}{\pi(X)}>
 \begin{cases}
     1367/5000 &\text{for } b_p,\\
     23158/100000 &\text{for } f_p.
 \end{cases}
\]
\end{introtheorem}

The two inequalities impose no lower bound on the intersection
of the two exceptional sets. The quantifiers allow a different
target at each cutoff but require the same value for every
comparison below that cutoff.

Theorem~\ref{th:allwindow} and Corollary~\ref{cor:unequalF} give companion results with weights
$(\log p)/p$ on $Y<p\le X$ and $H(c_X)=o(Y)$ when both $Y$
and $X/Y$ tend to infinity. For fixed targets they also bound
the lower relative logarithmic density with weights $1/p$.

\subsection{Consequences for the classical congruences}

A prime $p\ge5$ is a Wolstenholme prime if
$\binom{2p}{p}\equiv2\bmod p^4$. An odd prime is a Wieferich
prime to base two if $2^{p-1}\equiv1\bmod p^2$.
Putting $c_X=0$ in Theorem~\ref{th:main} gives the stated
lower relative densities for their complements. We verify the
Bernoulli normalization explicitly.

Let $S_j=\sum_{a=1}^{p-1}a^{-j}$ in $\Zp$, where $\Zp$ denotes
the ring of $p$-adic integers and $v_p(p)=1$. We have
$S_1,S_2,S_3\equiv0\bmod p$ by summing the corresponding powers
in $\mathbb F_p^\times$. Pairing $a$ with $p-a$ gives
$2S_1\equiv-pS_2-p^2S_3\equiv-pS_2\bmod p^3$, so
$S_1\in p^2\Zp$. The first three elementary symmetric functions
of the reciprocals are $S_1$, $(S_1^2-S_2)/2$ and
$(S_1^3-3S_1S_2+2S_3)/6$. Consequently
\[
 \frac12\binom{2p}{p}
   =\prod_{a=1}^{p-1}(1+p/a)
   \equiv1+pS_1-\tfrac12p^2S_2
   \equiv1-p^2S_2\pmod{p^4}.
\]
Doubling the residue representatives permutes them. Since
$(2a-p)^{-2}\equiv(2a)^{-2}+p/(4a^3)\bmod p^2$, it follows that
\[
 S_2\equiv S_2/4+(p/4)\sum_{p/2<a<p}a^{-3}\pmod{p^2}.
\]
For $n=p-3$ the power sum formula and duplication identity for
Bernoulli polynomials, derived in Section~\ref{sec:densitytargets}, give
\[
 \sum_{0<a<p/2}a^{-3}
 \equiv \frac{B_n(1/2)-B_n}{n}
 =\frac{2^{1-n}-2}{n}B_n\equiv-2B_n\pmod p .
\]
Reflection changes the sign in the upper half. Thus
$S_2\equiv(2p/3)B_{p-3}\bmod p^2$. This proves the equivalence
with $b_p=0$ for the primes under consideration.

\subsection{An application at orders twice a prime}
Let $D_n$ denote the coefficient of $\prod_{i,j=1}^n x_{ij}$
in $\det(x_{ij})^n$. For even orders the determinant formulation
of the Alon--Tarsi conjecture is $D_n\ne0$. Only the following
application uses the input from Juenemann~\cite{Juenemann}.
\begin{introcorollary}\label{cor:alon}
The primes $p$ with $v_p(D_{2p})=6$ have lower relative density
greater than $29.463231208360215\%$ and lower relative logarithmic density
greater than $40.77\%$. More generally the ordinary bound holds for
the exceptions to $D_{2p}/p^6\equiv c_X\bmod p$ with the
varying rational targets of Theorem~\ref{th:main}.
\end{introcorollary}
\subsection{A height consequence}

Let $\tau$ denote the relevant fraction in Theorem~\ref{th:main}.
There exist $\eta>0$ and $X_0$ such that for all $X\ge X_0$
and all $c$ with $H(c)\le\eta X$, one has
$E(X,c)>\tau\pi(X)$. Indeed, failure would give arbitrarily
large $X_j$ and targets of height at most $X_j/j$ violating this
inequality. Complete the sequence of targets by setting it to
zero off these cutoffs. This contradicts the theorem.
Thus simultaneous rational reconstruction with at most this
many errors requires exponential ordinary height. Corollary~\ref{cor:effectiveheight} gives explicit bounds at
$\eta=1/1000$ with slightly smaller exception proportions.

\subsection{Prior work and proof structure}

Matsusaka~\cite{Matsdet} used a determinant to establish a
nonvanishing alternative for finite zeta values. Bachmann's
Main Theorem~\cite{Bachdet} proves infinitude in each of the
two classical questions above. We use his choices of intervals,
even and odd functions, and least common multiples. The
constant $13$ in the logarithmic height bound and the role of
the evaluation matrices at a matching prime come from that work.
For different approaches to prescribed nonzero residues of finite
logarithms see Matsusaka and Seki~\cite{MSfinite} and
Evans~\cite{Evansfinite}.

The first estimate in Section~\ref{sec:densitytargets} keeps
only prime divisors larger than all possible endpoint denominators.
In Section~\ref{sec:strongdensity} we also use smaller submatrices.
The Bernoulli and Fermat matrices each contain divisibility
independent of the target, by the operations of
Section~\ref{sec:regbern} and the reflection on odd blocks
in Section~\ref{sec:fermgain}. Section~\ref{sec:retained} shows
how to add this contribution to the Bernoulli rank loss.
Section~\ref{sec:coupled} uses estimates at smaller matching
cutoffs to establish preliminary ordinary density bounds.
Section~\ref{sec:logwindow} instead averages over matching
cutoffs and gives a Fourier estimate on multiplicative intervals.
Section~\ref{sec:allscales} removes the restriction on the choice
of cutoff by a rational difference equation. The Bernoulli part
of Theorem~\ref{th:main} then follows from Theorem~\ref{th:geometric}
and its Fermat part from Corollary~\ref{cor:unequalF}. We first
use cancellation modulo $p^2$ in Theorem~\ref{th:twoF}, then vary
the numbers of even and odd shifts in Theorem~\ref{th:unequalF}.

The two-coordinate determinant and the simultaneous disagreement
problem are treated separately. The lower bounds here concern one
residue sequence at a time.

\subsection{Comparison with the determinant bounds}
Theorem~\ref{th:main} records the estimates from the moving-target
construction used below. The strongest individual estimates use
additional information. Ogarko~\cite[Proposition~4 and Theorem~10]{OgarkoW}
already allows a common Bernoulli target with logarithmic
height $o(X)$ and obtains a lower bound of $0.29463231207$.
Indeed, for coprime $h,k$ with $k>0$, writing $M=\max(|h|,k)$ gives
\[
 \log M\le H(h/k)\le\log M+\log4.
\]
The moving rational comparison goes back at least to the work
of Tuma~\cite{Tuma19}, as described in \cite[\S11]{OgarkoW}.
Our Bernoulli refinement concerns the lower certificate inside
Ogarko's existing enclosure and the terminal-interval problem.
We do not claim a new height range for that estimate.
His optimal weighted constant for the Bernoulli kernels is
$0.41859828281402\ldots$ and we claim no gain on that constant.
For the zero Fermat target we use the parity-dependent matrices
of \cite{OgW}. Their extra divisibility is specific to that target.

\begin{introtheorem}[Refined estimates]\label{intro:refined15}
For $b_p$ and $H(c_X)=o(X)$ the lower proportion of exceptions
is greater than $0.294632312083519224$. On $(X/3,X]$ the lower
proportion relative to the primes there exceeds $0.04149494751$.
For $f_p$ and $c_X=0$ the lower natural and logarithmic
proportions exceed $0.3367676963$ and $0.4745826489378194$.
\end{introtheorem}

The displayed estimates are intermediate bounds. For the final
values combine Theorem~\ref{th:cost16} with Theorem~\ref{th:Vnew17}.
For comparison, Ogarko~\cite[Theorems~1.1 and 1.2]{OgW} gives
$0.336767575$ and $0.4745826489$ in these two normalizations.
A difference between printed decimals need not imply a gain
over an unrounded constant. We retain the rational charges and
the inequalities for the discarded integral so the comparison
can be made at the level of the certificates.
These refinements concern individual comparisons. They give no
positive lower bound for simultaneous exceptions at the zero pair.

\subsection*{Proof strategy and dependencies}
The Bernoulli comparison uses a single terminal block and a matching construction. For base two the discarded primes give a cost reduction before dilations are combined.
\begin{figure}[htbp]
\centering
\begin{tikzpicture}[n/.style={draw=black!60,align=center,font=\small,inner sep=3pt,text width=4.1cm,minimum height=1.14cm},e/.style={n,draw=citeblue,dashed},m/.style={n,fill=black!7},arr/.style={-{Stealth[length=1.7mm]},thin}]
\node[e] (n00) at (0.0,-0.0) {Kernels \cite{OgarkoW}};
\node[n] (n01) at (5.0,-0.0) {Block test, \S\ref{sec:bernsharp}};
\draw[arr] (n00) -- (n01);
\node[m] (n02) at (9.9,-0.0) {Intervals, Thm.~\ref{th:sharpBern}};
\draw[arr] (n01) -- (n02);
\node[e] (n10) at (0.0,-1.5) {Cutoffs \cite{OgW}};
\node[n] (n11) at (5.0,-1.5) {Tail, Lemma~\ref{lem:tail15}};
\draw[arr] (n10) -- (n11);
\node[m] (n12) at (9.9,-1.5) {Dilations, Thm.~\ref{th:wieferich-periodic}};
\draw[arr] (n11) -- (n12);
\end{tikzpicture}
\caption{Two routes through the proofs. Dashed boxes identify external inputs or questions, white boxes give intermediate arguments and shaded boxes give conclusions. Arrows follow the order of use.}
\end{figure}

\section{Normalization of the applications}\label{sec:apps19}
The next two deductions explain the role of a denominator and
the normalization of the refined bounds.
\subsection{The determinant coefficient}
\begin{proof}
For $p>5$, Theorem~1.1 of~\cite{Juenemann} and the binomial
normalization above give
\begin{align*}
 D_{2p}&\equiv5p^6\frac{\binom{2p}{p}-2}{p^3}\pmod{p^7},\\
 D_{2p}/p^6&\equiv -\frac{20}{3}B_{p-3}\pmod p .
\end{align*}
Write $c_X=h/k$ in lowest terms with $k>0$. For $p>5$ and
$p\nmid k$ multiply by $-3/20$ in $\mathbb F_p$ to obtain
\[
 D_{2p}/p^6\ne c_X\quad\Longleftrightarrow\quad
 B_{p-3}\ne-3h/(20k)\pmod p .
\]
Reduction to lowest terms only cancels factors of $60$ or
their powers, since $\gcd(h,k)=1$. In particular the primes
above five dividing the denominator are unchanged. Also
\[
 H(-3c_X/20)\le\log(2+3|h|+20k)\le H(c_X)+\log20=o(X).
\]
Apply Theorem~\ref{th:cost16} to this target. Its proof uses
only the scalar Bernoulli inequalities. Multiplying the resulting
proportion by $100$ gives the stated percentage. For target
zero an exception means the quotient is a unit. In particular $D_{2p}$ is nonzero
on this set. For the logarithmic bound use Theorem~\ref{th:allwindow}
with target zero and weights $1/p$, normalized by the sum of
these weights over the primes. Ordinary relative density uses $\pi(X)$ for
the orders $2p$ with $p\le X$.
\end{proof}

This proves Corollary~\ref{cor:alon}.
\subsection{Derivation of the first refined estimates}
\begin{proof}
Apply Proposition~\ref{th:bernTail} and Theorem~\ref{th:sharpBern}
at $a=1/3$ for the first two statements. For the last two use
Theorems~\ref{th:wieferich-periodic} and~\ref{th:weighted15}.
\end{proof}

This proves Theorem~\ref{intro:refined15}. The strengthened
constants will be derived from the same inequalities with
different choices of the last scales.
\section{Prime densities for prescribed rational residues}
\label{sec:densitytargets}

We start with fixed targets to isolate the two rank calculations.
We use the determinant construction of Matsusaka~\cite{Matsdet}
in the form developed by Bachmann~\cite[Lemmas 1--4]{Bachdet}
for the zero targets. We give the argument with a rational shift,
choose the matrix size separately at every matching prime, and
keep the quantitative contribution of the primes where the
congruence fails.

\begin{theorem}\label{th:densitytargets}
Let $c\in\mathbb Q$ be fixed. For $p>5$ prime to the denominator
of $c$, choose one of the following two data sets and put
$\mathcal E_c=\{p:\xi_p\ne c\bmod p\}$.
\[
\begin{array}{c|c|c|c|c}
 \xi_p&A&\delta&(\alpha,\beta)&\text{row and column labels }(a,j)\\
 \hline
 B_{p-3}&4&1&(1/4,1/3)&1\le a\le m,\quad j=1,2\\
 q_p(2)&6&2&(1/3,1/2)&1\le a\le2m,\quad j=1
\end{array}
\]
With $\pi(X)$ denoting the prime counting function, one has
\begin{equation}\label{eq:densityconstant}
 \liminf_{X\to\infty}
 \frac{\#\{p\le X:p\in\mathcal E_c\}}{\pi(X)}
 \ \ge\ 1-\frac{\sqrt{312}}{24-A}.
\end{equation}
The two estimates concern separate sets of primes.
\end{theorem}

\subsection{The two interval identities}

We need the normalizations
\begin{equation}\label{eq:rankintervals}
 \sum_{p/4<t<p/3} t^{-3}\equiv5B_{p-3},\qquad
 \sum_{p/3<t<p/2}\frac{(-1)^{t-1}}t\equiv-q_p(2)\pmod p,
\end{equation}
also used in~\cite[Lemma 1]{Bachdet}. Here the summation indices
are integers. For the first identity put $n=p-3$. The Bernoulli
polynomials $B_n(X)$ are given by the coefficients of
$ze^{Xz}/(e^z-1)$ in exponential generating function notation, and
$B_n=B_n(0)$. Up to degree $n$ their coefficients are integral
at $p$, since division of $(e^z-1)/z$ through that degree involves
only factorials up to $(p-2)!$. The generating function gives
\[
 B_n(X+1)-B_n(X)=nX^{n-1},\qquad B_n(1-X)=B_n(X),
\]
the last equality using that $n$ is even. Hence for $d=3,4$
\[
 \sum_{1\le t<p/d} t^{-3}
 \equiv \frac{B_n(1/d)-B_n}{n}\pmod p.
\]
Indeed $t^{-3}\equiv t^{n-1}$ and $\lfloor p/d\rfloor+1$
reduces to $1/d$ or $1-1/d$ since $p\equiv\pm1\bmod d$.
The finite geometric sum in the generating function gives
$\sum_{i=0}^{d-1}B_n(i/d)=d^{1-n}B_n$.
Reflection and the cases $d=2,3,4$ therefore yield
\[
 2B_n(1/3)=(3^{1-n}-1)B_n,\qquad
 2B_n(1/4)=(4^{1-n}-2^{1-n})B_n.
\]
The two multipliers on the right reduce to $26$ and $56$,
respectively, because $1-n=4-p\equiv3\bmod{p-1}$.
Taking the difference and dividing by $2n$ gives $5B_n$.

For the second identity write $h_d=\sum_{1\le j<p/d}1/j$ in
$\mathbb F_p$. The expansion of $(2^p-2)/p$ by binomials gives
$2q_p(2)=\sum_{j=1}^{p-1}(-1)^{j-1}/j=-h_2$ since the full
harmonic sum vanishes by reflection. For $d=2,3$ divide each
$j<p/d$ by two modulo $p$. Even $j$ give the integers in
$(0,p/(2d))$ and odd $j$ give those in
$(p/2,p/2+p/(2d))$ via $(j+p)/2$. Reflect the latter interval
by $t\mapsto p-t$. This gives
\[
 2h_2=h_4-(h_2-h_4),\qquad 2h_3=h_6-(h_2-h_3).
\]
Thus $h_4=3h_2/2$ and $h_6=h_2+h_3$. Subtracting twice the
even contribution on $(p/3,p/2)$ yields
$h_2-h_3-h_4+h_6=h_2/2=-q_p(2)$, as required.

\subsection{The rational shift of the matrix}

For either row of the table put $S_p=\delta\Z\cap(\alpha p,\beta p)$.
In particular $|S_p|=p/12+O(1)$. Following~\cite{Bachdet}, take
the even and odd rational functions
\[
 E_{a,j}(t)=(t+a)^{-j}+(-1)^j(t-a)^{-j},\qquad
 O_{a,j}(t)=(t+a)^{-j}-(-1)^j(t-a)^{-j}.
\]
For each pair of labels $(a,j),(b,l)$ expand the odd product
as
\[
 E_{a,j}(t)O_{b,l}(t)
   =\sum_{u\in\{a,b\}}\sum_{k=1}^{j+l}\gamma_{u,k} O_{u,k}(t),
\]
where a coincident pole is included just once. The coefficients
come from partial fractions at $-u$, with oddness determining
those at $u$. Comparing $1/t$ at infinity gives
$\sum_u\gamma_{u,1}=0$ since the product decays at least as $t^{-2}$.
For $x=\alpha,\beta$ put
\[
 F_{u,k}(x)=\sum_{\substack{i\in\Z,\ i\equiv u\bmod\delta\\
                           |i-x|<u}} |i-x|^{-k}.
\]
Define a rational matrix $K_m(c)$ on the labels of the table by
\begin{align*}
 (K_m(c))_{(a,j),(b,l)}
  &=\sum_{u,k}\gamma_{u,k}\big(F_{u,k}(\beta)-F_{u,k}(\alpha)\big)
     +R_{a,j;b,l},\\
 R_{a,j;b,l}
  &=
 \begin{cases}
 10c\sum_u\gamma_{u,3},& A=4,\\
 -2c\sum_{u\ \mathrm{odd}}\gamma_{u,1},& A=6 .
 \end{cases}
\end{align*}
Absent coefficients are zero.

For every prime $p>Am$ with $\xi_p\equiv c\bmod p$, excluding
the finitely many primes specified in the theorem, one has
\begin{equation}\label{eq:rankouter}
 (K_m(c))_{(a,j),(b,l)}
  \equiv\sum_{t\in S_p} E_{a,j}(t) O_{b,l}(t)\pmod p .
\end{equation}
We check the endpoints, including the smaller cutoff $4m$ in
the first case. In the sum of $O_{u,k}$, shift the first term by
$u$ and the second by $-u$. Both shifted indices are congruent to
$u$ modulo $\delta$. At an endpoint $X=p/d$ the boundary
correction is, with a positive sign at the upper endpoint and
a negative sign at the lower,
\[
 \sum_{\substack{X<j<X+u\\j\equiv u\bmod\delta}}\frac1{j^k}
 +(-1)^k\sum_{\substack{X-u<j<X\\j\equiv u\bmod\delta}}\frac1{j^k}.
\]
Indeed the first shift extends the upper end and cuts the lower
end, while the second shift cuts the upper end and extends the
lower end. Since $d\delta$ is one of $3,4,6$, write
$p=dQ+\epsilon$ with $\delta\mid Q$ and $\epsilon=\pm1$.
Substituting $j=Q+\epsilon i$ gives
$j-X=\epsilon(i-1/d)$ and $j\equiv\epsilon(i-1/d)\bmod p$.
The sign in the second sum now makes the correction exactly
$F_{u,k}(1/d)\bmod p$. All denominators are units because
$du\le Am<p$, $t>u$ and $t+u<p$. Nonzero differences of poles
are bounded by $a+b\le Am$.

The remaining interior sum for each $u,k$ is
$(1-(-1)^k)\sum_{j\equiv u\bmod\delta,\,\alpha p<j<\beta p}j^{-k}$.
For $A=4$ the simple poles cancel by $\sum_u\gamma_{u,1}=0$,
and order three contributes $10c\sum_u\gamma_{u,3}$ by
\eqref{eq:rankintervals}. For $A=6$ the only odd order is one,
and the same cancellation replaces the sum by twice the difference
of the odd and even sums times $\sum_{u\ \mathrm{odd}}\gamma_{u,1}$.
This is $-2c\sum_{u\ \mathrm{odd}}\gamma_{u,1}$. This proves
\eqref{eq:rankouter}.

\subsection{An invertible submatrix at any matching prime}

Call $q$ a matching prime if $\xi_q\equiv c\bmod q$ with the same
exclusions as above. Let $q$ be any sufficiently large matching
prime. Set $r=|S_q|$ and $m=\lceil r/2\rceil$, so that
$r=2m+O(1)$ and $q=24m+O(1)$. Order the labels first by $a$,
then by the order $j$, and keep the first $r$ rows and columns.
This may leave a single simple pole pair at the last shift in
the Bernoulli case. Denote the resulting principal submatrix
by $K$. At $q$, \eqref{eq:rankouter} expresses $K$ as the
product of the two square evaluation matrices, with the second
transposed. To see that each is invertible let $j_a$ be the maximal
retained order at shift $a$, so $\sum_a j_a=r$. Any linear
combination of the corresponding even functions vanishing on $S_q$
vanishes also on $-S_q$, as does any such combination of the odd
functions. The points of $S_q\cup(-S_q)$ are $2r$ distinct
nonpoles. Multiplication by $\prod_a(t^2-a^2)^{j_a}$ now gives
a polynomial of degree at most $2r-1$ with $2r$ zeros. It vanishes
identically. The principal parts at each $-a$ recover the
coefficients separately since all poles are distinct modulo $q$.
This proves invertibility and in particular $\det K\ne0$.

For clarity, the denominator clearing in~\cite[Lemma 4]{Bachdet}
also works with the shift and the truncated label list.
Let $L(N)=\operatorname{lcm}(1,\dots,N)$ and put
\[
 M_a=\begin{cases}
 \max(m+a,4a),& A=4,\\
 \max(2m+a,3a),& A=6,\ a\ {\rm even},\\
 2m+a,& A=6,\ a\ {\rm odd}.
 \end{cases}
\]
Use $(\delta L(M_a))^j$ for each row and column of index $(a,j)$,
and multiply each row additionally by the denominator of $c$.
The resulting matrix $K^\sharp$ is integral. To check this, a
nonzero pole difference divides both $L(M_a)$ and $L(M_b)$.
Splitting two distinct poles by
$1/(xy)=(1/x-1/y)/(y-x)$ consumes one such factor per reduction
in total order. A term of order $k$ at a row pole therefore
requires $j+l-k$ factors for differences, leaving $k$ row factors
for the endpoint. Coincident poles use all factors for the endpoint.
There the denominator before taking a power divides
$\delta L(M_u)$ because $|di-1|<du\le M_u$, except possibly
for $A=6$, $d=3$, $u$ odd. In that case $i$ is odd and
$|3i-1|/2<3u/2\le M_u$. The added rational shifts use only
the partial fraction coefficients and the denominator of $c$.

Each entry of $K$ has archimedean absolute value $O_c(m)$.
The partial fraction splitting involves a bounded number of
operations of bounded size, and each endpoint sum contains
$O(m)$ terms with $|i-x|\ge1/4$. Thus
$|\det K|\le r!(O_c(m))^r=\exp(O_c(m\log m))$.
The prime number theorem gives $\log L(N)=N+o(N)$. Bounding
the row and column products by those of the full list yields
\begin{equation}\label{eq:rankupper}
 0\le\log|\det K^\sharp|\le(13+o(1))m^2.
\end{equation}
Indeed the two respective leading constants are
\[
 6\int_0^1\max(1+x,4x)\,dx=13,\qquad
 2\int_0^1(2+2x+\max(2+2x,6x))\,dx=13 .
\]
The first multiplier counts orders one and two on both sides.
The second integral groups the consecutive shifts $2i-1,2i$.

\subsection{From the weighted deficit to a lower density}

For each matching $p$ with $Am<p<24m$, the rank modulo $p$
is at most $|S_p|\le p/12+1$ by~\eqref{eq:rankouter}.
An integral matrix of size $r$ and rank $j$ modulo $p$ has
determinant divisible by $p^{r-j}$, by integral row operations
invertible modulo $p$. Therefore
\[
 \log|\det K^\sharp|
 \ge \sum_{\substack{Am<p<24m\\p\ {\rm matching}}}
          \frac{24m-p}{12}\log p-O(m),
\]
where the rounding error uses $\sum_{p<24m}\log p=O(m)$.
Subtracting from the sum over all primes in this interval gives
\begin{equation}\label{eq:rankdeficit}
 \sum_{\substack{Am<p<24m\\p\in\mathcal E_c}}
       \frac{24m-p}{12}\log p
 \ge \left(\frac{(24-A)^2}{24}-13+o(1)\right)m^2 .
\end{equation}
In fact partial summation with the prime number theorem gives
$m^{-2}\sum_{Am<p<bm}(24m-p)\log p/12
=\int_A^b (24-t)\,dt/12+o(1)$ for any fixed $A<b\le24$.

Put $B_0=24-\sqrt{312}$, so $A<B_0$ and the integral up to
$B_0$ equals the constant on the right of~\eqref{eq:rankdeficit}.
The function $(24m-t)\log t$ is decreasing for $Am<t<24m$
and large $m$, since its derivative is $24m/t-1-\log t$.
For any fixed $A<b<B_0$, if the number of exceptional primes in
$(Am,24m)$ were at most that of all primes in $(Am,bm)$,
its weighted sum would be bounded by the sum over this shorter
interval. The integral up to $b$ is strictly too small.
Letting $b$ tend to $B_0$ and using $q=24m+O(1)$ proves
\[
 \#\{p\in\mathcal E_c:Am<p\le q\}
   \ge \left(\frac{B_0-A}{24}-o(1)\right)\pi(q)
\]
along all matching primes tending to infinity.

Let $L$ be the lower density in~\eqref{eq:densityconstant}.
If there are finitely many matching primes then $L=1$.
Otherwise the liminf is attained along a sequence of matching
primes, since the proportion of exceptions is nondecreasing
between successive matches. Along such a sequence the primes
below $Am$ contribute at least $(L-o(1))\pi(Am)$ further
exceptions. The ratio $\pi(Am)/\pi(q)$ tends to $A/24$.
Consequently
\[
 L\ge \frac{B_0-A}{24}+\frac A{24}L .
\]
Solving this inequality gives~\eqref{eq:densityconstant} and
completes the proof of Theorem~\ref{th:densitytargets}.

\subsection{Reduction when a pole meets the interval}
\begin{lemma}\label{lem:rankextended}
Put $A_0=3$ for $A=4$ and $A_0=4$ for $A=6$.
For matching primes $p>A_0m$, the cleared matrix $K^\sharp$
still has rank at most $|S_p|$ modulo $p$. The same holds for
the full label list of size $2m$.
\end{lemma}
\begin{proof}
We show how to continue the outer product across the poles
that have entered the interval. We may omit the fixed
denominator of $c$ in the row multipliers, a unit at matching
primes. Write $D_a=\delta L(M_a)$ for the remaining multiplier
before raising it to an order. All nonzero pole differences are
units, since $a+b\le 2m$ in the first case and $a+b\le4m$
in the second. Hence the coefficients $\gamma_{u,k}$ are
$p$-integral.

Write $d=1/\alpha$ and $d'=1/\beta$. Every shift $a$ is less
than $\beta p$. The label is called exceptional if
$a\in S_p$, so that $a>\alpha p$ and $\delta\mid a$.
Then $p\mid D_a$ exactly at exceptional shifts and
$\vp(D_a)=1$ there. Indeed $m+a<p$ in the first case and
$2m+a<p$ in the second, so only the factor arising from
$da$ in $M_a$ can reach $p$, and $da<2p$.

No denominator at the upper endpoint is divisible by $p$,
since $d'a<p$. At the lower endpoint a nonunit denominator
requires $|di-1|=p$ since $|di-1|<da<2p$.
There is exactly one integer solution to this equation because
$p\equiv\pm1\bmod d$ and $d=3$ or $4$. For $d=3$ the
solution is even. It occurs in $F_{a,k}(\alpha)$ precisely
at exceptional shifts, since $|i-1/d|=p/d$ and the parity
condition for $\delta=2$ requires even $a$. Thus at these shifts
\[
 F_{a,k}(\beta)-F_{a,k}(\alpha)
          =-(d/p)^k+\text{an element of }\Zp .
\]

Define modified row and column values on $S_p$. For a
nonexceptional shift use $D_a^j E_{a,j}(t)$ and
$D_a^j O_{a,j}(t)$, respectively. For an exceptional shift set
both values to zero except at $t=a$, where the row value is
$(dD_a/p)^j$ and the column value is $-(dD_a/p)^j$.
We verify the outer product with these values.
\begin{enumerate}
\item If neither shift is exceptional, the proof of
\eqref{eq:rankouter} applies verbatim with one clarification.
When $a>p/d$ is odd in the case $\delta=2$, the shifted interval
can extend below zero, but its indices are odd and so omit zero.
All shifted and boundary denominators remain units by the
preceding bounds.
\item If just the row shift $a$ is exceptional, the only surviving
term is the pole at $-a$ of order $j$, since lower orders are
killed by $D_a^j$. Its coefficient is $O_{b,l}(-a)=-O_{b,l}(a)$.
The minus sign cancels the sign from the lower endpoint, giving
the specified product at $t=a$. If just the column shift $b$ is
exceptional, the coefficient at $-b$ of order $l$ is
$E_{a,j}(-b)=E_{a,j}(b)$, giving the stated negative column value.
\item Two distinct exceptional shifts give zero since no pole
has order $j+l$. For coincident exceptional shifts the pole of
order $j+l$ has coefficient one, giving $-(dD_a/p)^{j+l}$,
the product of the two specified values.
\end{enumerate}
The rational shift contributes zero whenever a label is exceptional
because the partial fraction coefficients and $c$ are integral at
$p$. This establishes the rank bound.
\end{proof}

\section{Using smaller prime divisors of the same determinant}
\label{sec:strongdensity}

One can retain part of the rank bound even when some of the shifts
are too large for reduction at a given prime. This also removes
the need to keep a rational target fixed as the prime cutoff grows.

\begin{theorem}\label{th:strongdensity}
Let $z_p$ denote $B_{p-3}$ or $q_p(2)$, using respectively the first or
second row of Theorem~\ref{th:densitytargets}. For each $X$ choose a rational $c_X=h_X/k_X$ in
lowest terms with $k_X>0$ and
$\log(2+|h_X|+k_X)=o(X)$. Put
\[
  E(X)=\#\{5<p\le X:\ p\text{ prime},\ p\nmid k_X,\
                          z_p\ne c_X\text{ in }\mathbb F_p\}.
\]
Put $A_0=3$ for Bernoulli numbers and $A_0=4$ for Fermat quotients.
Define
\begin{equation}\label{eq:sharpconstant}
 \beta_*=\frac{24A_0}{48-A_0},\quad b=24-\beta_*,\quad
 d_*=\frac{12A_0}{48-A_0},\quad
 \Lambda_{A_0}=1-\frac{13d_*+\sqrt{169d_*^2+312b^2}}{b^2}.
\end{equation}
Then $\liminf_{X\to\infty}E(X)/\pi(X)\ge\Lambda_{A_0}$.
The target is the same for every comparison made at a given $X$.
\end{theorem}

\begin{proof}
\emph{Step 1. An extremal sequence.}
For a rational $c=h/k$ in reduced form with $k>0$, let
$E(X,c)$ count the same exceptions with $c$ as target.
Write $h^*(c)=\log(2+|h|+k)$. Define
\[
 \lambda=\lim_{\eta\downarrow0}\ \liminf_{X\to\infty}\
 \min_{h^*(c)\le\eta X} \frac{E(X,c)}{\pi(X)} .
\]
The outer limit exists by monotonicity and boundedness.
Any sequence with $X\to\infty$ and $h^*(c_X)=o(X)$ has
lower limit at least $\lambda$, by first fixing $\eta>0$.
Conversely, taking $\eta=1/j$ and choosing arbitrarily large
$X_j$ within $1/j$ of the corresponding inner lower limit, with
a minimizing rational at $X_j$, gives an admissible sequence
attaining $\lambda$ in the limit. Work along this sequence and
suppress $j$. We may assume $\lambda<1$.

The primes dividing $k_X$ have total logarithmic weight at most
$\log k_X=o(X)$, and number $o(\pi(X))$. Indeed the primes up
to $\sqrt X$ contribute at most $\sqrt X$ to the count, and
each larger divisor contributes at least $\tfrac12\log X$ to
the weight. Let $q$ be the largest prime up to $X$, greater
than five, at which the target is defined and attained.
It exists for large $X$, since a proportion $1-\lambda+o(1)$
of the primes match. Thus $\pi(q)\ge(1-\lambda+o(1))\pi(X)$,
so $q$ is bounded below by a positive multiple of $X$ by
the prime number theorem. As every defined comparison above
$q$ misses the target,
\[
 \frac{E(q,c_X)}{\pi(q)}
    =1-(1-\lambda+o(1))\frac{\pi(X)}{\pi(q)}
    \le\lambda+o(1).
\]
The reverse limiting bound follows from $h^*(c_X)=o(q)$ and
the definition of $\lambda$. The exception proportion at $q$
therefore tends to $\lambda$.

\emph{Step 2. Choice of a nonzero minor.}
Use the preceding integer matrix with target $c_X$,
size $r=|S_q|$ and $m=\lceil r/2\rceil=q/24+O(1)$.
Denote its determinant by $\Delta$. The proof of nonvanishing
modulo $q$ only needs $q\nmid k_X$ and matching at $q$.
In the archimedean bound each entry of the unscaled rational
matrix is bounded by a fixed polynomial in $m$ times
$1+|c_X|$, since the correction is linear in the target.
Clearing $k_X$ once per row therefore costs in total at most
$O(m\log(2+|h_X|+k_X))=o(m^2)$ in the logarithm.
Consequently
\[
       0\le\log|\Delta|\le 13m^2+o(m^2).
\]

\emph{Step 3. A principal submatrix at each prime.}
Let $p\le q$ be another prime attaining the same target, with
$p>5$ and $p\nmid k_X$. When $p>A_0m$ use Lemma~\ref{lem:rankextended}
and put $l=r$. Otherwise keep only the first
\[
     l=2m',\qquad m'=\lfloor(p-1)/A_0\rfloor<m
\]
rows and columns, which fit since $r\ge 2m-1$. The unscaled
entries are independent of the ambient label list. The cleared
submatrix is obtained from the full cleared matrix at $m'$ by
additional integer row and column multipliers. Indeed every $M_a$
is nondecreasing in $m$ and $L(N')$ divides $L(N)$ for
$N'\le N$. Thus Lemma~\ref{lem:rankextended} at $m'$ bounds
the rank of this submatrix by $|S_p|$, since multiplication by
extra factors cannot increase rank, even if some vanish modulo $p$.
In either case $l=\min(2m,2p/A_0)+O(1)$.
Adjoining the other $r-l$ rows
and $r-l$ columns increases rank by at most $2(r-l)$.
The determinant is divisible by at least as many powers of $p$
as the rank deficiency, so
\begin{align*}
 v_p(\Delta)&\ge \max(0,2l-r-|S_p|)\ge m w(p/m)-O(1),\\
 w(t)&=\max\{0,\,2\min(2,2t/A_0)-2-t/12\}.
\end{align*}
The constant is absolute. The graph of $w$ is a triangle
supported on $[\beta_*,24]$, with
\[
 \beta_*=\frac{24A_0}{48-A_0},\qquad w(A_0)=\frac{24-A_0}{12}=H,
 \qquad I=\int_0^{24}w(t)\,dt=\frac{(24-\beta_*)H}{2}.
\]
These formulas follow by solving $4t/A_0-2-t/12=0$ on the
increasing side and $2-t/12=0$ on the decreasing side.

\emph{Step 4. Integrating the rank deficit.}
For $0\le y<H$ the interval on which $w(t)>y$ is
\[
       \big(s(y),t(y)\big)
       =\big(\beta_*+d_*y,\ 24-12y\big).
\]
The left endpoint is positive. At the cutoff $s(y)m$ the very
same target satisfies $h^*(c_X)=o(s(y)m)$, so its lower limiting
exception proportion is at least $\lambda$. The total logarithmic
weight of exceptions through $q$, divided by $m$, tends to
$24\lambda$. Through $s(y)m$ the corresponding lower limit is
at least $s(y)\lambda$. To pass from counts to these weights, for
any subset of primes up to $T$ the difference between its count
times $\log T$ and its logarithmic weight is nonnegative and
at most $\pi(T)\log T-\sum_{p\le T}\log p=o(T)$.

It follows that between $s(y)m$ and $t(y)m$ the normalized
weight of exceptions has upper limit at most
$\lambda(24-s(y))$. Divisors of $k_X$ cost $o(1)$ after scaling.
If the right endpoint slightly exceeds $q$, the excess is
$O(1)$ in the unscaled variable, since $q=24m+O(1)$.
Thus the lower limit of the normalized weight of matching primes
in this interval, restricted to $p\le q$, is at least
\[
 \max\{0,\,t(y)-s(y)-\lambda(24-s(y))\}
   =\max\{0,\,u b-(12+u d_*)y\},\qquad u=1-\lambda.
\]
Here we used the prime number theorem for the total weight.

Integrate the indicator of $0\le y<w(p/m)$ first at each prime.
The resulting finite sum equals the integral of the logarithmic
weight of matching primes in the indicated interval. The $O(1)$
valuation losses in Step 3 contribute only $O(m)$ to the logarithm.
Fatou's lemma for these nonnegative functions and Step 2 give
\begin{align*}
 13&\ge\liminf\frac1{m^2}
     \sum_{\substack{p\le q\\p\ {\rm matching}}}v_p(\Delta)\log p\\
   &\ge\int_0^H\max\{0,\,u b-(12+u d_*)y\}\,dy
       =\frac{u^2 b^2}{2(12+u d_*)}.
\end{align*}
The zero of this affine function belongs to $[0,H]$ because
$b=(12+d_*)H$ and $0\le u\le1$. Solving
$b^2u^2-26d_*u-312\le0$ for $u\ge0$ gives
$\lambda=1-u\ge\Lambda_{A_0}$, as claimed.
\end{proof}

With $A_0=4$ this already gives a lower bound greater than
$0.1600$ for the Fermat quotient. For $A_0=3$ it gives a lower
bound greater than $0.1904$ for the Bernoulli residue. The next
sections retain more of the divisibility of the same determinant.

\section{A second endpoint in the Bernoulli case}

\begin{theorem}\label{th:secondendpoint}
In the Bernoulli case of Theorem~\ref{th:strongdensity}, for the
same varying rational targets, the lower relative density bound
can be increased to $0.206$. In particular, the primes which are
not Wolstenholme primes have lower relative density at least $0.206$.
\end{theorem}

\begin{proof}
\emph{Step 1. A factorization with two additional coordinates per
shift above the interval.}
Take $A=4$ and a matching prime $p>2m$, $p>5$.
Pole differences are still units, and $4a<2p$ for every shift.
In addition to the usual coordinates $t\in S_p$ introduce two
coordinates for each $t$ in
\[
        T=\{t\in\Z: p/3<t\le m\}.
\]
Since $m+a<p$, a shift $a$ has $p\mid D_a$ exactly for
$a>p/4$, and then $v_p(D_a)=1$, with the notation of
Lemma~\ref{lem:rankextended}. The pole contribution to
$F_{a,k}(1/3)-F_{a,k}(1/4)$ modulo $\Zp$ is
\[
  -{\bf1}_{a>p/4}(4/p)^k+{\bf1}_{a>p/3}(3/p)^k.
\]
In fact at each endpoint $1/d$ the only possible nonunit
denominator is $|di-1|=p$, and this occurs exactly once for
$a>p/d$.

Omit the unit denominator of the target in the row factors as
before. For $a<p/4$ keep the usual scaled values
$e(t)=D_a^jE_{a,j}(t)$ and $o(t)=D_a^jO_{a,j}(t)$ on $S_p$.
On each additional pair at $t\in T$ use
\[
        (e(t),e(t))\quad\text{in the row},\qquad
        (o(t),-o(t))\quad\text{in the column}.
\]
For $p/4<a<p/3$ use the single supported coordinate of
Lemma~\ref{lem:rankextended}, with zero additional coordinates.
For $a>p/3$ use only the pair at $t=a$, with entries
\[
 (D_a/p)^j(4^j,3^j)\quad\text{in the row},\qquad
 (D_a/p)^j(-4^j,3^j)\quad\text{in the column}.
\]
We check the dot products. For two regular labels every added
pair cancels. Two distinct singular shifts give zero, since pole
orders are then strictly less than the sum of the two orders.
At the same shift above $p/3$ the dot product is
$(D_a/p)^{j+l}(3^{j+l}-4^{j+l})$, exactly the pole term.
For a singular row above $p/3$ and a regular column, the pole
coefficient $O_{b,l}(-a)=-O_{b,l}(a)$ converts $3^j-4^j$
to $4^j-3^j$, as in the dot product. For a singular column the
even coefficient leaves $3^l-4^l$ unchanged. All cases within
the interval were verified in Lemma~\ref{lem:rankextended}.
This proves
\[
 \operatorname{rank}_{\mathbb F_p}K^\sharp
       \le |S_p|+2|T|\le p/12+2\max(0,m-p/3)+O(1).
\]

\emph{Step 2. The improved weight.}
For $2m<p<3m$ the deficiency is now at least $7p/12-O(1)$.
For $p\le2m$ take the prefix at $m'=\lfloor(p-1)/2\rfloor$
and restore the other rows and columns as in
Theorem~\ref{th:strongdensity}. Its deficiency is at least
$7p/12-O(1)$ before restoration, and restoring the labels costs
at most $r-2m'=2m-p+O(1)$ in deficiency. Indeed the size
increases by $r-2m'$ and rank increases by at most twice this.
Thus the new nonnegative weight at $x=p/m$ is
\[
  w_*(x)=
  \begin{cases}
    \max(0,19x/12-2),&0\le x\le2,\\
    7x/12,&2<x\le3,\\
    \max(0,2-x/12),&x>3 .
  \end{cases}
\]

\emph{Step 3. Integration.}
The right endpoint of the set where $w_*(x)>y$ is still
$24-12y$ for $0\le y<7/4$. The left endpoint is
\[
 s_*(y)=\begin{cases}12(y+2)/19,&0\le y\le 7/6,\\
                     12y/7,&7/6\le y<7/4.\end{cases}
\]
Use the same extremal sequence and $u=1-\lambda$ as in
Theorem~\ref{th:strongdensity}. The interval argument there gives
\[
      13\ge\int_0^{7/4}
        \max(0,u(24-s_*(y))-12y)\,dy .
\]
The integrand is nondecreasing in $u$. If $u\ge 397/500$,
evaluate at $u_0=397/500$. Up to $7/6$ the integral gives the
area of a trapezoid with endpoint heights
$u_0(24-24/19)$ and $22u_0-14>0$. The rest is a triangle
of slope $-(12+12u_0/7)$ which reaches zero before $7/4$.
Hence the right side is at least
\[
 \frac7{12}\left(u_0(24-24/19)+22u_0-14\right)
   +\frac{(22u_0-14)^2}{2(12+12u_0/7)}
   =\frac{80238067}{6170250}>13 .
\]
This contradiction proves $\lambda>1-397/500=0.206$.
Taking the target zero gives the final assertion.
\end{proof}

For rational shifts at the primes through $127$,
\texttt{extended\_matrices.py} checks the cleared outer
products, the two additional coordinates per exterior shift
in the Bernoulli case and the ranks after restoring the other
labels. The test builds partial fractions by Taylor expansion.
It covers $55$ full-rank instances. The density estimates
are independent of these finite checks.

\section{Divisibility contributed by every prime in the Bernoulli case}
\label{sec:regbern}

For the same determinant, some row and column combinations are
divisible by $p$ even when the target misses the Bernoulli residue.
It is important to check the intersections of these rows and columns
modulo $p^2$. A rank bound modulo $p$ alone would lose half of
this contribution.

\begin{lemma}\label{lem:regbern}
Consider the Bernoulli matrix with $A=4$, size $r=2m$ or $2m-1$,
and an arbitrary rational target $c$ defined modulo the prime $p>5$.
Let $\mathcal J$ consist of the integers $a$ satisfying
\[
       p/4<a<p/3,\qquad a+m<p,\qquad 2a\le r .
\]
For $\Delta=\det K^\sharp$ one has
\[
 v_p(\Delta)\ge 2|\mathcal J|\ge mU(p/m)-O(1),
 \qquad
 U(x)=\max(0,\min(3x/2-2,\,x/6,\,2-x/2)).
\]
The constants are independent of $c$.
\end{lemma}

\begin{proof}
\emph{Step 1. Local normalization.}
If $\mathcal J$ is empty the first assertion is immediate.
For $a\in\mathcal J$ both orders at $a$ occur. Also $m+a<p$
and $p<4a<2p$, hence $v_p(D_a)=1$ with $D_a=L(M_a)$ as
in Lemma~\ref{lem:rankextended}. We work in $\Zp$.
Remove the denominator of $c$ from the row factors and replace
$D_a^j$ by $p^j$ in the rows and columns at $a\in\mathcal J$.
These operations change the determinant by a unit. Denote the
resulting integral matrix by $N$. Write
$G_{a,k}=F_{a,k}(1/3)-F_{a,k}(1/4)$. As in
Lemma~\ref{lem:rankextended},
\[
            G_{a,k}=-(4/p)^k+R_{a,k},\qquad R_{a,k}\in\Zp.
\]
Here only the inequalities on $a$ are needed. For every other
shift $b\le m$ the denominator estimate for $K^\sharp$ still gives
$D_b^kG_{b,k}\in\Zp$. In particular this bound requires no
restriction on the position of $b$ relative to either endpoint.

\emph{Step 2. Entries at different shifts.}
Let $a\in\mathcal J$, $b\ne a$, and put
$P_b=p$ for $b\in\mathcal J$ and $P_b=D_b$ otherwise.
The differences $a-b$ and $a+b$ are units since $a+m<p$.
Thus the partial fraction coefficients for a row of order $j$
at $a$ and column of order $l$ at $b$ are integral at $p$.
The highest term at $-a$ has coefficient $O_{b,l}(-a)$,
and the one at $-b$ has coefficient $E_{a,j}(-b)$.
Consequently
\begin{align*}
 N_{(a,j),(b,l)}
   &=-4^j P_b^l O_{b,l}(-a)+O(p),\\
 N_{(b,l),(a,j)}
   &=-4^j P_b^l E_{b,l}(-a)+O(p).
\end{align*}
Indeed terms of order $k<j$ at $-a$ have a factor $p^{j-k}$,
and the entire pole contribution at $-b$ carries $p^j$ after
its own denominators are cleared. The correction involving the
target also carries $p^j$. If $b\in\mathcal J$ both expansions
can be sharpened. For example,
\[
 N_{(a,j),(b,l)}
   \equiv-4^jp^l O_{b,l}(-a)-4^lp^j E_{a,j}(-b)\pmod{p^2},
\]
because a lower order term has at least $1+\min(j,l)$ powers
of $p$ after the two scalings.

\emph{Step 3. The diagonal blocks.}
For the same shift $a$ on the two sides put $X=t+a$, $Y=t-a$.
Expanding the products gives
\begin{align*}
 E_{a,1}O_{a,1}&=O_{a,2},&
 E_{a,2}O_{a,2}&=O_{a,4},\\
 E_{a,1}O_{a,2}&=O_{a,3}+\frac{O_{a,2}}{2a},&
 E_{a,2}O_{a,1}&=O_{a,3}-\frac{O_{a,2}}{2a}.
\end{align*}
For example, since $X-Y=2a$,
\[
 (X^{-1}-Y^{-1})(X^{-2}-Y^{-2})
   =X^{-3}+Y^{-3}-X^{-1}Y^{-2}-X^{-2}Y^{-1}
   =O_{a,3}+\frac{O_{a,2}}{2a}.
\]
Substituting $G_{a,k}$ and scaling shows that the $2$ by $2$
block of $N$ is congruent modulo $p^2$ to
\[
 -\begin{pmatrix}
   4^2 & 4^3+p4^2/(2a)\\
   4^3-p4^2/(2a)&4^4
  \end{pmatrix}.
\]
In particular the terms linear in $p$ have opposite signs.

\emph{Step 4. Extraction from both sides.}
At every $a\in\mathcal J$ subtract four times the first row at
$a$ from the second and do the same with the columns. The first
two congruences in Step 2 show divisibility of every changed
row and column by $p$ away from its own block. In an intersection
belonging to different shifts the congruence modulo $p^2$ in
Step 2 has two terms. Subtraction in the row cancels the first,
and subtraction in the column cancels the second.
For the same shift the displayed block has rank one modulo $p$
and its quadratic form on $(-4,1)$ vanishes modulo $p^2$.
This proves divisibility by $p^2$ at every intersection. Hence
one can divide all the changed rows and columns by $p$ and
retain an integral matrix. The determinant loses exactly
$2|\mathcal J|$ powers in the scaling, proving the bound.
Finally
\[
 2|\mathcal J|
   =2\max(0,\min(m,p-m,p/3)-p/4)+O(1)
   =mU(p/m)+O(1).
\]
\end{proof}

\begin{theorem}\label{th:regbern}
For the Bernoulli residues and varying rational targets of
Theorem~\ref{th:strongdensity}, put $u_+$ equal to the positive
root of $13615u^2-1712u-6935=0$. Then
\[
       \liminf_{X\to\infty}\frac{E(X)}{\pi(X)}
            \ge 1-u_+ > 0.2206 .
\]
\end{theorem}
\begin{proof}
Use the same extremal sequence, $\lambda$, $u=1-\lambda$,
and determinant $\Delta$ as in Theorem~\ref{th:strongdensity}.
For all defined comparisons the new lemma supplies $mU(p/m)-O(1)$.
For a match, Theorem~\ref{th:secondendpoint} supplies
$mw_*(p/m)-O(1)$ instead. Put $g=w_*-U$. Direct subtraction
shows that $g$ is nonnegative, zero outside $[24/19,24]$,
and linear between consecutive entries of the table
\[
 \begin{array}{c|rrrrrr}
 x&24/19&4/3&3/2&2&4&24\\ \hline
 g(x)&0&1/9&1/8&5/6&5/3&0 .
 \end{array}
\]
In particular $g(x)=5x/12$ throughout $[2,4]$, since the
change of slope at $3$ cancels. The prime number theorem and
partial summation give the contribution of the first weight,
\[
  \lim\frac1m\sum_{5<p\le q,\ p\nmid k_X} U(p/m)\log p
  =\int_0^{24} U(x)\,dx=\frac56 .
\]
Here $U$ is linear between the points $(4/3,0)$, $(3/2,1/4)$,
$(3,1/2)$ and $(4,0)$, and zero off that range. The primes
dividing $k_X$ have logarithmic weight $o(m)$.
For $0\le y<5/3$, let $s(y)$ be the inverse of the increasing
part of the graph in the table. The right endpoint of the set
$\{x:g(x)>y\}$ is $24-12y$. Applying the interval argument of
Theorem~\ref{th:strongdensity} to $g$ now gives
\[
 13\ge\frac56+\int_0^{5/3}
        \max(0,u(24-s(y))-12y)\,dy.
\]
No contribution has been counted twice, since $U+g=w_*$ at
every matching prime.

If $u\le 5/11$, the assertion follows immediately. Otherwise
the expression in the maximum is positive through $y=5/6$,
where its value is $22u-10$. From that point it decreases with
slope $-(12+12u/5)$ and is nonpositive at $5/3$. To see the
integral explicitly, let $x_i,y_i$ be the six successive entries
in the table, starting at $i=0$, and put
$h_i=u(24-x_i)-12y_i$. The first three trapezoids and the final
triangle give
\begin{align*}
 13&\ge \frac56+
       \sum_{i=0}^2\frac{(y_{i+1}-y_i)(h_i+h_{i+1})}{2}
       +\frac{(22u-10)^2}{2(12+12u/5)}\\
   &=\frac{10(106u-19)}{57}
       +\frac{(22u-10)^2}{2(12+12u/5)}
     =\frac{5(2723u^2-46u+95)}{114(u+5)} .
\end{align*}
After clearing the positive denominator this gives
$13615u^2-1712u-6935\le0$. There is exactly one positive root,
and substitution of $3897/5000$ gives a strictly positive value.
Hence $u\le u_+<3897/5000$ and the result follows.
\end{proof}

\section{Cancellation between congruent shifts for Fermat quotients}
\label{sec:fermgain}

In this section $A=6$. The signed pairs of indices inside a
residue class give divisibility at small primes even when the
target is missed. This calculation concerns the same determinant
$\Delta=\det K^\sharp$ as before. It is independent of the
large-prime lower bound. For $x>0$ put
\[
  d(x)=\inf_{j\in\Z}|2-jx|,\qquad
  U_F(x)=\tfrac12\{d(x)+\min(d(x),x/3)\}.
\]
Set $U_F(0)=0$. Only the restriction to $[0,2]$ will be used.

\begin{lemma}\label{lem:oddblock}
Let $r\in\{2m-1,2m\}$, $p>5$, $\sqrt{6m}<p\le r$, and
$p$ prime to the denominator of $c$. Let $z$ be the least
nonnegative residue of $r$ modulo $p$ and put $L=\min(z,p-1-z)$.
Then
\[
 v_p(\Delta)\ \ge\
 \#\{1\le t\le L:t<p/3\text{ or }t\text{ is odd}\}
 =mU_F(p/m)+O(1).
\]
\end{lemma}

\begin{proof}
\emph{Step 1. Explicit entries.}
Suppress the order index, which is one throughout this case.
Put $G_{a,k}=F_{a,k}(1/2)-F_{a,k}(1/3)$ and
$T_a=G_{a,1}-2c\,{\bf1}_{a\ {\rm odd}}$. The entries before
clearing are
\begin{equation}\label{eq:Fentries}
 K_{aa}=G_{a,2},\qquad
 K_{ab}=\frac{2a}{b^2-a^2}(T_a-T_b)\quad(a\ne b).
\end{equation}
Indeed the diagonal product equals $O_{a,2}$, and the other
products are
\[
 \frac{-4a t}{(t^2-a^2)(t^2-b^2)}
       =\frac{2a}{b^2-a^2}(O_{a,1}(t)-O_{b,1}(t)).
\]
Here the variable $t$ in the identity is indeterminate.
Since $p\le 2m\le M_a\le6m<p^2$, all row and column clearing
factors contain exactly one $p$. Up to unit scalings we may work
with the integral matrix $p^2K$.

\emph{Step 2. Singular terms at the two endpoints.}
For $k=1,2$ put $g_k(a)=p^kG_{a,k}\bmod p$.
In the endpoint sum for $1/d_0$, a singular denominator
has $|d_0i-1|=hp$ with $1\le h<d_0a/p<p$. The contribution
after scaling is $(d_0/h)^k$. For $d_0=2$ the integer $h$
must be odd, and exactly one of $(1+hp)/2,(1-hp)/2$ has
the parity of $a$. For $d_0=3$ there is one integral solution
if $3\nmid h$ and none otherwise. The integral solution
has parity $1+h$ modulo two. Thus in $\mathbb F_p$
\begin{equation}\label{eq:Fprincipal}
 g_k(a)=
 \sum_{\substack{1\le h<2a/p\\2\nmid h}}(2/h)^k
 -
 \sum_{\substack{1\le h<3a/p\\3\nmid h\\ h+a\ {\rm odd}}}(3/h)^k .
\end{equation}
In particular $pT_a\equiv g_1(a)$ since $p$ is prime to the
denominator of $c$. Equation~\eqref{eq:Fentries} makes
$p^2K$ block diagonal modulo $p$ when rows and columns are
grouped by $a^2\bmod p$. Indeed $p^2(T_a-T_b)$ is zero
modulo $p$ if the divisor $b^2-a^2$ is a unit.

\emph{Step 3. Reflection of an odd block.}
Fix $t$ counted on the right of the assertion. Write $r=np+z$.
All positive labels in $[1,r]$ congruent to $\pm t\bmod p$
are
\[
       a_i=|t+ip|,\qquad -n\le i\le n .
\]
The two outer labels are admitted because $t\le z$ and
the next negative translate is excluded because $t<p-z$.
They are distinct since $0<2t<p$.
Set $s_i=\operatorname{sgn}(t+ip)$.

We claim that $g_k(a_i)=g_k(a_{-i})$ and $g_k(t)=0$.
For $i>0$ the first sum in~\eqref{eq:Fprincipal} has cutoffs
$2i\pm2t/p$. The only intervening integer is even. In the
second sum the parity restrictions agree, since $ip+t$ and
$ip-t$ have the same parity. The central integer $3i$ is
excluded. When $t<p/3$ this exhausts the possibilities.
Otherwise $t$ is odd, and $3i-1,3i+1$ have parity opposite to
$i$, hence the same parity as both labels. Neither is allowed.
For the central label $t$, the first cutoff is less than one
and the second is less than $3/2$. The potential term $h=1$
in the second sum requires $t$ even and $t>p/3$.
This proves the claim.

Multiply row $i$ of this block by $s_i$. Modulo $p$ the
resulting block $M$ has entries
\[
 M_{ii}=s_i g_2(a_i),\qquad
 M_{ij}=\frac{g_1(a_i)-g_1(a_j)}{j-i}\quad(i\ne j).
\]
To check the second formula, factor
$a_j^2-a_i^2=(j-i)p(2t+(i+j)p)$ and cancel $2t$ modulo $p$.
Here $2n\le4m/p<p$, so $j-i$ is a unit. The reflection
permutation $P$ of the indices $i\mapsto-i$ satisfies
$PMP^{-1}=-M$. On the central diagonal entry this uses
$g_2(t)=0$. Since the size is odd and $p$ is odd, we have
$\det M=-\det M$, hence $\det M=0$ in $\mathbb F_p$.

\emph{Step 4. Counting.}
Distinct $t$ give disjoint blocks, each costing at least one
unit of rank. Therefore the determinant valuation is at least
the stated cardinality. That cardinality equals
$(L+\min(L,p/3))/2+O(1)$ by counting odd labels beyond $p/3$.
The distance from $r$ to $p\Z$ differs from $L$ by at most
one, and replacing $r$ by $2m$ costs at most one more.
This gives the asserted function $U_F$.
\end{proof}

\begin{lemma}\label{lem:integralF}
One has $\int_0^2 U_F(x)\,dx=13/2-4\log 2-3\log 3$.
\end{lemma}
\begin{proof}
On $2/(k+1)<x\le 2/k$ put $2/x=k+v$, $0\le v<1$.
Then $d(x)=x\min(v,1-v)$ and $|dx|=2\,dv/(k+v)^2$.
Writing $h_\alpha(v)=\min(v,1-v,\alpha)$, the integral is
\[
 2\sum_{k\ge1}\sum_{\alpha=1/2,\,1/3}
            \int_0^1\frac{h_\alpha(v)}{(k+v)^3}\,dv .
\]
Integrate on the three linear pieces. The derivative is $1,0,-1$
with breakpoints $\alpha,1-\alpha$. Thus twice the integral
for $(k,\alpha)$ is
\[
 \frac1k-\frac1{k+\alpha}-\frac1{k+1-\alpha}+\frac1{k+1}.
\]
For $H_n=\sum_{j=1}^n1/j$ the common positive sum through
$k=N$ is $2H_N+1/(N+1)-1$. The terms to subtract in the
two cases sum respectively to
\[
  4H_{2N+1}-2H_N-4,\qquad
  3H_{3N+2}-H_N-9/2 .
\]
These follow by deleting the even terms, respectively multiples
of three. Taking $N\to\infty$ using $H_{dN+O(1)}-H_N\to\log d$
gives $3-4\log2$ and $7/2-3\log3$ from the two expressions for
twice the integrals. The sum of these two limits is the desired integral, since
the change of variable above has already supplied the factor two.
\end{proof}

\section{Retaining the rank bound after extraction}
\label{sec:retained}

In the Bernoulli case the two divisibilities of
Section~\ref{sec:regbern} can be used together. One must control
the entries left after division, including at the intersections of
the changed rows and columns. We first do this by evaluating the
original rational functions slightly away from their poles.
In this section $p>5$, $c$ is defined modulo $p$, and
$A=4$. We use $D_a=L(M_a)$ and the set $\mathcal J$ of
Lemma~\ref{lem:regbern}. An equality modulo $p$ between rational
numbers with poles will mean that their \emph{difference} belongs
to $p\Zp$.

\subsection{Evaluations with the endpoints shifted}

For a positive integer $n<p/2$ put
\[
 S=S_p=\{t\in\Z:p/4<t<p/3\},\qquad
 T_n=\{t\in\Z:p/3<t\le n\}.
\]
For any rational function $P$ whose poles are among
$\{\pm1,\ldots,\pm n\}$ put
\[
 \mathcal L_n(P)=\sum_{t\in S}P(t-p/4)
   +\sum_{t\in T_n}\big(P(t-p/4)-P(t-p/3)\big).
\]
The rational arguments here are never integers.

\begin{lemma}\label{lem:finiteparts}
Suppose $p$ is a matching prime. For $a,b\le n$ and $j,l\in\{1,2\}$,
the unscaled entry in the full label list at any $m\ge n$ satisfies
\[
     K_{(a,j),(b,l)}-\mathcal L_n(E_{a,j} O_{b,l})\in p\Zp .
\]
This formula uses only the indicated labels, so the ambient $m$
can exceed $n$.
\end{lemma}
\begin{proof}
For $1\le v\le n$ and $k\ge1$ write
$G_{v,k}=F_{v,k}(1/3)-F_{v,k}(1/4)$. Define
\[
 Z_k(h)=
 \begin{cases}h^{-k},& h\in\Z\setminus\{0\},\\0,&h=0,\end{cases}
 \qquad
 O^0_{v,k}(t)=Z_k(t+v)-(-1)^k Z_k(t-v).
\]
Thus at $t=v$ the expression retains the finite summand
$(2v)^{-k}$. For $d=3,4$ let
\[
 B_d=\sum_{p/d<h<p/d+v}Z_k(h)
        +(-1)^k\sum_{p/d-v<h<p/d} Z_k(h).
\]
Translating the two sums on the interval $S$ by $v$ and $-v$
and subtracting their boundary sums gives the exact identity
\[
 \sum_{t\in S} O^0_{v,k}(t)
   =(1-(-1)^k)\sum_{t\in S}t^{-k}+B_3-B_4 .
\]
This remains valid when the translated intervals are disjoint,
by subtraction of partial sums. Write $p=dQ+\epsilon$,
$\epsilon\in\{1,-1\}$, and put $h=Q+\epsilon i$ as in the
proof of~\eqref{eq:rankouter}. The omitted $h=0$ corresponds
to $|i-1/d|=p/d$. All other $h$ in the two boundary sums have
$0<|h|<p$ since $v<p/2$ and $p/d\le p/3$. Hence
\[
 B_d\equiv F_{v,k}(1/d)-{\bf1}_{v>p/d}(d/p)^k
      \pmod p.
\]
For any $t\in S\cup T_n$, $t+v<p$ and $|t-v|<p$.
Consequently
\[
 O_{v,k}(t-p/d)\equiv O^0_{v,k}(t)
                       -{\bf1}_{t=v}(d/p)^k\pmod p .
\]
Indeed the singular summand at $t=v$ is
$-(-1)^k(-p/d)^{-k}=-(d/p)^k$ exactly. On $T_n$ the finite
summands cancel between the two evaluations modulo $p$.
The singular corrections at $v\in S$ and $v\in T_n$ now restore
precisely the terms omitted in $B_3-B_4$. It follows that
\[
 \mathcal L_n(O_{v,k})\equiv
 G_{v,k}+(1-(-1)^k)\sum_{t\in S}t^{-k}\pmod p .
\]
All nonzero pole differences for $a,b\le n$ are units at $p$.
We can therefore sum against the integral partial fraction
coefficients $\gamma_{v,k}$. The order-one terms in the interior
sum cancel, and the order-three terms contribute
$10c\sum_v\gamma_{v,3}$ by~\eqref{eq:rankintervals} and matching
at $p$. Orders two and four contribute zero to that sum.
This is the required formula.
\end{proof}

\subsection{The transformed matrix}

Remove the unit denominator of $c$ from the rows of $K^\sharp$.
For each $a\in\mathcal J$ replace the two factors $D_a,D_a^2$
on both sides by $p,p^2$ up to units and perform the operations
of Lemma~\ref{lem:regbern}, including the divisions by $p$.
Denote the resulting matrix by $N'$. In terms of the original
unscaled functions the new pair is
\begin{equation}\label{eq:transformedpair}
       pP_{a,1},\qquad pP_{a,2}-4P_{a,1}
          \qquad (P=E\ \text{or}\ O).
\end{equation}
At the remaining shifts the functions are $D_a^jP_{a,j}$.
Thus $N'$ is integral by the cited lemma, and
\begin{equation}\label{eq:additionaldefect}
 v_p(\Delta)\ge 2|\mathcal J|+r-\operatorname{rank}_{\mathbb F_p}(N'\bmod p).
\end{equation}
In fact the transformation in~\eqref{eq:transformedpair} has
determinant $p^2$ in place of a factor of valuation three on
each side.

For a matching prime, take $n=\min(m,(p-1)/2)$ and retain all
labels of $N'$ with shift at most $n$. Their number is
$h=\min(r,2n)$. The coefficients of the new functions in the
original functions lie in $\Zp$, so Lemma~\ref{lem:finiteparts}
still applies to every pair of transformed functions by linearity.
We check that the individual evaluations are integral. Except
at $t=a$ the denominators are units. At $t=a$ in $T_n$ one has
$p\mid D_a$ and $a\notin\mathcal J$, so $D_a^j$ clears either
endpoint evaluation. At $t=a$ in $S$ the only argument is
$a-p/4$. For an unchanged label $p\mid D_a$ because $4a>p$.
For a changed pair write $\sigma=1$ for $E$ and $\sigma=-1$ for
$O$. The polar terms of $P_{a,1}$ and $P_{a,2}$ at this
argument are $\sigma4/p$ and $\sigma16/p^2$ respectively.
In the second expression of~\eqref{eq:transformedpair} they cancel,
and the first expression is integral as well.

The retained block is therefore a sum modulo $p$ of at most
$|S|+2|T_n|$ outer products. Restoring $r-h$ labels on each
side increases the rank by at most $2(r-h)$. Formula
\eqref{eq:additionaldefect} yields
\[
 v_p(\Delta)\ge
 2|\mathcal J|+\max(0,2h-r-|S|-2|T_n|).
\]
For $p>2m$ this last maximum is
$\max(0,2m-p/12-2\max(0,m-p/3))+O(1)$.
For $p<2m$ it is $\max(0,19p/12-2m)+O(1)$,
since $h=p-1$, $|T_n|=p/6+O(1)$ and $r=2m+O(1)$.
This proves, uniformly at every matching prime,
\begin{equation}\label{eq:retainedbound}
     v_p(\Delta)\ge m\big(U(p/m)+w_*(p/m)\big)-O(1).
\end{equation}
For this calculation the change of labels was made
\emph{before} taking the smaller block. In particular the factors
$D_a$ and the test $a+m<p$ in $\mathcal J$ use the original $m$
even when $p<2m$.

\subsection{Collisions between opposite shifts}\label{sec:collision}
The cost of putting the last labels back can be reduced. At
a matching prime in the range $m<p<2m$, these labels come in pairs
with shifts already present. Their interaction with the remaining
labels can be controlled simultaneously.

\begin{proposition}\label{prop:collisions}
For every matching prime $p>5$ in the Bernoulli case,
\[
 v_p(\Delta)\ge m\big(U(p/m)+W(p/m)\big)-O(1)
\]
with absolute error, where
\[
 W(x)=
 \begin{cases}
   \max(0,23x/12-2),&0\le x\le 3/2,\\
   7x/12,&3/2<x\le 3,\\
   \max(0,2-x/12),&x>3.
 \end{cases}
\]
\end{proposition}
\begin{proof}
For $p\le m$ or $p>2m$ this follows from~\eqref{eq:retainedbound}.
Assume $m<p<2m$ and put $s=p-m$. We may compute the rank
bound with all $2m$ labels and then delete the last row and
column if $r=2m-1$. Indeed $m>p/2$ implies $m\notin\mathcal J$,
and adding the last label does not change any transformation.

\emph{Step 1. The partition of the labels.}
Call shifts $1\le a<s$ small. The others are grouped into pairs
\[
   (t,b),\qquad s\le t\le (p-1)/2,\qquad b=p-t .
\]
Each group has four labels, two at each shift. Only small
shifts can belong to $\mathcal J$. For each shift $v\ge s$
one has $p\le m+v\le M_v\le4m<p^2$, since $p>5$.
Thus we can use $p^j$ in place of $D_v^j$ on the two sides
without changing rank. Write $N''$ for this unit rescaling of
$N'$. For $v<p$ put
\[
         g_k(v)=p^kG_{v,k}\bmod p,\qquad k=1,2,3,4.
\]
The expression is integral since $|di-1|<dv<4p<p^2$
for $d=3,4$. When $p/3<v<2p/3$ the only singular denominator
at each endpoint is $|di-1|=p$. Indeed $d=3$ gives $3v<2p$
and $d=4$ gives $4v<3p$, with $|4i-1|$ odd. Thus
\begin{equation}\label{eq:collisionsingular}
 g_k(v)=3^k-4^k\quad(p/3<v<2p/3),\qquad
 g_k(v)=0\quad(v<p/4).
\end{equation}

\emph{Step 2. Entries between different groups.}
Two shifts in different groups never add to $p$, and their
difference is a unit. All partial fraction coefficients are
therefore integral. At either pole the order is bounded by
the order of the corresponding label. After multiplication
by $p^{j+l}$ every contribution is zero modulo $p$, including
the rational correction, since both orders are positive.
In particular the rectangle between any two different groups
vanishes.

Write $\widetilde E_i,\widetilde O_i$ for the transformed
functions at a small label $i=(a,j)$, with the convention of
\eqref{eq:transformedpair}. If $v\ge s$, then $a+v<p$ since
$a<s$ and $v\le m$. For $l=1,2$ we have
\begin{align}
 N''_{i,(v,l)}&\equiv g_l(v)\widetilde E_i(v),&
 N''_{(v,l),i}&\equiv-g_l(v)\widetilde O_i(v)\pmod p .
 \label{eq:collisionlinks}
\end{align}
To check this, first take a single order $j$ at $a$. The
highest pole at $-v$ has coefficient $E_{a,j}(-v)$ or
$O_{a,j}(-v)$, respectively, giving the two signs. Every lower
order at $-v$ is killed by $p^l$, as is the rational correction.
At $-a$ the terms for an unchanged label are integral even
before multiplication by $p^l$ because $D_a^j$ clears them.
For a changed label the first function has the same property.
For the second function and a regular partner $P$ at $-a$,
the two pole terms before multiplication by $p^l$ are
\[
       P(-a)\big(pG_{a,2}-4G_{a,1}\big)
                    +P'(-a)pG_{a,1}.
\]
Both brackets are integral, since for $a\in\mathcal J$ one
has $G_{a,k}=-(4/p)^k+O(1)$ in the $p$-adic sense.
The partner is the unscaled function at $v$, with both its value
and derivative integral at $-a$. This proves~\eqref{eq:collisionlinks}.

\emph{Step 3. The contribution of a group above the interval.}
Suppose $t>p/3$. Both $t$ and $b=p-t$ belong to
$(p/3,2p/3)$. Let $P$ be the permutation of the four labels
interchanging $t$ with $b$ at equal orders. Denote by $H$ the
four by four block on these labels, reduced modulo $p$. We claim
that $PHP^{-1}=H$. For the two diagonal subblocks the order
$j+l$ term has coefficient one, so the reductions are
$g_{j+l}(t)$ and $g_{j+l}(b)$, equal by~\eqref{eq:collisionsingular}.
Lower terms vanish since $2t$ and $2b$ are units.

For completeness, in a row at $t$ of order $j$ and a column at
$b$ of order $l$, expand
\[
 ((z+t)^{-j}+(-1)^j(z-t)^{-j})
 ((z+b)^{-l}-(-1)^l(z-b)^{-l}).
\]
At $-t$ only the term involving $(z-b)^{-l}$ in the second
factor can give a nonzero contribution after scaling. Its
coefficient at order $k$, $1\le k\le j$, is
\[
 -(-1)^l(-p)^{-l}\binom{l+j-k-1}{j-k}p^{-(j-k)}
   =-\binom{l+j-k-1}{j-k}p^{-(j+l-k)} .
\]
Here $z-b=-p+(z+t)$. At $-b$ the corresponding term is
$(-1)^j(z-t)^{-j}(z+b)^{-l}$ and the coefficient at order
$k$, $1\le k\le l$, is
$\binom{j+l-k-1}{l-k}p^{-(j+l-k)}$. Terms from a unit
difference have integral coefficients and vanish after scaling.
The rational correction also vanishes, since a coefficient at
order three has valuation at least $3-j-l$ before scaling.
Hence the cross entry is congruent to
\[
   -\sum_{k=1}^j\binom{l+j-k-1}{j-k}g_k(t)
   +\sum_{k=1}^l\binom{j+l-k-1}{l-k}g_k(b).
\]
Interchanging the shifts leaves this expression unchanged by
\eqref{eq:collisionsingular}, proving the claim.

Let $C$ be the columns from this group on the small rows and
$R$ the rows from this group on the small columns. By
\eqref{eq:collisionlinks}, $CP=C$ and $PR=-R$, since
$\widetilde E_i$ is even, $\widetilde O_i$ odd and $b\equiv-t$.
The matrix with entries in this group and its two adjoining
rectangles, zero elsewhere, has rank at most four. Indeed the
two eigenspaces of $P$ have dimension two each. In the order
small, positive, negative its relevant part is
\[
 \begin{pmatrix}
  0&C_+&0\\
  0&H_+&0\\
  R_-&0&H_-
 \end{pmatrix}.
\]
Only two columns and two further rows are needed to support it.

\emph{Step 4. The remaining groups.}
If $t<p/4$, then $g_k(t)=0$ for all $k$. Both its links to
the small labels and its diagonal block are zero. Only the
two rows and two columns at $b$ are needed, so the rank cost
of the group is again at most four.

If $t\in S$, combine the group with the single outer product at
$t-p/4$ in the small block. We justify the use of that product
even if $t$ is larger than every small shift. Apply
Lemma~\ref{lem:finiteparts} to the small labels with $n=s-1$
when $s>1$. All the nodes in $S$ occur in that formula, also
when their index exceeds $n$. The evaluations are integral by
the argument following~\eqref{eq:additionaldefect}. If $s=1$
the small block is empty and we use empty vectors.
At this particular $t$, every small shift $a$ has $a<t$ and
$a+t<p$. The evaluation vectors therefore reduce to
\[
        e=(\widetilde E_i(t))_i,\qquad
        o=(\widetilde O_i(t))_i
\]
over the small labels. By~\eqref{eq:collisionlinks} each column
from the group on small rows is a multiple of $e$, since
$b\equiv-t$ and $\widetilde E_i$ is even. Including the product
$eo^{\mathsf T}$ leaves the small rows of this contribution
of rank at most one. The four rows of the group cost at most
four more. Thus the total cost is at most five, of which one
has already been allowed for the node in $S$.

\emph{Step 5. Addition of the ranks.}
The remaining terms on the small labels have rank at most one
per unused node of $S$ and at most two per element of $T_{s-1}$,
with the latter set empty for $s=1$. Adding the preceding
bounds, including the nodes of $S$ used in Step 4, gives
\[
 \operatorname{rank}(N''\bmod p)
 \le |S|+2\max(0,s-1-\lfloor p/3\rfloor)
                +4\big(m-\lfloor p/2\rfloor\big).
\]
For $p\le 3m/2$ this is $p/12+4m-2p+O(1)$.
For $p>3m/2$ there is the additional $2(2p/3-m)+O(1)$.
Subtracting from $r=2m+O(1)$ gives respectively
$23p/12-2m+O(1)$ and $7p/12+O(1)$. Use the nonnegativity
of the deficiency and~\eqref{eq:additionaldefect} to conclude.
\end{proof}

The file \texttt{finite\_parts.py} checks the shifted evaluation
identity after extraction at both sides for the actual principal
blocks, including the case $p<2m$. The independent block identities
used in the rank estimate of Proposition~\ref{prop:collisions}
are checked in \texttt{collision\_check.py}. Both scripts use
rational interpolation from \texttt{interpolate\_audit.py} to
construct the initial entries. The proofs do not depend on the
test ranges.

\section{Bounds at coupled cutoffs}\label{sec:coupled}

We first give bounds using only cutoffs at matching primes.
In the notation of Theorem~\ref{th:main}, the two preliminary
lower bounds are strictly greater than $487/2000$ for $b_p$ and
$9/50$ for $f_p$. The argument
is given together for both residues. The count at a cutoff determines
which part of the rank estimate must be used at smaller cutoffs.
All logarithms in the proof are natural.

\subsection{A bound that also holds at the smaller matching primes}

Take the extremal sequence of Theorem~\ref{th:strongdensity} for
the residue under consideration. Put $u=1-\lambda$ and let $q$
be the last matching prime as there. For $0\le x\le24$ set
\[
 M_X(x)=\frac{24}{q}
 \sum_{\substack{5<p\le xq/24\\p\ {\rm matching}}}\log p.
\]
The target remains $c_X$ throughout. After passage to a subsequence
these functions converge uniformly to a nondecreasing function $M$
with $M(0)=0$ and
\begin{equation}\label{eq:mcaps}
 0\le M(t)-M(s)\le t-s\quad(0\le s\le t\le24),\qquad
 M(x)\le ux,\quad M(24)=24u.
\end{equation}
Indeed, select a subsequence converging at all rational points
of this interval. The prime number theorem bounds the limiting
increments there by the interval lengths. Extension by continuity
and a finite rational grid, using monotonicity of the original
functions, give uniform convergence. At any fixed $x>0$ the
target still has logarithmic height $o(xq/24)$. The extremal
definition of $\lambda$ and the passage to logarithmic weights in
Theorem~\ref{th:strongdensity} give $M(x)\le ux$. The extremal
proportion at $q$ gives equality at $24$.

Use the following weights $g$ and budgets $C$:
\begin{itemize}
\item For Fermat quotients, take $g=w$ in
Theorem~\ref{th:strongdensity} with $A_0=4$. Its graph joins
$(24/11,0),(4,5/3),(24,0)$ and is zero elsewhere.
Put $C=13/2+4\log2+3\log3$.
\item For Bernoulli residues, take $g=W$ from
Proposition~\ref{prop:collisions} and $C=13-5/6$. Every prime
with defined target contributes the weight $U$ of
Lemma~\ref{lem:regbern}, and a match contributes $W$ in addition.
\end{itemize}
A point $y>0$ in the support of the measure $dM$ is a limit of
rescaled matching primes $24q'/q$. This follows by taking shrinking
neighborhoods of positive limiting mass and a diagonal subsequence.
We also allow $y=24$, by taking $q'=q$.
We claim that
\begin{equation}\label{eq:scale}
    \int_0^y g(24x/y)\,dM(x)\le Cy/24
\end{equation}
at each such point. Construct a new determinant at $q'$ with
$m'=q'/24+O(1)$, always using $c_X$. The height upper bound
is $(13+o(1))(m')^2$ since $q'$ is comparable to $X$. In the
Bernoulli case subtract the unconditional contribution from
Lemma~\ref{lem:regbern} as before. For Fermat quotients subtract
the contribution from Lemma~\ref{lem:oddblock}. It is supported
up to $2m'$ and the other weight starts at $24m'/11>2m'$.
The prime number theorem gives the amount to subtract, divided
by $(m')^2$, as
\[
 \lim\frac1{m'}\sum_{\substack{\sqrt{6m'}<p\le r'\\p\nmid k_X}}
                  U_F(p/m')\log p
   =\int_0^2U_F(x)\,dx=\frac{13}2-4\log2-3\log3.
\]
Here $r'=2m'+O(1)$ is the new size. The bounded continuous
function on $[0,2]$ is integrable by ordinary Riemann sums.
The discarded primes have total weight $o(m')$, including the
divisors of $k_X$. Thus the sum of $g(p/m')\log p$ over matches
is at most $(C+o(1))m'$. Multiplying by $24/q$ gives
\eqref{eq:scale} by uniform convergence of $M_X$ and continuity
of the piecewise linear weight, extended by zero off its support.
This construction is pointwise in $y$. It does not assume a
single determinant of every possible size is nonzero.

\subsection{An inequality on every scale}
\begin{lemma}\label{lem:recursive}
Let $g$ be continuous and nonnegative on $[0,24]$, zero
at the endpoints. For $0<v<H$ suppose that
$\{x:g(x)>v\}=(\ell(v),24-12v)$.
Suppose the increasing branch from $a=\ell(0+)$ to
$b=\ell(H-)$ has slopes $h_1\ge\cdots\ge h_j>0$
on the consecutive intervals $[b_{i-1},b_i]$, with $b_0=a$, $b_j=b$.
Set $h_{j+1}=0$, $\delta_i=h_i-h_{i+1}$, $\theta=1-H/2$, and
\begin{align*}
 I&=\int_0^H (24-\ell(v))\,dv,&
 J&=\int_0^H12v\,dv=6H^2,\\
 G&=\tfrac12\sum_{i=1}^j\delta_i(b_i-a)^2,&
 E&=\tfrac1{48}\sum_{i=1}^j\delta_i b_i^2.
\end{align*}
Assume $0<\theta b\le a$ and $E\le1$. If $M$ satisfies
\eqref{eq:mcaps} and \eqref{eq:scale} at $24$ and all
positive support points of $dM$, then
\begin{equation}\label{eq:recursive}
                u I-J+u(1-u)G\le C.
\end{equation}
\end{lemma}

\begin{proof}
\emph{Step 1. Signed contribution of the selected levels.}
Write $\lambda=1-u$ and $\mathcal A(x)=ux-M(x)\ge0$. Put
\[
 P(y)=\frac{24}{y}\int_0^H\mathcal A(y\ell(v)/24)\,dv
 \quad(0<y\le24),\qquad D=C-uI+J.
\]
Let $\mathcal S$ consist of $24$ and all positive support points
of $dM$. At $y\in\mathcal S$, integrate the mass between
$L=y\ell(v)/24$ and $T=y(1-v/2)$. Continuity of $M$ makes
the endpoints immaterial. We have
\begin{align*}
 M(T)-M(L)
 &=u(T-L)+\mathcal A(L)-\mathcal A(T)\\
 &=\frac{y}{24}\big(u(24-\ell(v))-12v\big)
    +\mathcal A(L)+\lambda(y-T)-\mathcal A(T).
\end{align*}
This identity holds even if the term in parentheses is negative.
The omitted levels above $H$ have nonnegative mass.
Tonelli's theorem and~\eqref{eq:scale}, with $dv=-2\,dT/y$, give
\begin{equation}\label{eq:precurse}
 P(y)+\frac{48}{y^2}\int_{\theta y}^y
       \big(\lambda(y-x)-\mathcal A(x)\big)\,dx\le D .
\end{equation}
At $y=24$ the integrand is nonnegative since it equals
$24-x-(M(24)-M(x))$ by~\eqref{eq:mcaps}. Hence $P(24)\le D$.
Let $P_*=\inf_{y\in\mathcal S}P(y)$ and $e=D-P_*\ge0$.
No attainment of the infimum is required.

\emph{Step 2. Integrals at a supported endpoint.}
For fixed $y\in\mathcal S$ the function
\[
 f_y(x)=\mathcal A(x)-\lambda(y-x)=x-M(x)-\lambda y
\]
is nondecreasing by the bound on increments in~\eqref{eq:mcaps}.
Its integral on $[\theta y,y]$ is at least $-e y^2/48$
by~\eqref{eq:precurse}. For $\theta y\le c<y$, its mean on
$[c,y]$ is at least its mean on $[\theta y,y]$.
Multiplying by $y-c$ and using $(y-c)/(y-\theta y)\le1$ gives
\[
 \int_c^y \mathcal A(x)\,dx
       \ge\frac{\lambda}{2}(y-c)^2-\frac{e y^2}{48}.
\]
The inequality is also true for $c=y$.

\emph{Step 3. Arbitrary endpoints.}
Take $0<y\le24$ and $\theta y\le c\le y$.
If $[c,y]$ meets $\mathcal S$, let $z$ be its last such point.
This exists since $c>0$ and the support is closed.
Otherwise put $z=c$. On $[z,y]$ the function $M$ is constant
by continuity and absence of mass in the open interval. Hence
$\mathcal A(x)=\mathcal A(z)+u(x-z)\ge u(x-z)$ there.
On $[c,z]$ use Step 2 since $c\ge\theta y\ge\theta z$,
or use zero for the integral when $z=c$. Adding yields
\begin{align*}
 \int_c^y \mathcal A(x)\,dx
 &\ge \tfrac12\big(\lambda(z-c)^2+u(y-z)^2\big)-e y^2/48\\
 &\ge \tfrac12 u\lambda(y-c)^2-e y^2/48.
\end{align*}
The difference of the two right sides is
$(z-c-u(y-c))^2/2$, since $\lambda+u=1$.

\emph{Step 4. Apply the estimate back to $P$ itself.}
For any $y\in\mathcal S$ set $r=y/24$. Change variables
$x=r\ell(v)$ separately on each affine piece. Then
\[
 P(y)=r^{-2}\sum_i h_i\int_{r b_{i-1}}^{r b_i}\mathcal A(x)\,dx
     =r^{-2}\sum_i\delta_i\int_{ra}^{r b_i}\mathcal A(x)\,dx .
\]
Every integral fits Step 3 because $\theta b_i\le a$.
Using $\delta_i\ge0$ gives $P(y)\ge u\lambda G-eE$.
Taking the infimum, we get
$D=P_*+e\ge u\lambda G+(1-E)e\ge u\lambda G$.
This is exactly~\eqref{eq:recursive}.
\end{proof}

\subsection{Rational certificates for the preliminary bounds}

For Fermat quotients use the upper bound
$C_F^+=12568426/10^6$ for $13/2+4\log2+3\log3$.
Indeed for $z=(r-1)/(r+1)$ and $r=2,3$,
\[
 0<\log r-2\sum_{i=0}^{15}\frac{z^{2i+1}}{2i+1}
 \le\frac{2z^{33}}{33(1-z^2)} .
\]
This follows by integrating the geometric series for $2/(1-z^2)$
and bounding the remaining denominators below by $33$.
In the Bernoulli case put $C_B^+=73/6$.
Use the following truncations of the increasing branches.
\[
\begin{array}{c|c|c|c|c}
 & a &(b_i,h_i)\text{ in order} &H&u_0\\ \hline
 F&24/11&(26/7,11/12)&59/42&41/50\\
 B&24/23&(3/2,23/12),\ (237/100,7/12)&553/400&1513/2000
\end{array}
\]
These choices give $\theta=25/84$ and $247/800$, respectively,
and $\theta b<a$ in each case. Writing $v_i=g(b_i)$, evaluation
of $I$ uses
\[
 I=\sum_{i=1}^j (v_i-v_{i-1})
       \left(24-\frac{b_i+b_{i-1}}{2}\right).
\]
The quantities in Lemma~\ref{lem:recursive} are therefore
\[
\begin{array}{c|cccc}
  &I&J&G&E\\\hline
 F&95639/3234&3481/294&3481/3234&1859/7056\\
 B&57196797/1840000&917427/80000&1200003/1840000&83687/640000 .
\end{array}
\]
In particular $E<1$ and $I>G$. The derivative with respect to $u$
of the left side of~\eqref{eq:recursive} is
$I+(1-2u)G\ge I-G>0$ for $0\le u\le1$.
At the two proposed thresholds the excess over the upper bound is
\[
 u_0 I-J+u_0(1-u_0)G-C^+
   =\begin{cases}
       40493/269500000 & (F),\\
       35269397479/22080000000000 &(B).
     \end{cases}
\]
Both fractions are positive. Thus $u<u_0$ in each case.
Since $\lambda=1-u$ is the extremal lower limit of
Theorem~\ref{th:strongdensity}, this proves the preliminary bounds
for all admissible moving targets.

\section{Weighted densities on multiplicative intervals}
\label{sec:logwindow}

We next use the same determinant inequalities at the matching
primes themselves. This gives a different conclusion from
Theorem~\ref{th:main}, with different weights and a condition
on the height at the lower end of the interval.

\begin{theorem}\label{th:window}
Let $Y=Y(X)\to\infty$, $X/Y\to\infty$ and let $c_X=h_X/k_X$
be a common rational target in lowest terms with $k_X>0$
and $H(c_X)=o(Y)$. For $\xi_p=b_p$ or $f_p$ put
\[
 R_\xi(Y,X)=
 \frac1{\log(X/Y)}
 \sum_{\substack{Y<p\le X,\ p\nmid k_X\\
           k_X\xi_p\ne h_X\bmod p}}\frac{\log p}{p}.
\]
Then
\[
 \liminf R_b(Y,X)\ge\frac{57800}{167211}>\frac{69}{200},
 \qquad
 \liminf R_f(Y,X)\ge\frac{10291219}{41950000}>\frac{49}{200}.
\]
For each fixed target the same respective lower bounds hold for
the lower relative logarithmic densities, defined with weights
$1/p$ on $5<p\le X$ and denominator $\sum_{5<p\le X}1/p$.
\end{theorem}

\subsection{A convolution estimate}

Use $g$ and $C$ from Section~\ref{sec:coupled} and set
\[
 k(t)=24e^{-t}g(24e^{-t})\quad(t\ge0),\qquad k(t)=0\quad(t<0).
\]
This is a nonnegative Lipschitz function supported in $[0,L]$,
with $L=\log(24/a)$ where $a$ starts the increasing branch.
Let $A_0'=\int k(t)\,dt=\int g(x)\,dx$. Suppose
\begin{equation}\label{eq:cosbound}
 \int_{\mathbb R}k(t)\cos(\omega t)\,dt\ge -B
             \qquad(\omega\in\mathbb R)
\end{equation}
for a constant $B>0$. We show
\begin{equation}\label{eq:logratio}
                 \liminf R_\xi(Y,X)\ge\frac{A_0'-C}{A_0'+B}.
\end{equation}

\emph{Step 1. A bound at each atom.}
Let $\nu$ place mass $(\log p)/p$ at $\log p$ for each match in
$(Y,X]$, and write $Q=\nu(\mathbb R)$, $T=\log(X/Y)$.
At every matching $q$ in this interval,
\begin{align*}
 \int k(\log q-t)\,d\nu(t)
 &=\frac{24}{q}
   \sum_{\substack{Y<p\le q\\p\ {\rm matching}}}
        g(24p/q)\log p
 \le C+o(1).
\end{align*}
Indeed the determinant at $q$ gives this with $p\le q$ before
discarding the earlier nonnegative terms, by the proof
of~\eqref{eq:scale}. Replacing $m=q/24+O(1)$ by $q/24$ costs
$o(1)$ by Lipschitz continuity and $\sum_{p\le q}\log p=O(q)$.
The bound is uniform as $Y\to\infty$ because every sequence of
such $q$ has $H(c_X)=o(q)$, precisely the height assumption in
the determinant argument. Integrating against $\nu$ gives
\[
       \iint k(s-t)\,d\nu(t)\,d\nu(s)\le(C+o(1))Q .
\]

\emph{Step 2. Smoothing the atoms.}
Fix $0<\varepsilon<1/2$. Replace each mass by its uniform
distribution on the interval of length $\varepsilon$ immediately
to the right. Let $f$ be the resulting density, with $\int f=Q$.
For fixed $\varepsilon$ partial summation of the prime number
theorem gives, uniformly for $x\ge Y$,
\[
       \sum_{x<p\le e^\varepsilon x}\frac{\log p}{p}
           =\varepsilon+o(1).
\]
Indeed, with $\vartheta(t)=\sum_{p\le t}\log p$, the two endpoint
terms $\vartheta(t)/t$ cancel up to $o(1)$ and the integral of
$\vartheta(t)/t^2$ is $\varepsilon+o(1)$. The same estimate
applies for $x\ge Ye^{-\varepsilon}$. It follows that
$0\le f\le1+o(1)$ almost everywhere and $\int f^2\le(1+o(1))Q$.
On any fixed length interval the mass of $\nu$ is bounded
uniformly by the same calculation. Smoothing changes each
difference $s-t$ by at most $\varepsilon$, so the error in
the kernel is at most $\varepsilon\,\operatorname{Lip}(k)$.
Only pairs with $|s-t|\le L+1$ can contribute to this error,
and their total product mass is $O(Q)$. We obtain
\begin{equation}\label{eq:smoothed}
       \iint k(s-t)f(t)f(s)\,dt\,ds
                  \le(C+O(\varepsilon)+o(1))Q ,
\end{equation}
where the constant in $O(\varepsilon)$ is independent of $\varepsilon$.

\emph{Step 3. Fourier coefficients on a circle.}
Take period $P=T+2L+3$ and periodize $k$ and $f$.
Since the support of $f$ has length at most $T+\varepsilon$,
the integral in~\eqref{eq:smoothed} is unchanged on one period
with the periodized kernel. Write
$\widehat f_j=P^{-1}\int_0^P f(s)e^{-2\pi ijs/P}\,ds$ for the
coefficients of the periodic density, and
$K(\omega)=\int_{\mathbb R}k(t)e^{-i\omega t}\,dt$.
Convolution multiplies the $j$-th Fourier coefficient by
$K(2\pi j/P)$, using unnormalized integration over one period.
By Parseval's identity the integral is
\begin{align*}
 P\sum_{j\in\mathbb Z}\Re K(2\pi j/P)|\widehat f_j|^2
 &\ge A_0'Q^2/P-B\bigg(\int f^2-Q^2/P\bigg)\\
 &\ge (A_0'+B)Q^2/P-B(1+o(1))Q .
\end{align*}
Here $\widehat f_0=Q/P$ and the two terms of opposite frequency
combine into their real parts. Combine with~\eqref{eq:smoothed}
and divide by $Q$ if positive. For $Q=0$ the resulting upper
bound is automatic. Since $P/T\to1$, we may take the upper
limit in $X$, then let $\varepsilon\downarrow0$, to obtain
$\limsup Q/T\le(C+B)/(A_0'+B)$.
The total prime weight is $T+o(T)$ by partial summation, with
error bounded by $(T+2)\sup_{x\ge Y}|\vartheta(x)/x-1|$.
The omitted denominator primes cost at most
$(\log k_X)/Y=o(1)$. This proves~\eqref{eq:logratio}.

\subsection{Verifying the cosine bounds}

At a breakpoint $x$ let $d_x$ be the change in slope of $g$,
extending $g$ by zero on both sides. Changing variables in $K$
and integrating twice, piece by piece, gives
\[
 K(\omega)=\int_0^{24}g(x)(x/24)^{i\omega}\,dx
 =\frac{\sum_x d_x x^2 (x/24)^{i\omega}}
        {(1+i\omega)(2+i\omega)}.
\]
Indeed the second derivative of the zero extension is the sum
of masses $d_x$ at the breakpoints, and the second derivative
of $24^{-i\omega}x^{2+i\omega}/((1+i\omega)(2+i\omega))$
is $(x/24)^{i\omega}$. The pairs $(d_x x^2,24/x)$ and the
bounds to be checked are
\[
\begin{array}{c|l|cc}
 &(d_x x^2,24/x)&A_0'& B\\ \hline
 F&(48,1),(-16,6),(48/11,11)&200/11&47/10\\
 B&(48,1),(-6,8),(-3,16),(48/23,23)&945/46&369/100
\end{array}
\]
For example $A_0'$ is half the sum of the first coordinates.
Write $V$ for the sum of their absolute values, respectively
$752/11$ and $1359/23$. For $|\omega|\ge5$ we have
$|K(\omega)|\le V/25<B$. By evenness of the real part it
remains to consider $[0,5]$.

We give a finite rational certificate for this last step.
Its complete implementation is \texttt{spectral.py}.
At each $\omega=j/50$, $0\le j\le250$, and each pair $(c,r)$
in the appropriate row, use the following operations.
\begin{enumerate}
\item Write $r=2^d r_0$ with $1\le r_0\le2$. For $x=2,r_0$
set $z=(x-1)/(x+1)$ and
$S(x)=2\sum_{i=0}^{13}z^{2i+1}/(2i+1)$.
Use the lower bound $S(x)$ and upper bound
$S(x)+2z^{29}/(29(1-z^2))$ for $\log x$. Round the lower
bound of $d\log2+\log r_0$ down to a multiple $l_r$ of
$10^{-10}$. The two rational bounds give
$0\le\log r-l_r<2\cdot10^{-10}$ and $\log r<16/5$.
\item Form the Taylor polynomials of degree at most $79$ for
$\cos(\omega l_r)$ and $\sin(\omega l_r)$, denoted by $c_r,s_r$.
The absolute error per coordinate, including the logarithm,
is bounded by $10^{-9}+16^{80}/80!<2\cdot10^{-9}$.
Set $U=\sum c\,c_r$, $V_1=-\sum c\,s_r$.
Because the modulus of the denominator of $K$ is at least two,
a lower bound for its real part is
\[
 Z_j=\frac{(2-\omega^2)U+3\omega V_1}
             {(1+\omega^2)(4+\omega^2)}-2\cdot10^{-9}V .
\]
\item The least lower bounds on the grid, rounded down to
millionths, are $-4677485/10^6$ at $j=121$ for $F$ and
$-3665683/10^6$ at $j=104$ for $B$. These checks can be done
by accumulating the two Taylor polynomials from the highest
term down, using only rational numbers.
\end{enumerate}
Between grid points the absolute second derivative of $\Re K$
is at most $\int t^2 k(t)\,dt\le(16/5)^2 A_0'<216$.
The linear interpolation error on each interval is at most
$216/(8\cdot50^2)$, by the second derivative remainder formula.
Subtracting this error from the two grid bounds still gives
values above $-B$, proving~\eqref{eq:cosbound}.

\begin{proof}[Completion of the proof of Theorem~\ref{th:window}]
Substitute the table and the upper bounds $C_F^+,C_B^+$ into
\eqref{eq:logratio}. This gives the two fractions in the theorem.
For a fixed rational target take $Y=\log X$ first. The contribution
through $Y$ is $o(\log X)$ by partial summation. If $A(t)$ denotes
the sum of $(\log p)/p$ over exceptions up to $t$, we now know
$A(t)\ge(\kappa-o(1))\log t$ with the stated constant $\kappa$.
Partial summation again gives
\[
 \sum_{\substack{5<p\le X\\p\ {\rm exception}}}\frac1p
 =\frac{A(X)}{\log X}+\int_5^X\frac{A(t)}{t\log^2t}\,dt
 \ge(\kappa-o(1))\log\log X .
\]
The same formula for all primes gives the normalizing factor
$(1+o(1))\log\log X$. This proves the last assertion.
\end{proof}

For a fixed target these constants also bound the upper limit of
the ordinary exception proportions from below. Otherwise a
strictly smaller eventual upper bound on the proportion would
pass by partial summation to the $1/p$-weighted proportions.
The logarithmic statement alone cannot raise the ordinary lower
limit in Theorem~\ref{th:main}.

\section{Rank in characteristic zero and bounds at every scale}
\label{sec:allscales}

A matching prime of a prescribed size need not exist. There is
nevertheless a way to work with matrices of every size, even if
the target makes their determinant vanish. The argument uses
the difference between the endpoint sums at consecutive shifts
of the same parity in the Fermat case, and at consecutive integer
shifts in the Bernoulli case. This difference is independent
of the target.

\begin{theorem}\label{th:coranktwo}
For either construction let $K_m(c)$ be the full $2m$ by $2m$
matrix of Section~\ref{sec:densitytargets}, before clearing
denominators. For every $m\ge1$ and every $c\in\mathbb C$,
\[
                 \operatorname{rank}_{\mathbb C} K_m(c)\ge 2m-2.
\]
\end{theorem}

\begin{proof}
\emph{Step 1. A bilinear form on polynomials.}
Write $n=2m$ and let $h$ denote the largest pole order of an
individual function. The number of shifts is $N=n/h$.
In the Bernoulli case $(h,\delta)=(2,1)$ and in the Fermat
case $(h,\delta)=(1,2)$. Put
\[
 D(z)=\prod_{a=1}^N(z-a^2)^h,\qquad
 G_{a,k}=F_{a,k}(\beta)-F_{a,k}(\alpha).
\]
Define $T_{a,k}$ for $1\le k\le 2h$ by adding
$10c\,{\bf1}_{k=3}$ to $G_{a,k}$ in the first case and
$-2c\,{\bf1}_{k=1}{\bf1}_{a\ {\rm odd}}$ in the second.
For each $a$ prescribe a truncated power series $\Phi$ at $a$
and at $-a$ by
\begin{equation}\label{eq:jetsrank}
 \Phi(a+w)=\sum_{k=1}^{2h}(-1)^{k-1} T_{a,k}w^{k-1}
                    \pmod{w^{2h}},\qquad
 \Phi(-a+w)=\Phi(a-w)\pmod{w^{2h}} .
\end{equation}
Here $\Phi$ denotes local data. At $t=-a$, the residue of
$\Phi(t) O_{a,k}(t)\,dt$ is $T_{a,k}$. At $t=a$ the polar
coefficient of $O_{a,k}$ is $-(-1)^k$, so the residue is again
$T_{a,k}$. Thus half the sum of all these residues applied to
a product $E_{a,j}O_{b,l}$ is exactly the entry of $K_m(c)$ by
partial fractions.

Using $z=t^2$, choose a polynomial $H(z)$ of degree $<2n$
such that $H(t^2)$ represents the data in~\eqref{eq:jetsrank}.
Indeed, near $a$ the change of local variable
$z-a^2=2aw+w^2$ has invertible linear term. Interpolate the
resulting polynomials modulo $(z-a^2)^{2h}$ by the Chinese
remainder theorem. Evenness supplies the prescribed data at
$-a$. The even functions $E_{a,j}$ form a basis of the space of
$A(t^2)/D(t^2)$ with $\deg A<n$. The odd functions $O_{a,j}$
form a basis of $t B(t^2)/D(t^2)$ with $\deg B<n$. In each
case the numerator bound follows on multiplying by $D(t^2)$,
and the principal parts at the negative poles give independence.
Since $t\,dt=dz/2$ and there are two preimages above each $a^2$,
the bilinear form in these coordinates is
\[
       \mathcal B(A,B)=\tfrac12\sum_{a=1}^N
       \operatorname{Res}_{z=a^2}
       \frac{H(z)A(z)B(z)}{D(z)^2}\,dz .
\]

\emph{Step 2. What a large kernel would imply.}
For $\deg A<n$ let $P$ be the remainder of $HA$ modulo $D^2$.
Replacing $HA$ by $P$ in this formula leaves the finite residues
unchanged. Their sum before the factor $1/2$ is the coefficient
of $z^{-1}$ in $P(z)B(z)/D(z)^2$ at infinity. Consequently the
left kernel is identified with the space of pairs
\[
       \mathcal V=\{(P,A):\deg P,\deg A<n,\quad P\equiv HA\bmod D^2\}.
\]
In fact $\deg P<n$ makes that coefficient zero for every $B$
of degree $<n$. Conversely if $n\le d=\deg P<2n$, the choice
$B=z^{2n-1-d}$ gives the nonzero leading coefficient of $P$.
The identification is one-to-one since $P$ is uniquely determined.

Suppose $\dim\mathcal V\ge3$. For any two pairs in this space,
$P_1 A_2-P_2 A_1$ is divisible by $D^2$ and has degree $<2n$,
so is identically zero. Choose a nonzero pair and divide both
polynomials by their greatest common divisor to get $(P_0,A_0)$.
Here $A_0\ne0$ since $A=0$ forces $P=0$. Every pair is a polynomial
multiple $J(P_0,A_0)$ by coprimality, including the case $P_0=0$
where we take $A_0=1$. Let
\[
         L_0=\frac{D^2}{\gcd(D^2,P_0-HA_0)} .
\]
The congruence defining $\mathcal V$ is equivalent to $L_0\mid J$.
The allowed multiples of $(P,A)=L_0(P_0,A_0)$ therefore have
dimension $n-\max(\deg P,\deg A)$. In particular we have found
a pair with
\[
           A\ne0,\qquad \deg P,\deg A\le n-3 .
\]
The factor $L_0$ is needed because cancellation of a common
factor at an interpolation point could otherwise lose some
of the prescribed orders.

\emph{Step 3. A rational difference equation.}
For $x=\alpha,\beta$ and $a+\delta\le N$, enlarging $a$ by
$\delta$ adds the indices $-a$ and $a+\delta$ in $F_{a,k}(x)$.
They are the only new indices, since the old list runs from
$-a+\delta$ to $a$ in steps of $\delta$. The target corrections
are unchanged by this shift. Thus at each $a=1,\ldots,N-\delta$
we have
\[
 \Phi(t+\delta)-\Phi(t)\equiv R(t)\pmod{(t-a)^{2h}},
 \quad
 R(t)=\frac1{t+\beta}+\frac1{t+\delta-\beta}
      -\frac1{t+\alpha}-\frac1{t+\delta-\alpha}.
\]
This follows by expanding each reciprocal at $t=a$.
Since $R(-t-\delta)=-R(t)$ and the prescribed data are even,
the same congruence holds to order $2h$ at every
$-a-\delta$ for these $a$.

Set $U(t)=P(t^2)$, $V(t)=A(t^2)$. The congruence for $(P,A)$
gives $U-\Phi V=0$ to order at least $2h$ at all $\pm a$ in
the list. Cross multiplication shows that
\[
 U(t+\delta)V(t)-U(t)V(t+\delta)-R(t)V(t+\delta)V(t)
\]
vanishes to order $2h$ at the two sets of points just described,
even when $V$ vanishes there. No denominator of $R$ vanishes
at an integer. Multiplying by the four linear denominators
gives a polynomial of degree at most $4(n-3)+3=4n-9$.
Indeed the leading terms of the first two products cancel
and the numerator of $R$ has degree at most three.
The zeros counted with multiplicity number at least
\[
             4h(N-\delta)=4n-8 ,
\]
because $h\delta=2$. We conclude that this polynomial is zero.

It follows that $W=U/V$ is a rational solution of
$W(t+\delta)-W(t)=R(t)$. This is impossible. In each orbit
$z+\delta\mathbb Z$, the sum of the residues of a difference
$W(t+\delta)-W(t)$ is zero by telescoping the finitely many
nonzero residues. The four simple poles of $R$ all lie in the
open interval $(-\delta,0)$ and are distinct in both cases.
The orbit through $-\beta$ has residue sum one. The contradiction
proves the asserted rank bound.
\end{proof}

\begin{proposition}\label{prop:fermatfull}
In the Fermat case every complex target gives corank at most
one. Every real target gives an invertible matrix. For a real
target the same holds for any principal submatrix.
\end{proposition}

\begin{proof}
\emph{Complex targets.}
Use the notation of Theorem~\ref{th:coranktwo} with $h=1$,
$\delta=2$. If the kernel has dimension at least two, Step 2
gives $\deg P,\deg A\le n-2$. The polynomial of Step 3 has
degree at most $4n-7$ in this case. Indeed
$U(t+2)V(t)-U(t)V(t+2)$ is a sum of differences
\[
         (t+2)^{2i}t^{2j}-t^{2i}(t+2)^{2j},
                     \qquad i,j\le n-2 .
\]
The terms with $i=j$ vanish. Otherwise $i+j\le2n-5$
and the leading powers cancel. After multiplication by the four
denominators the degree is at most $4n-7$. The numerator
of $R$ has degree at most one, since both the $1/t$ and the
$1/t^2$ coefficients at infinity vanish. This gives the same
bound for the remaining product.

There is one more pair of interpolation points linked by this
shift, from $-1$ to $1$. We have $R(-1)=0$ and
\[
    R'(-1)=-2\big((1-\beta)^{-2}-(1-\alpha)^{-2}\big)
          =-2G_{1,2}.
\]
These are the constant and linear coefficients of
$\Phi(1+w)-\Phi(-1+w)$ by~\eqref{eq:jetsrank}. The polynomial
therefore has a double zero at $-1$ in addition to the $4n-8$
zeros counted previously. This again forces the impossible
rational difference equation.

\emph{Real targets.}
Write $G_{a,k}=F_{a,k}(1/2)-F_{a,k}(1/3)$. By
\eqref{eq:Fentries}, conjugating $K_m(c)$ by the diagonal
matrix with entries $\sqrt a$ (its inverse on the left) gives
a real symmetric matrix with diagonal $G_{a,2}$ and off-diagonal
entries
\[
         \frac{2\sqrt{ab}}{b^2-a^2}(T_a-T_b).
\]
For $a,b$ of the same parity the correction involving $c$
cancels. We estimate each of the two parity blocks separately.
Writing $x=a+1\ge2$, the recurrence in Step 3 gives
\[
 R(a)=\frac{-7x/18}{(x^2-1/4)(x^2-4/9)},\qquad
 R'(a)=\frac{(7/18)(3x^4-(25/36)x^2-1/9)}
                  {(x^2-1/4)^2(x^2-4/9)^2}.
\]
The product in the first denominator is at least $(5/6)x^4$.
Hence $|R(a)|\le 1/(2x^3)$ and $0<R'(a)\le 2/x^4$.
By convexity, for $k>1$,
\[
  \sum_{j\ge0}(a+1+2j)^{-k}
      \le \tfrac12\int_a^\infty t^{-k}\,dt
      =\frac{a^{1-k}}{2(k-1)} .
\]
The increments of $G_{a,1}$ and $G_{a,2}$ in steps of two are
$R(a)$ and $-R'(a)$, respectively. For $a<b$ of the same
parity we obtain
\[
 |G_{b,1}-G_{a,1}|\le 1/(8a^2),\qquad
 0<G_{a,2}-G_{b,2}\le 1/(3a^3).
\]
Since $G_{1,2}=7/4$ and $G_{2,2}=4+4/9-9-9/25<-4$,
the odd diagonal entries exceed one and the even ones are
below $-4$.

The absolute value of each same-parity off-diagonal entry with
$a<b$ is at most $1/(8a^2(b-a))$ because $2\sqrt{ab}\le a+b$.
The sum of squares of all such entries, counting both orders,
is bounded by
\[
 \frac2{64}\sum_{a\ge1}a^{-4}\sum_{j\ge1}(2j)^{-2}<1 .
\]
For example each sum of $k$th inverse powers over all positive
integers is at most $1+1/(k-1)$ by integral comparison.
The operator norm of the off-diagonal part of each parity
block is bounded by this Frobenius norm, hence is less than one.
The odd block $P$ is positive definite and the even block $N$
negative definite. These conclusions persist on principal
submatrices. For any real mixed block $B$, the Schur complement
$N-B^{\mathsf T}P^{-1}B$ is negative definite. This proves
invertibility, including the one-parity cases directly.
\end{proof}

\begin{theorem}\label{th:allscale}
Use the two pairs $g,C$ of Section~\ref{sec:coupled}, with $g$
extended by zero. For any real $Z\to\infty$ and any reduced
rational target $c$ with $H(c)=o(Z)$, one has
\begin{equation}\label{eq:allscale}
 \frac{24}{Z}\sum_{\substack{5<p\le Z\\p\ {\rm matching}}}
              g(24p/Z)\log p\le C+o(1).
\end{equation}
This holds without requiring that $Z$ be a prime or a limit
of nearby matches.
\end{theorem}

\begin{proof}
Take $m=\lfloor Z/24\rfloor$, $n=2m$ and the full integer
matrix $K^\sharp$ for this $m$ and $c$. By
Theorem~\ref{th:coranktwo} it has a nonzero minor $\Delta_0$
of size $n-d$ with $0\le d\le2$. Choose one such minor once
for all primes. The upper bound
$\log|\Delta_0|\le(13+o(1))m^2$ follows as in
\eqref{eq:rankupper} by bounding the retained clearing factors
by the full products, with the extra height cost
$O(mH(c))=o(m^2)$.

We justify the lower bounds for this minor, whose rows need not
agree with its columns. If an integral $n$ by $n$ matrix has
rank deficiency $e$ modulo $p$, every minor of size $n-d$ has
valuation at least $e-d$. This follows by the same rank estimate
on that submatrix. In the Fermat case all divisibilities used in
\eqref{eq:scale} came from rank deficiencies of the full matrix,
at disjoint ranges of primes. Thus the loss per prime is bounded
by $d$.

In the Bernoulli case the extraction was two-sided. Locally at
each $p>5$ with defined target we have
\[
       K^\sharp=L N' R_1
\]
where $N'$ is the integral matrix preceding
\eqref{eq:additionaldefect} and $L,R_1$ are integral and
invertible over $\mathbb Q_p$. Each of the latter matrices
has rank deficiency $|\mathcal J|$ modulo $p$.
Indeed, up to unit scalings, undoing a changed
pair of rows multiplies the new second row by $p$ and adds four
times the first row. The column operation is the transpose.
Consequently each minor of $L$ or $R_1$ of size $n-d$ has
valuation at least $|\mathcal J|-d$.
Applying Cauchy--Binet twice and writing $e$ for
the rank deficiency of $N'$ gives
\[
             v_p(\Delta_0)\ge 2|\mathcal J|+e-3d .
\]
Thus Lemma~\ref{lem:regbern} still supplies $mU(p/m)-O(1)$
at every defined comparison. At a match the proof of
Proposition~\ref{prop:collisions} bounds $e$ itself below by
$mW(p/m)-O(1)$, giving the additional weight required here.

The errors summed with weights $\log p$ up to $24m$ cost
$O(m)$. Subtract the contributions independent of the target
as in the derivation of~\eqref{eq:scale}, using $H(c)=o(m)$
to discard the primes dividing its denominator. This gives
\[
         \sum_{p\ {\rm matching}}g(p/m)\log p\le(C+o(1))m .
\]
The Lipschitz bound on $g$ gives $g(24p/Z)=g(p/m)+O(1/m)$
for $p\le Z$. The prime number theorem bounds the sum of these
errors by $O(1)$. Multiplying by $24/Z$ proves~\eqref{eq:allscale}.
\end{proof}

\subsection{Averaging over all cutoffs}

\begin{theorem}\label{th:allwindow}
Under the assumptions and with the notation of
Theorem~\ref{th:window},
\begin{align*}
 \liminf R_b(Y,X)&\ \ge\ \frac{1156}{2835}>\frac{4077}{10000},\\
 \liminf R_f(Y,X)&\ \ge\
 1-\frac{11}{200}\left(\frac{13}2+4\log2+3\log3\right)
 >\frac{3087}{10000}.
\end{align*}
The same lower bounds hold for the lower relative logarithmic
densities for every fixed rational target.
\end{theorem}

\begin{proof}
Let $a$ be the left endpoint of the support of $g$ and
$L=\log(24/a)$. Set $T=\log(X/Y)$ and fix $c_X$ throughout.
Apply~\eqref{eq:allscale} for every $Z\in[Y,e^L X]$.
The error term is uniform since $H(c_X)=o(Y)$, as can be
seen by taking any sequence of such $Z$. Discard nonnegative
terms outside $(Y,X]$ and integrate with respect to $dZ/Z$.
For each retained $p$, the full support $p\le Z\le24p/a$
lies inside the integration range. The change $x=24p/Z$
gives
\[
 \int_p^{24p/a}\frac{24}{Z}g(24p/Z)\frac{dZ}{Z}
       =\frac1p\int_a^{24}g(x)\,dx=\frac{A_0'}p .
\]
It follows that
\[
 A_0'\sum_{\substack{Y<p\le X\\p\ {\rm matching}}}\frac{\log p}{p}
            \le (C+o(1))(T+L).
\]
Divide by $T\to\infty$. As in Theorem~\ref{th:window}, all
primes together contribute $T+o(T)$ before division, while
primes dividing the denominator contribute $o(1)$. We obtain
$\liminf R_\xi(Y,X)\ge 1-C/A_0'$. The respective areas are
$945/46$ and $200/11$. Substituting the budgets and using the
rational upper bound on the Fermat budget from
Section~\ref{sec:coupled} gives the stated constants. The
partial summation argument at the end of the proof of
Theorem~\ref{th:window} gives the logarithmic density assertion.
\end{proof}

The improvement comes from averaging the determinant estimate
with respect to all real scales. The previous Fourier argument
also applies when only the estimates at matching primes are
available. Both bounds concern the two sets separately.

\subsection{Combining geometric sequences of scales}\label{sec:geometricdual}

The freedom to place the upper scale beyond the counting interval
has a quantitative consequence. At the lower end of the interval
we will use a family of smaller copies of the same weight.

\begin{theorem}\label{th:geometric}
For a single rational target $c_X$ of logarithmic height $o(X)$,
as in Theorem~\ref{th:main}, one has
\[
  \liminf_{X\to\infty}\frac{E(X,c_X)}{\pi(X)}
   \ge
   \begin{cases}
      2734192/10^7>1367/5000 &\text{for } b_p,\\
      1958799/10^7>979/5000 &\text{for } f_p.
   \end{cases}
\]
\end{theorem}
\begin{proof}
\emph{Step 1. An upper bound for the mass of matches.}
Use the corresponding $g,C$ in Theorem~\ref{th:allscale}.
Write $G(t)=g(24t)$ on $[0,1]$ and extend by zero. The first
point of its support is $a$. Let $C^+$ be $73/6$ in the
Bernoulli case and $12568426/10^6$ in the Fermat case, using
the rational estimate in Section~\ref{sec:coupled}. Put
\[
 \mu_X=\frac1X\sum_{\substack{5<p\le X\\p\ {\rm matching}}}
       \log p\,\delta_{p/X},\qquad
 \nu_X=\frac1X\sum_{5<p\le X}\log p\,\delta_{p/X}.
\]
Here $\delta_t$ is the unit point mass at $t$. Fix $d>0$.
Theorem~\ref{th:allscale} at $z=dX$ gives
\[
        \int G(t/d)\,d\mu_X(t)\le d C^+/24+o(1).
\]
Indeed $H(c_X)=o(dX)$ for this fixed $d$. For $d>1$ we drop
nonnegative terms with $p>X$ and for $d<1$ the terms with
$p>dX$ have zero weight. No match at $dX$ is required.

For finitely many pairs $(w_i,d_i)$ with $w_i\ge0$ and $d_i>0$
set $F(t)=\sum_i w_i G(t/d_i)$ and $v_+=\max(v,0)$.
Since $1\le F+(1-F)_+$ and $\mu_X\le\nu_X$, we get
\[
 \mu_X([0,1])\le\sum_i w_i\int G(t/d_i)\,d\mu_X(t)
                     +\int(1-F(t))_+\,d\nu_X(t).
\]
The prime number theorem gives weak convergence of $\nu_X$
to Lebesgue measure on $[0,1]$, first for intervals and then
for continuous functions by uniform approximation. Hence
\begin{equation}\label{eq:geodual}
 \limsup_{X\to\infty}\mu_X([0,1])
  \le\frac{C^+}{24}\sum_i w_i d_i+\int_0^1(1-F(t))_+\,dt .
\end{equation}
The same estimate holds for countably many such pairs with
$\sum_i w_i d_i<\infty$. Apply~\eqref{eq:geodual} to the first
$N$ pairs, then let $N$ tend to infinity. The positive part
decreases and stays between zero and one. In this order of limits
there is no uniformity requirement at scales tending to zero.

\emph{Step 2. Reducing the sum to three elementary integrals.}
Choose $0<r<s\le1$, $0<y<1<Y$ and $A,B,D\ge0$ with
\[
                   yr<aY,\qquad r^2<sa .
\]
Use one pair $(A,Y)$ and the pairs
\[
         (B,yr^j),\qquad(D,syr^j)\qquad(j=0,1,\ldots).
\]
Put $P(v)=B G(v)+D G(v/s)$. The right side
of~\eqref{eq:geodual} is $L_0+L_1+L_2+L_3$ where
\begin{align*}
 L_0&=\frac{C^+}{24}\left(AY+\frac{y(B+sD)}{1-r}\right),\\
 L_1&=\int_y^1(1-A G(t/Y))_+\,dt,\\
 L_2&=y\int_r^1(1-P(v)-A G(yv/Y))_+\,dv,\\
 L_3&=\frac{yr}{1-r}\int_r^1(1-P(v)-P(rv))_+\,dv .
\end{align*}
Indeed the terms at scales at most $y$ vanish on $[y,1]$.
On $[yr,y]$ only $P(t/y)$ and the largest scale can contribute.
For $j\ge1$ and $yr^{j+1}\le t\le yr^j$, set $v=t/(yr^j)$.
The terms of index $j$ give $P(v)$ and those of index $j-1$
give $P(rv)$. Indices at most $j-2$ have arguments at most
$r^2/s<a$. Indices above $j$ have arguments at least one.
Also $t/Y\le yr/Y<a$. This leaves precisely the integral in
$L_3$, with total factor $\sum_{j\ge1}yr^j=yr/(1-r)$.

\emph{Step 3. Exact choices.}
Use the following parameters. The finite decimals are exact
rationals.
\[
\begin{array}{c|rrrrrrr}
 &A&Y&B&D&y&s&r\\ \hline
 F&7/10&7/6&7/10&0&7/36&1&1/6\\
 B&0.6940&1.2455&0.5000&0.1652&0.1282&0.7083&0.0974
\end{array}
\]
For $F$ the vertices of $G$ are $(1/11,0),(1/6,5/3),(1,0)$.
For the Bernoulli row they are $(1/23,0),(1/16,7/8),(1/8,7/4)$
and $(1,0)$. These give both strict inequalities in Step 2.
To compute a term of the form $\int (1-\sum w_i G(t/d_i))_+dt$,
divide its interval at each interior point $d_i x$ where $x$
is the first coordinate of a vertex of $G$. On a piece of length
$h$ let $v\le w$ be the two endpoint values, in increasing order,
of the affine expression inside the positive part. The contribution
is
\[
 \begin{cases}
  h(v+w)/2 & (v\ge0),\\
  0 &(v<0,\ w\le0),\\
  hw^2/(2(w-v)) &(v<0<w).
 \end{cases}
\]
In the last case the positive triangle has base $hw/(w-v)$.
Adding these quantities and rounding each $10^7 L_i$ upwards
gives the integer table
\[
 \begin{array}{c|rrrr|r}
   &L_0&L_1&L_2&L_3&\text{sum in units of }10^{-7}\\\hline
 F&5132108&2666667&202021&40405&8041201\\
 B&4826181&2367501&66060&6066&7265808
 \end{array}
\]
The file \texttt{geometric\_dual.py} computes every entry by
rational arithmetic.

Finally the primes dividing the denominator of $c_X$ have total
logarithmic weight $o(X)$. For every subset of primes up to $X$
the count times $\log X$ differs from the logarithmic weight
by at most $\pi(X)\log X-\sum_{p\le X}\log p=o(X)$.
Thus $E(X,c_X)/\pi(X)=1-\mu_X([0,1])+o(1)$.
Subtracting the two upper bounds from one proves the theorem.
\end{proof}

\subsection{Sharpness within the system of scale inequalities}
\label{sec:envelopesharp}

To specify what one can obtain from the scale estimates alone,
consider measurable functions $0\le f\le1$ on $(0,\infty)$
satisfying
\begin{equation}\label{eq:scaleenvelope}
 \frac1d\int_0^\infty G(x/d)f(x)\,dx\le C/24
                         \qquad(d>0),
\end{equation}
with $G(t)=g(24t)$ as above. These functions model the relative
mass of matches. Every sequence of the prime measures $\mu_X$
above has a weakly converging subsequence on $[0,1]$, by
boundedness of the masses and compactness of the interval.
Any limit is dominated by Lebesgue measure since $\mu_X\le\nu_X$.
Its density, extended by zero, satisfies~\eqref{eq:scaleenvelope}
by the same argument as Step 1, retaining the exact constant $C$.
This holds for every fixed $d$ on that subsequence by weak
convergence against continuous functions.
There is no claim that every admissible function arises from primes.

\begin{theorem}\label{th:sharpF}
For the Fermat quotient put
\[
 C=\tfrac{13}2+4\log2+3\log3,\qquad
 \omega=C/24-1/11,\qquad
 \kappa_F=\frac{4-6\omega}{5(1+\omega)} .
\]
Then
\[
 \liminf_{X\to\infty}\frac{E(X,c_X)}{\pi(X)}
       \ge \kappa_F > \frac{19589}{100000}
\]
under the height condition $H(c_X)=o(X)$.
Moreover, the minimum of $1-\int_0^1 f(x)\,dx$ under
\eqref{eq:scaleenvelope} and $0\le f\le1$ is exactly $\kappa_F$.
\end{theorem}

\begin{proof}
\emph{Step 1. An admissible periodic function in logarithmic
coordinates.}
Set
\[
 r=1/6,\qquad b=1-r=5/6,\qquad
 \alpha=b\frac{1-\omega}{1+\omega},\qquad Y=b+\alpha .
\]
The elementary log bounds in Section~\ref{sec:coupled} give
$12.56<C<12.568426$, whence $0.329<\alpha<0.331$.
Let $f_*$ be the indicator function of
\[
                   \bigcup_{j\in\mathbb Z}
                         [\alpha r^j,r^j] .
\]
These intervals are disjoint and $f_*(rx)=f_*(x)$.
For $v=1/d$, put
\[
 L(v)=\frac1d\int_0^\infty G(x/d)f_*(x)\,dx
      =\sum_{j\in\mathbb Z}\int_{\alpha r^j v}^{r^j v}G(t)\,dt .
\]
We have $L(rv)=L(v)$. To calculate the maximum it suffices to
consider $r\le v\le1$, where only $j=-1,0,1$ can contribute.
Indeed $r^2<1/11$ and $\alpha/r>1$.
Recall $G(t)=22t-2$ on $[1/11,r]$ and $G(t)=2-2t$ on
$[r,1]$, with zero values elsewhere.
On this interval of $v$,
\[
 L'(v)=G(v)-\alpha G(\alpha v)
            +rG(rv)-6\alpha G(6\alpha v).
\]
Here $G(6v)=G(\alpha rv)=0$. Put
$v_1=1/(11\alpha)$, $v_2=1/(6\alpha)$ and $v_3=6/11$,
so $r<v_1<v_2<v_3<1$.

\emph{Step 2. Maximizing the integral.}
On $[r,v_1]$ the derivative is
$2(1-6\alpha)+(72\alpha^2-2)v$. This is increasing, and its
value at $v_1$ is
$-2(6\alpha-1)(5\alpha-1)/(11\alpha)<0$.
On $[v_1,v_2]$ the derivative is
$2(1-5\alpha)+(50\alpha^2-2)v$, an increasing function.
The maximum on that interval is thus at an endpoint.
On $[v_2,v_3]$ the derivative equals
$2(1-\alpha)(1-(1+\alpha)v)>0$.
Finally on $[v_3,1]$ direct integration gives
\begin{align*}
 L(v)&=2(1-\alpha)v-(1-\alpha^2)v^2
                         +11(rv-1/11)^2\\
     &=1/11+2(b-\alpha)v-(b^2-\alpha^2)v^2 .
\end{align*}
This has its maximum at $v=1/Y\in(v_3,1)$.
Since $L(r)=L(1)$, the preceding monotonicity and convexity
checks show this is a global maximum. Its value is
\[
               L(1/Y)=1/11+\frac{b-\alpha}{b+\alpha}=C/24 .
\]
Consequently $f_*$ is admissible, with equality in
\eqref{eq:scaleenvelope} at all $d=Yr^j$.

\emph{Step 3. A linear combination attaining the bound.}
Take the weight $w=3Y/5$ at each scale $d_j=Yr^j$ with $j\ge0$.
Write $F(t)=w\sum_{j\ge0}G(t/d_j)$.
For any admissible $f$, nonnegativity and~\eqref{eq:scaleenvelope}
give
\[
 \int_0^1 f(t)\,dt\le
         \frac{w C}{24}\sum_{j\ge0}d_j+\int_0^1(1-F(t))_+\,dt .
\]
For $f=f_*$ the first term is exactly $\int_0^1 F(t)f_*(t)\,dt$.
In fact $Y<6\alpha$, so the part of $f_*$ above one does not
meet any of these kernels. We check the other term pointwise.
On $[Yr,1]$ we have $F(t)=2w(1-t/Y)$, which is less than one
precisely for $t>\alpha$.
On each $[Yr^{j+1},Yr^j]$ for $j\ge1$, write $v=t/(Yr^j)$.
Only the scales with indices $j,j-1$ can contribute. Thus
\[
       F(t)=w\big(G(v)+G(rv)\big)
        =w\begin{cases}
            2(1-v),&r\le v\le6/11,\\
            5v/3,&6/11\le v\le1 .
           \end{cases}
\]
This is less than one precisely for $\alpha/Y<v<1/Y$.
Up to endpoints we have therefore proved
$f_*={\bf1}_{F<1}$ on $(0,1]$. This gives equality in the
displayed inequality and proves
\[
     \max_f\int_0^1 f(x)\,dx
            =\int_0^1 f_*(x)\,dx
            =\frac{1-\alpha}{1-r}.
\]
Its complement is $(\alpha-r)/(1-r)=\kappa_F$.
The rational upper bound $C<12568426/10^6$ gives
$\kappa_F>185241942/945631715>19589/100000$ by substitution.
The reduction to weak limits proves the assertion about primes.
\end{proof}

For either residue the logarithmic bound $1-C/A_0'$ obtained
by averaging over all scales is also optimal within
\eqref{eq:scaleenvelope}. Indeed the constant function
$f=C/A_0'$ satisfies equality for every $d$, since
$\int G=A_0'/24$. It gives average match proportion $C/A_0'$
on every interval with respect to $dx/x$.
Conversely the integration in the proof of
Theorem~\ref{th:allwindow} applies directly to $f(x)\,dx$
and gives the same limiting upper bound on long intervals.
Improving these constants for actual primes would require
additional information beyond these scale inequalities.

\subsection{Explicit height losses and multiplicative gaps}

We record two consequences of the freedom to choose a scale.
The first makes the coefficient of the linear height condition
in Section~\ref{sec:start} explicit. The second gives bounds
on the ratio of consecutive exceptions.

\begin{lemma}\label{lem:scaleheight}
For $H(c)=O(Z)$, the conclusion of Theorem~\ref{th:allscale}
continues to hold with right hand side
\[
                       C+\frac{72H(c)}Z+o(1).
\]
The error is uniform for bounded $H(c)/Z$.
\end{lemma}
\begin{proof}
Write $c=h/k$ in lowest terms. In the unscaled minor of
Theorem~\ref{th:allscale} multiply every retained row by $k$.
Each entry now has absolute value at most
$m^{O(1)}(2+|h|+k)$ with absolute constants, by the partial
fractions in Section~\ref{sec:densitytargets}. There are at most
$2m$ rows, so the additional logarithmic cost in the upper bound
is at most $2mH(c)+O(m\log m)$. For the lower bound the omitted
primes dividing $k$ remove at most $m\log k$ from the contribution
independent of the target. Indeed $U\le1$ and $U_F\le1$ on their
respective ranges, the second inequality following from
$d(x)\le x/2$ on $[0,2]$. Thus the logarithmic cost on the two
sides together is at most $3mH(c)+o(m^2)$. Dividing by $m$
and multiplying by $24/Z$ as in~\eqref{eq:allscale} proves the
lemma. All other errors have the same bounds independently of
$c$.
\end{proof}

\begin{corollary}\label{cor:effectiveheight}
For targets satisfying $H(c_X)\le X/1000$, the ordinary lower
relative densities of defined exceptions exceed $26.5\%$ for
Bernoulli residues and $18.3\%$ for Fermat quotients.
\end{corollary}
\begin{proof}
More generally suppose $H(c_X)\le\eta X$ for a fixed $\eta>0$.
In Step 1 of Theorem~\ref{th:geometric}, at each of finitely many
scales $dX$, the integral bound becomes
$dC^+/24+3\eta+o(1)$ by Lemma~\ref{lem:scaleheight}.
Retain the single pair at scale $Y$ and only the pairs with
$j=0,1$ in Step 2 of that proof. Relative to the full series,
the sum of the original costs decreases, while the integral
of the positive part increases by at most $yr^2$, since all
omitted summands vanish outside $[0,yr^2]$. The sum of the
retained weights is $A+2(B+D)$. The primes dividing the
denominator have total logarithmic mass divided by $X$ at
most $\eta$. Hence the respective lower bounds of
Theorem~\ref{th:geometric} decrease by at most
\[
                  yr^2+\big(1+3(A+2(B+D))\big)\eta .
\]
For $\eta=1/1000$ the Bernoulli loss is at most
$0.1282(0.0974)^2+0.0070732<0.00831$, and the Fermat loss
is at most $7/1296+0.0073<0.01271$. Subtraction gives the claim.
\end{proof}

\begin{theorem}\label{th:gapratios}
Use $C$ as in Theorem~\ref{th:allscale} and set
\[
       \rho=\frac{24-C}{24+C},\qquad
       r_0=\begin{cases}1/6&\text{for } b_p,\\
                         2/9&\text{for } f_p.\end{cases}
\]
For every fixed $r_0\le r<\rho$ and $H(c_X)=o(X)$,
\[
 \liminf_{X\to\infty}
     \frac{E(X,c_X)-E(rX,c_X)}{\pi(X)}\ge \rho-r .
\]
In particular, if $p_1<p_2<\cdots$ are the defined exceptions
for a fixed target, then
\[
      \limsup_{j\to\infty}\frac{p_{j+1}}{p_j}\le\frac1\rho
         =\frac{24+C}{24-C}
         \begin{cases}
              =217/71 &\text{for }b_p,\\
              <3.199  &\text{for }f_p.
           \end{cases}
\]
\end{theorem}
\begin{proof}
Set $d=1+\rho=48/(24+C)$. On $r\le t\le1$ the function
$G(t/d)$ of Theorem~\ref{th:geometric} is $2(1-t/d)$.
Indeed $r_0/d$ is at least $1/8$ in the Bernoulli case and
at least $1/6$ in the Fermat case, since both $C$ are at
least $12$. We have
\[
 \int_\rho^1 G(t/d)\,dt
 =\frac{(d-\rho)^2-(d-1)^2}{d}
 =1-\rho=\frac{dC}{24}.
\]
By Theorem~\ref{th:allscale} at $Z=dX$ we have
\[
 \frac1X\sum_{\substack{rX<p\le X\\p\ {\rm matching}}}
          G(p/(dX))\log p\le dC/24+o(1).
\]

Suppose along a subsequence that the unweighted proportion of
defined exceptions relative to $\pi(X)$ in this interval is at
most $\rho-r-\varepsilon$ for some fixed $\varepsilon>0$.
By the prime number theorem and
the negligible denominator contribution, there are then at least
$(1-\rho+\varepsilon-o(1))\pi(X)$ matches in the interval.
For large $X$ this exceeds the total number of primes in
$((\rho-\varepsilon/2)X,X]$. The function
$G(p/(dX))\log p$ is decreasing on $[rX,X]$ for large $X$,
since the derivative has the sign of $dX/p-1-\log p$.
Thus the weighted matching mass is at least the mass of all
primes in the last displayed interval. Its limit is the integral
of $G(t/d)$ from $\rho-\varepsilon/2$ to $1$, strictly greater
than $dC/24$. This contradiction proves the lower bound.
Finally, if the limsup of successive ratios exceeded $1/\rho$,
one could choose $r<\rho$ sufficiently close to $\rho$ and
infinitely many $X$ with $p_j<rX<X<p_{j+1}$. The interval
would contain no exceptions, contradicting the positive lower
bound just proved.
\end{proof}

The weighted estimates of Theorem~\ref{th:allwindow} also
admit larger heights. They hold whenever
\[
                  \log(1+H(c_X)/Y)=o\big(\log(X/Y)\big).
\]
Indeed put $T=\log(X/Y)$ and
$Y'=(Y+H(c_X))\exp(\sqrt T)$. Then $\log(Y'/Y)=o(T)$,
$H(c_X)=o(Y')$ and $\log(X/Y')\sim T$. Apply the theorem
on $(Y',X]$ and retain only its nonnegative exception
contributions inside the original window.

\subsection{What the separate scale inequalities can decide}
\label{sec:profiletests}

The next result locates the loss in passing from the arithmetic
matrices to the two scalar inequalities. It concerns comparison
sequences indexed by the actual primes. It makes no identification
of these sequences with Bernoulli residues or Fermat quotients.

Say that a residue sequence $u_p\in\mathbb F_p$ obeys the scale
bound for $(g,C)$ if~\eqref{eq:allscale} holds with $u_p$ in place
of the original residue for every common rational target of
height $o(Z)$, allowing it to vary with $Z$.
Use the notation $G(t)=g(24t)$, $a=\inf\operatorname{supp}G$ and
$A_0'=\int g$. Here $C/A_0'>1/2$ in both cases.

\begin{theorem}\label{th:profiles}
For the class of sequences obeying the indicated scale bounds
the following assertions hold.
\begin{enumerate}
\item Two binary sequences, one for each bound, can attain both
logarithmic lower bounds $1-C/A_0'$ at target zero with disjoint
sets of exceptions.
\item For the Fermat bound, the ordinary lower bound $\kappa_F$
of Theorem~\ref{th:sharpF} at target zero is attained.
\item For either bound the consecutive-exception ratio in
Theorem~\ref{th:gapratios} at target zero has optimal upper
limit $1/\rho$.
\end{enumerate}
The constructions in the last two parts use only the three
residues $0,1,2$.
\end{theorem}
\begin{proof}
\emph{Step 1. Reducing to a finite alphabet.}
Suppose we assign one of $0,1,2$ to every prime $p>5$. It is
enough to prove the bound for these three fixed targets.
In fact, for a rational $h/k$ different from each of them,
a matching prime divides the nonzero integer $h(h-k)(h-2k)$.
The sum of the logarithms of such primes is at most
$3H(h/k)+O(1)=o(Z)$. Since $g$ is bounded, their contribution
to~\eqref{eq:allscale} tends to zero. This gives the required
uniformity also for a target switching between the cases.

\emph{Step 2. Separating the two exceptional sets.}
Put $\delta_B=1-C_B/A_B$ and $\delta_F=1-C_F/A_F$ using
the respective budgets and areas. Both numbers lie in $(0,1/2)$.
Order the primes above five increasingly. In the first sequence
assign one at index $i$ if
\[
             \lfloor i\delta_B\rfloor-\lfloor(i-1)\delta_B\rfloor=1 .
\]
The number of such indices among the first $n$ is
$n\delta_B+O(1)$. Order the unused indices and on that list
use the same rule with $\delta_F/(1-\delta_B)$ for the second
sequence. This ratio is less than one. The second count among
the original first $n$ is
\[
        \frac{\delta_F}{1-\delta_B}\big(n(1-\delta_B)+O(1)\big)
                     +O(1)=n\delta_F+O(1).
\]
Assign zero everywhere else in each sequence. Their supports
are disjoint. A class with counting function
$\theta\pi(x)+O(1)$ has logarithmic prime mass
$\theta x+o(x)$, by partial summation and the prime number
theorem. Rescaling on $[0,1]$ and testing against $24G$ gives
$\theta A_0'+o(1)$ in~\eqref{eq:allscale}. For target zero
this is $C+o(1)$, and for target one the smaller fraction gives
strictly less in the limit. Partial summation with weights $1/p$
also gives the asserted logarithmic densities.

\emph{Step 3. Realizing a periodic indicator on primes.}
Let $f$ be the indicator of a union of intervals in $(0,\infty)$,
periodic under multiplication by $r\in(0,1)$, with finitely
many interval endpoints in $[r,1]$. Suppose $f$ satisfies
\eqref{eq:scaleenvelope}. Give prime $p$ the label zero when
$f(p)=1$. At the remaining primes assign one and two according
to parity of the index in the \emph{full} ordered list of primes.
Each nonzero label is a subset of a parity class of density
$1/2$ and hence contributes at most $A_0'/2+o(1)<C+o(1)$.
For the zero label the scale expression is
\[
 \frac{24}{Z}\sum_{p>5}G(p/Z)f(p)\log p
     =24\int_a^1G(t)f(Zt)\,dt+o(1)\le C+o(1).
\]
Indeed $f(Zt)$ has a uniformly bounded number of endpoints
on $[a,1]$. On this compact interval the rescaled logarithmic
prime mass has distribution function $t+o(1)$ uniformly.
Integration by parts against $G(t)f(Zt)$ has error bounded by
this uniform error times a bounded total variation, plus the
endpoint errors. The inequality is~\eqref{eq:scaleenvelope}
with $d=Z$ after scaling. This proves the scale bound.

Take first $f=f_*$ from Theorem~\ref{th:sharpF}. At $X=r^{-j}$
one has $f(Xt)=f(t)$. On $[\varepsilon,1]$ the same argument
with ordinary prime counts gives the limiting match fraction
$\int_\varepsilon^1 f(t)\,dt$ relative to $\pi(X)$.
The discarded fraction is at most $\varepsilon+o(1)$.
Letting $\varepsilon$ tend to zero gives a subsequence with
exception proportion $\kappa_F$. The reverse bound at the
lower limit follows from Theorem~\ref{th:sharpF}, whose
argument uses only the scale bound and the prime number theorem.

\emph{Step 4. Realizing the longest gap.}
Take $0<r<a\rho$ and use the intervals $[\rho r^j,r^j]$,
$j\in\mathbb Z$. For a given $d>0$ the interval $[ad,d]$ meets
at most one band, since the upper endpoint of the next smaller
band is strictly below $a$ times the lower endpoint of the
larger one. Thus the scaled integral is bounded by
$\sup_{v>0}\int_{\rho v}^{v}G(t)\,dt$. On $[0,1]$ the vertices
listed in Theorem~\ref{th:geometric} give $G(t)\le2(1-t)$.
For $v\le1$ the integral is bounded by
\[
      2(1-\rho)v-(1-\rho^2)v^2
       \ \le\ \frac{1-\rho}{1+\rho}=\frac C{24}.
\]
For $v>1$ the integral is nonincreasing, since its upper end
has passed the support. This proves admissibility. The sequence
of Step 3 now has no target-zero exceptions on
$[\rho X,X]$ for $X=r^{-j}$. There are arbitrarily many exceptions
in the intervening gaps by the prime number theorem. Consecutive
exceptions bracketing the bands have ratio at least $1/\rho$,
and the upper bound follows from Theorem~\ref{th:gapratios}.
\end{proof}

In particular, any argument for a common prime of exception
at target zero must use information beyond the two separate
scale bounds, even when these bounds are available at every
moving rational target of sublinear height.

\section{A second power of the prime from the Fermat blocks}
\label{sec:secondF}

The argument of Lemma~\ref{lem:oddblock} used one factor of $p$
for each of several singular blocks. We now select only the
blocks with odd representative $t$. Their null vectors can be
chosen with identical coordinates. This gives an extra cancellation
between \emph{different} blocks. It is also necessary to control
the terms of first order \emph{within} a block.

\begin{lemma}\label{lem:twoF}
In the notation and under the hypotheses of Lemma~\ref{lem:oddblock},
\[
               v_p(\Delta)\ \ge\ 2\lceil L/2\rceil
                         = m d(p/m)+O(1).
\]
More generally, every minor of $K^\sharp$ of size $r-e$ has
valuation at least $2\lceil L/2\rceil-2e$.
\end{lemma}
\begin{proof}
\emph{Step 1. A common null vector.}
Write $r=np+z$ as before. We may suppose that $L>0$.
For every odd $t\le L$ use the labels $a_i=|t+ip|$ for
$-n\le i\le n$ and let $s_i=\operatorname{sgn}(t+ip)$.
Work with $p^2K$ and multiply each such row by $s_i$.
Write $A$ for the resulting integral matrix over $\Zp$.
The unit scalings used here preserve valuations of all minors.

Let $g_{k,i}$ be the \emph{rational} sum on the right of
\eqref{eq:Fprincipal} for $a=a_i$, before reduction.
Its summands have denominators prime to $p$. For $k=1,2$,
\[
       G_{a_i,k}=p^{-k}g_{k,i}+R_{k,i}(t),\qquad
       R_{k,i}(t)\in\Zp ,
\]
by separating the exact terms with a singular denominator.
For every odd $t\le L$, the $g_{k,i}$ are independent of $t$,
with $g_{k,-i}=g_{k,i}$ and $g_{k,0}=0$.
Indeed for $i>0$ the first cutoff $2i\pm2t/p$ cannot cross an
odd integer. For the second cutoff $3i\pm3t/p$, the middle
integer $3i$ is excluded, and $3i\pm1$ have the parity of the
label, hence are excluded as well. At $i=0$ the only possible
integer in the second sum is one, again excluded.

By Lemma~\ref{lem:oddblock} the selected blocks of $A\bmod p$
are therefore the same symmetric matrix $M$, and every
off-block entry in these rows and columns is zero modulo $p$.
If $P$ is the reversal $i\mapsto-i$, then $PM=-MP$. Its
$+1$ and $-1$ eigenspaces for $P$ have dimensions $n+1$
and $n$ respectively, by pairing $i$ with $-i$ and keeping
the central index. As $M$ maps the first space into the second,
there exists $w\ne0$ over $\mathbb F_p$ such that
\[
                        Pw=w,\qquad Mw=0 .
\]
Choose a lift with $w_{-i}=w_i$ in $\Zp$ and denote by $w_t$
the vector obtained by placing it in the block at $t$ and
putting zero outside. These vectors are independent modulo $p$
by disjointness of their supports. They satisfy
$Aw_t\equiv0$ and $w_t^{\mathsf T}A\equiv0\bmod p$.

\emph{Step 2. Regular parts at opposite translates.}
Set $g_i=g_{1,i}$ and
$Q_i(t)=T_{a_i}-g_i/p\in\Zp$, with $T$ as in
\eqref{eq:Fentries}. We claim
\[
                         Q_i(t)\equiv Q_{-i}(t)\pmod p .
\]
For $i>0$ compare the sums at $ip+t$ and $ip-t$.
The indices at label $a$ run through
$I_a=\{-a+2,-a+4,\ldots,a\}$ because $0<x<1$ and they have
the parity of $a$.
The corrections containing $c$ agree by parity, and the
singular terms agree exactly by Step 1. At either endpoint
$x=1/2,1/3$, the newly included indices are $ip+j,-ip+j$
for $j=-t+2,-t+4,\ldots,t$. The two new terms add up to
\[
     \frac1{ip+j-x}+\frac1{ip-j+x}
             =\frac{2ip}{(ip)^2-(j-x)^2}.
\]
The denominator is a unit. In fact $|2j-1|<p$ and $2j-1\ne0$.
Also $|3j-1|<2p$ and $3j-1$ is nonzero and even since $t$
and $j$ are odd, so it cannot be $\pm p$. Thus each pair has
sum in $p\Zp$, proving the claim.

\emph{Step 3. Intersections in the same block.}
Let $A_{tt}$ be the block at $t$. Its diagonal entries are
$s_i g_{2,i}\bmod p^2$. For $i\ne j$ the formula for $K$
gives, writing $Q_i=Q_i(t)$,
\begin{align*}
 (A_{tt})_{ij}
 &=\frac{2(t+ip)}{2t+(i+j)p}
                 \frac{g_i-g_j+p(Q_i-Q_j)}{j-i}\\
 &\equiv \frac{g_i-g_j}{j-i}
        +p\left(\frac{Q_i-Q_j}{j-i}
                    -\frac{g_i-g_j}{2t}\right)\pmod{p^2}.
\end{align*}
Here $0<|j-i|\le2n<p$ and the first factor in the exact
expression is $1-(j-i)p/(2t+(i+j)p)$.
The matrix of constant terms, including the diagonal, changes
sign under conjugation by $P$ \emph{over $\Zp$}, because
$g_{k,i}=g_{k,-i}$ exactly. Its quadratic form on $w$ is
therefore zero. The matrix with off-diagonal entries
$(Q_i-Q_j)/(j-i)$ and zero diagonal changes sign under the same
conjugation modulo $p$ by Step 2. Finally the matrix with
entries $(g_i-g_j)/(2t)$ is skew-symmetric. These three facts
give $w_t^{\mathsf T}Aw_t\equiv0\bmod p^2$.

\emph{Step 4. Intersections in distinct blocks.}
For odd $t\ne u$ in $[1,L]$, the divisor $u^2-t^2$ is a unit
since $t+u<p$. In this case \eqref{eq:Fentries} gives
\[
 (A_{tu})_{ij}
   \equiv p\,\frac{2t}{u^2-t^2}(g_i-g_j)\pmod{p^2}.
\]
Consequently
\[
 w_t^{\mathsf T}Aw_u
   \equiv p\,\frac{2t}{u^2-t^2}
          \sum_{i,j}w_iw_j(g_i-g_j)\equiv0\pmod{p^2},
\]
where swapping $i,j$ negates the sum. A different choice of
null vector for each block would not justify this last step.

\emph{Step 5. Extraction.}
Put $h=\lceil L/2\rceil$ and extend the $h$ vectors $w_t$
to a basis over $\Zp$, possible because their reductions are
independent. For the resulting basis matrix $B$,
$B^{\mathsf T}AB$ is divisible by $p$ in its first $h$ rows
and columns and by $p^2$ at their intersections. Hence it has
the form $DND$, with $D=\operatorname{diag}(pI_h,I_{r-h})$
and $N$ integral over $\Zp$. Every minor of size $r-e$ uses
at least $h-e$ of those rows and at least $h-e$ of those
columns. The same bound holds after undoing the basis changes
by Cauchy--Binet. Finally
$2h=L+O(1)=m d(p/m)+O(1)$ as in Lemma~\ref{lem:oddblock}.
\end{proof}

\begin{theorem}\label{th:twoF}
For the Fermat quotient set
\[
 C_* = 7+8\log2,\qquad
 \omega_* = C_*/24-1/11,\qquad
 \kappa_* = \frac{4-6\omega_*}{5(1+\omega_*)}.
\]
Then \eqref{eq:allscale} holds with $C=C_*$ and the same
Fermat weight $g$. In particular, for $H(c_X)=o(X)$,
\[
 \liminf_{X\to\infty}\frac{E(X,c_X)}{\pi(X)}
       \ge\kappa_*>\frac{19683}{100000}.
\]
Under the window hypotheses of Theorem~\ref{th:allwindow},
\[
 \liminf R_f(Y,X)\ \ge\ 1-\frac{11C_*}{200}
                >\frac{31001}{100000}.
\]
The latter also bounds the lower relative logarithmic density
for each fixed rational target. For consecutive defined
exceptions to a fixed target,
\[
          \limsup_{j\to\infty}\frac{p_{j+1}}{p_j}
          \le\frac{24+C_*}{24-C_*}<3.191.
\]
\end{theorem}
\begin{proof}
\emph{Step 1. The integral.}
For $0<x\le2$ use $2/x=k+v$ with $0\le v<1$.
The integral needed now uses only the first of the two
piecewise linear functions in Lemma~\ref{lem:integralF}.
Indeed $d(x)=x\min(v,1-v)$, so that
\begin{align*}
 \int_0^2 d(x)\,dx
   &=4\sum_{k\ge1}\int_0^1\frac{\min(v,1-v)}{(k+v)^3}\,dv\\
   &=2\sum_{k\ge1}
        \left(\frac1k-\frac2{k+1/2}+\frac1{k+1}\right)\\
   &=2\lim_{N\to\infty}
        \left(4H_N-4H_{2N+1}+3+\frac1{N+1}\right)
      =6-8\log2 .
\end{align*}
The second line follows by integration by parts on each half
of the interval. In the third, the middle reciprocal sum is
evaluated by retaining the odd indices.

\emph{Step 2. The scale inequality.}
In Theorem~\ref{th:allscale} use Lemma~\ref{lem:twoF}
for $\sqrt{6m}<p\le2m$ prime to the target denominator.
The minor of codimension at most two costs at most four powers
per prime. This has total logarithmic cost $O(m)$ by the prime
number theorem. The continuous extension $d(0)=0$ satisfies
$0\le d(x)\le x/2\le1$ on $[0,2]$. Thus ignoring the smaller
primes costs at most $O(m^{3/2})$, and ignoring the primes
dividing $k_X$ costs at most $m\log k_X=o(m^2)$.
The prime number theorem applied to Riemann sums then gives
a contribution at least $(6-8\log2+o(1))m^2$. The matching
weight is supported on $[24/11,24]$, disjoint from $[0,2]$.
Subtracting the new contribution from the upper bound
$(13+o(1))m^2$ leaves $C_*m^2+o(m^2)$. The rescaling at
the end of Theorem~\ref{th:allscale} proves the assertion.
The same substitution works in Lemma~\ref{lem:scaleheight}
since $d(x)\le1$.

\emph{Step 3. Consequences and numerical bounds.}
For clarity, the estimate
$0.69314<\log2<0.69315$ follows by summing
$2\sum_{j=0}^4 3^{-2j-1}/(2j+1)$ and bounding the remaining
terms by $2\cdot3^{-11}/(11(1-1/9))$.
Thus $12.54512<C_*<12.54520$ and
\[
     0.329<\frac56\,\frac{1-\omega_*}{1+\omega_*}<0.331 .
\]
The proof of Theorem~\ref{th:sharpF} uses the numerical size of
$C$ only through this interval for $\alpha$ before the final
rational comparison. With $C_*$ the same maximizer and dual
weights, evaluated at the new $\alpha$, therefore give
$\kappa_*$. For the window argument the support and area
$200/11$ have not changed, so integration now gives
$1-11C_*/200$. For the gap argument $C_*>12$ retains the
lower bound on $r_0/d$ in Theorem~\ref{th:gapratios}.
Substituting the upper bound $12.54520$ in each of the three
expressions gives the displayed strict numerical inequalities.
\end{proof}

The comparison constructions of Theorem~\ref{th:profiles}
also apply to the strengthened Fermat bound. Indeed
$1/2<C_*/(200/11)<1$, the new $\alpha$ is in the same
interval, and the new $\rho=(24-C_*)/(24+C_*)$ is still
strictly between $2/9$ and $1$. In particular this second
power of $p$ improves the individual estimates but still
permits disjoint exceptional sets in the comparison model.

\subsection{Unequal numbers of even and odd shifts}\label{sec:paritychoice}

There are two reasons to vary the numbers of shifts of the two
parities. First, large odd shifts have cheaper denominators at
the endpoint $1/3$. Second, for a given prime the longest family
of reflected blocks may now have \emph{even} representatives.
We choose that family separately at every prime. Both changes
preserve the triangular weight in the Fermat case.

For $x>0$ and $A,B>0$ define the distances
\[
 R_d(A,B;x)=\min\left\{\frac{x}{d},
        \inf_{j\in2\Z}|A-jx|,\,
        \inf_{j\in2\Z+1}|B-jx|\right\}.
\]
Given $2/3\le U\le1$, put $V=2-U$ and
\begin{align*}
 D_U(x)&=\Big(\max\{R_2(2V,2U;x),R_3(2U,2V;x)\}
                                    -(x-2U)_+\Big)_+,\\
 C(U)&=8U^2+5V^2-\int_0^2D_U(x)\,dx .
\end{align*}
Set $D_U(0)=0$. Each infimum is a minimum of finitely many
affine absolute values locally away from zero, and
$0\le D_U(x)\le x/2$. In particular the integrand is continuous.
At $U=V=1$, $D_U(x)=d(x)$ on $[0,2]$, so this family recovers
the budget of Theorem~\ref{th:twoF}.

\begin{theorem}\label{th:unequalF}
For $f_p=q_p(2)$, $H(c)=O(Z)$ and fixed $2/3\le U\le1$,
\[
 \frac{24}{Z}\sum_{\substack{5<p\le Z\\p\ {\rm matching}}}
              g(24p/Z)\log p
      \le C(U)+\frac{48U H(c)}{Z}+o(1).
\]
Here $g$ is the Fermat weight of Theorem~\ref{th:allscale}.
In particular $C(79/100)<11711/1000$.
\end{theorem}
\begin{proof}
\emph{Step 1. Choice of the determinant.}
Take $m=\lfloor Z/24\rfloor$, $u=\lceil Um\rceil$, $v=2m-u$,
so $u\le v\le 2u$. Retain the labels
\[
          2,4,\ldots,2u,\qquad 1,3,\ldots,2v-1
\]
of order one. Write $K(z)$ for the rational matrix
\eqref{eq:Fentries} with indeterminate target $z$ on these labels.
It is a principal submatrix of the original matrix with a
sufficiently large cutoff. By Proposition~\ref{prop:fermatfull}
its determinant does not vanish at any real $z$.

On each side of the matrix multiply label $a$ by $D_a=2L(M_a)$,
where
\[
 M_a=
 \begin{cases}
  \max(3a,a+2v),&a\text{ even},\\
  \max(2a,a+2u),&a\text{ odd}.
 \end{cases}
\]
Denote the determinant after this scaling by $P(z)$.
We check coefficientwise integrality. The divisor $|2i-1|<2a$
is covered on either parity. For $|3i-1|<3a$ at an odd shift,
$i$ is odd and $|3i-1|/2<3a/2$ is covered, with the remaining
factor two supplied by $D_a$. The even case is immediate.
For distinct shifts write
\[
             \frac{2a}{b^2-a^2}=\frac{1}{b-a}-\frac{1}{b+a}.
\]
If the parities differ, both $|b-a|$ and $b+a$ are bounded by
each of $M_a,M_b$. If the parities agree, halve these two
integers first. For odd $a,b$, for instance,
$(a+b)/2\le a/2+v\le a+2u$, and the same bound with $a,b$
exchanged holds. Thus either side can clear the difference
factor, leaving the other side for its own endpoint.
This proves $P(z)\in\Z[z]$.

For $c=h/k$ in lowest terms, $k>0$, multiply each even row
and each even column by $k$. Only entries of mixed parity
involve $c$, so
\[
                       \Delta=k^{2u}P(h/k)
\]
is a nonzero integer. A permutation term uses equally many
even-to-odd and odd-to-even positions, hence the degree of
$P$ is at most $2u$. Before the $D_a$ scalings all coefficients
of an entry are $m^{O(1)}$. Consequently each determinant term,
after multiplication by $k^{2u}$ and removal of the $D_a$
factors, is bounded by $m^{O(m)}(2+|h|+k)^{2u}$, by expanding
the mixed factors. The prime number theorem and a Riemann
sum in $t=a/(2m)$ now give
\begin{align*}
 \log|\Delta|&\le m^2 B(U)+2uH(c)+o(m^2),\\
 B(U)&=4\int_0^U\max(3t,t+V)\,dt
                 +4\int_0^V\max(2t,t+U)\,dt\\
 &=4\left(\frac32U^2+\frac14V^2
                        +V^2+\frac12U^2\right)
   =8U^2+5V^2 .
\end{align*}
Indeed the switches occur at $V/2\le U$ and $U\le V$,
respectively. For example, the first integral without its factor
four is $3U^2/2+\int_0^{V/2}(V-2t)\,dt$.

\emph{Step 2. Matching primes and the upper endpoint.}
For $p>2m$ matching $c$, set
\[
  l=\min(2m,(p-1)/2),\qquad
  u'=\min(u,\lfloor l/2\rfloor),\qquad v'=l-u'.
\]
The first $u'$ even and $v'$ odd shifts fit in the full lists,
and $u'\le v'\le2u'$ for large $m$. Temporarily use the smaller
clearing factors with $u',v'$ in place of $u,v$.
Every even shift is below $p/2$ and every odd shift below $2p/3$,
since $2v'\le4l/3$. Sums of shifts of opposite parity are at
most $2l<p$, and sums within one parity are even and less than
$2p$. Thus nonzero pole differences are units.

There are two kinds of exceptional shifts, precisely the shifts
at which the smaller clearing factor $D'_a$ contains $p$.
It contains just one power in either case. With
$G_{a,j}=F_{a,j}(1/2)-F_{a,j}(1/3)$ the singular terms are
\[
\begin{array}{c|c|c|c}
 a & t_a\in S_p & G_{a,j}\bmod\Zp
   &\text{values at }t_a\\ \hline
 a\text{ even},\ p/3<a<p/2 &a&-(3/p)^j
                            &(3D'_a/p,-3D'_a/p)\\
 a\text{ odd},\ p/2<a<2p/3 &p-a&(2/p)^j
                            &(2D'_a/p,2D'_a/p)
\end{array}
\]
In the second row no $|3i-1|$ can equal $p$ since it is even
and less than $2p$. Of $(1\pm p)/2$ exactly one is odd,
and its distance from $1/2$ is $p/2<a$. This explains the
positive upper-end contribution. The first row follows from
the unique even solution of $|3i-1|=p$.

For ordinary shifts use the scaled evaluations on $S_p$ as in
Lemma~\ref{lem:rankextended}. The proof there applies to a pair
of ordinary shifts since both are below $p/2$. For an exceptional
shift use only the indicated coordinate and put all other
values equal to zero. The ordered pair gives the row and column
values, in that order. In a mixed product with an exceptional
row the coefficient of its simple pole is $O_{b,1}(-a)$.
For the lower endpoint it equals $-O_{b,1}(t_a)$, and for the
upper endpoint it equals $O_{b,1}(t_a)$ modulo $p$. With an
exceptional column use $E_{b,1}(-a)=E_{b,1}(t_a)$ modulo $p$.
These signs give the two displayed products. For a coinciding
exceptional pair use $j=2$ in the table. Distinct exceptional
shifts have distinct coordinates. A collision between opposite
parities would require $a+b=p$, whereas $a+b\le2l-1<p$.
Thus distinct exceptional shifts yield zero after scaling,
since the poles are simple. This proves rank at most $|S_p|$.

The original factors are multiples of the smaller ones and
$k$ is a unit here. Restoring $2m-l$ rows and columns adds at
most $2(2m-l)$ to the rank. Thus
\[
 v_p(\Delta)\ge (2l-2m-|S_p|)_+
     =m\big(2\min(2,p/(2m))-2-p/(12m)\big)_++O(1).
\]
This is exactly $m g(p/m)+O(1)$.

\emph{Step 3. One common set of translates for each parity.}
Take $\sqrt{8m}<p\le2m$, $p>5$, with no restriction on $k$.
Work first with $p^2K(z)$ over $\Zp[z]$. It is integral there,
since every $|di-1|<3a\le8m<p^2$, and each pole difference
in Step 1 has absolute value below $p^2$. For $t$ odd take
$(A,B,d)=(2v,2u,2)$ and for $t$ even take $(A,B,d)=(2u,2v,3)$.
In either case select positive representatives satisfying
\[
                    t<R_d(A,B;p).
\]
For a fixed parity the complete group of shifts congruent
to $\pm t\bmod p$ has the form
\[
 a_i=|t+ip|,\qquad
 i\in I=\{i\in2\Z:|i|p<A\}
             \ \cup\ \{i\in2\Z+1:|i|p<B\}.
\]
Indeed the parity of $a_i$ is that of $t+i$. The distance
condition makes $|ip|-t$ and $|ip|+t$ lie strictly on the same
side of the relevant bound for every $i\ne0$. The index $0$
is included since $t<p/2\le m<2u$. Equality at a cutoff is
avoided by the strict inequality. This argument works even if
$I$ has gaps. The set is symmetric, contains zero, and is
identical for every selected representative of this parity.

We verify the two-power extraction on this index set.
Write $s_i=\operatorname{sgn}(t+ip)$ and multiply the rows
in the selected groups by $s_i$, obtaining a matrix $A_0$.
Separate the exact singular terms as
\[
 G_{a_i,j}=p^{-j}g_{j,i}+R_{j,i}(t),\qquad
                   R_{j,i}(t)\in\Zp,\quad j=1,2,
\]
using the rational sums in \eqref{eq:Fprincipal}.
For odd $t$ the cutoff check of Lemma~\ref{lem:twoF} applies
one index at a time. For even $t<p/3$ the cutoffs
$2i\pm2t/p$ and $3i\pm3t/p$ for $i>0$ can pass only $2i$ and
$3i$, respectively, and both integers are excluded. In both
cases $g_{j,i}$ is independent of $t$ within the chosen parity,
$g_{j,-i}=g_{j,i}$, and $g_{j,0}=0$.
Put $g_i=g_{1,i}$ and $Q_i=T_{a_i}-g_i/p$, using $z$ in
$T_{a_i}$. The regular-part identity
\[
                      Q_i\equiv Q_{-i}\pmod p
\]
holds coefficientwise. Indeed the target corrections agree,
and the new terms at opposite translates add in pairs to
$2ip/((ip)^2-(j-1/d_0)^2)$, where $d_0=2,3$ and
$j=-t+2,-t+4,\ldots,t$. For even $t$ the bound $3t<p$
ensures $0<|d_0j-1|<p$. For odd $t$ use $|2j-1|<p$
and the fact that $3j-1$ is even, nonzero and smaller in
absolute value than $2p$.

In one group the signed diagonal is $s_i g_{2,i}\bmod p^2$.
For $i\ne j$ the signed entry is
\[
 \frac{2(t+ip)}{2t+(i+j)p}
      \frac{g_i-g_j+p(Q_i-Q_j)}{j-i}
 \equiv
 \frac{g_i-g_j}{j-i}
   +p\left(\frac{Q_i-Q_j}{j-i}-\frac{g_i-g_j}{2t}\right)
      \pmod {p^2}.
\]
Here $|j-i|<4v/p<p$. The constant matrix is symmetric
and changes sign under simultaneous index reversal. Its
reduction is independent of $z$ and $t$ within the chosen
parity. Since reversal has one more even than odd dimension,
the reduction kills a nonzero reversal-invariant vector.
Lift that same vector $w$ with $w_{-i}=w_i$ in $\Zp$ at
every selected $t$, extending by zero outside the group to
obtain $w_t$. Between distinct groups all entries vanish
modulo $p$, since the squared shifts differ modulo $p$.
Consequently $A_0w_t$ and $w_t^{\mathsf T}A_0$ vanish modulo $p$.

Within a group the constant term has zero quadratic form on $w$.
The divided difference of $Q_i$ changes sign under reversal
modulo $p$, and $(g_i-g_j)/(2t)$ is skew-symmetric.
This gives $w_t^{\mathsf T}A_0w_t\equiv0\bmod p^2$.
For distinct selected $t,t'$ the contraction modulo $p^2$ is
\[
 p\,\frac{2t}{(t')^2-t^2}
                   \sum_{i,j\in I}w_iw_j(g_i-g_j)=0 .
\]
As in Step 5 of Lemma~\ref{lem:twoF}, a basis extension over
$\Zp$ therefore extracts one $p$ from each selected row and
column over $\Zp[z]$. If $h_0$ is the number of representatives,
the determinant has all coefficients divisible by $p^{2h_0}$.
We use the better of the two parities, without adding their
bounds. This gives
\[
   2h_0=\max\{R_2(2v,2u;p),R_3(2u,2v;p)\}+O(1).
\]

\emph{Step 4. Returning to the original scalings.}
For even labels $M_a\ge2v\ge p$. An odd label lacks a
factor $p$ exactly when $a<p-2u$ and $2a<p$. The former
condition implies the latter whenever it occurs, since
$2u\ge 4m/3\ge 2p/3$. Hence the number of missing factors
on each side is $(p-2u)_+/2+O(1)$. Every other label has
exactly one factor $p$ on each side. Compared with
$\det(p^2 K(z))$ this loses $(p-2u)_++O(1)$ powers in total.
Using integrality as well, the valuation of every coefficient
of $P(z)$ is at least
\[
  \left(\max\{R_2(2v,2u;p),R_3(2u,2v;p)\}-(p-2u)_+\right)_+
        -O(1)=mD_U(p/m)-O(1).
\]
Distances to fixed sets are $1$-Lipschitz, justifying the
bounded rounding error. Since $\deg P\le2u$, the same bound
holds for $\Delta=\sum_j ([z^j]P(z))\,h^j k^{2u-j}$ even if
$p\mid k$.

\emph{Step 5. Summation and numerical certificate.}
The support of $g$ starts at $24/11>2$. Thus the two prime
ranges give separate contributions. The prime number theorem
and $D_U(x)\le x/2$ give
\[
 \sum_{\sqrt{8m}<p\le2m}mD_U(p/m)\log p
       =m^2\int_0^2 D_U(x)\,dx+o(m^2).
\]
Combining Steps 1, 2 and 4, dividing by $m^2$ and rescaling
as in Theorem~\ref{th:allscale} proves the assertion since
$2uH(c)/m^2=48U H(c)/Z+o(1)$.

For $U=79/100$ we have $B(U)=12.3133$. The table gives
$\lfloor10^6\int_a^b D_U(x)\,dx\rfloor$ on successive intervals.
\[
\begin{array}{c|rrrr}
 [a,b]&[1/40,1/10]&[1/10,1/4]&[1/4,1/2]&[1/2,3/4]\\ \hline
 &1750&9082&33026&60125\\[2pt]
 [a,b]&[3/4,1]&[1,5/4]&[5/4,3/2]&[3/2,2]\\ \hline
 &108095&95359&114583&180650
\end{array}
\]
Here is the precise rational integration rule. First split at
$2U/j,2V/j$ for all positive integers $j$ giving interior points.
On each cell the nearest even index to $A/x$ is
$2\lfloor A/(2x)+1/2\rfloor$, and the nearest odd index to
$B/x$ is $2\lfloor B/(2x)\rfloor+1$. These indices and the signs
in the absolute values are constant in the open cell. Collect
the resulting four affine distances from both choices of
$(A,B)$ together with $0,x/2,x/3,x-2U$. Split further at
all interior intersections of distinct nonparallel lines in
this list. The ordering is then fixed, so $D_U$ is affine on
each resulting interval $[s,t]$ and contributes exactly
$(t-s)(D_U(s)+D_U(t))/2$. The procedure is implemented in
\texttt{asym\_fermat.py}. Dropping the initial interval
$[0,1/40]$ gives
\[
             C(U)\le12.3133-0.602670
                           =11.710630<11.711 .
\]
\end{proof}

\begin{corollary}\label{cor:unequalF}
Use the rational budget $C_+=11711/1000$ and set
\[
     \omega_+=C_+/24-1/11,\qquad
     \kappa_+=\frac{4-6\omega_+}{5(1+\omega_+)},\qquad
     \delta_F^+=1-\frac{11 C_+}{200}.
\]
For $H(c_X)=o(X)$, the defined Fermat exceptions satisfy
\[
    \liminf_{X\to\infty}\frac{E(X,c_X)}{\pi(X)}
            \ge\kappa_+=\frac{427074}{1844105}>0.23158 .
\]
Under the window hypotheses of Theorem~\ref{th:allwindow},
\[
        \liminf R_f(Y,X)\ge\delta_F^+
                        =\frac{71179}{200000}=0.355895 .
\]
This also bounds the lower relative logarithmic density at
every fixed rational target. For consecutive defined exceptions
to a fixed target,
\[
        \limsup_{j\to\infty}\frac{p_{j+1}}{p_j}
              \le \frac{35711}{12289}<2.906 .
\]
\end{corollary}

\begin{proof}
Theorem~\ref{th:unequalF} with $U=79/100$ gives
\eqref{eq:allscale} with $C_+$.
For the ordinary bound, the parameter in
Theorem~\ref{th:sharpF} becomes
\[
 \alpha=\frac56\frac{1-\omega_+}{1+\omega_+}
        =\frac{795895}{2212926}\in(0.35,0.37),
 \qquad Y=\frac56+\alpha .
\]
We check the change of range explicitly. With $r=1/6$ we have
\[
 r<1/(11\alpha)<1/(6\alpha)<6/11<1/Y<1,\qquad
 \alpha r<1/11,\qquad 6\alpha>Y .
\]
On the first two intervals of Step 2 of that proof the slopes
$72\alpha^2-2$ and $50\alpha^2-2$ are positive. The derivative
at $v_1$ is negative because $6\alpha>1$ and $5\alpha>1$.
On the third interval $(1+\alpha)v\le(1+\alpha)6/11<1$.
Thus the last quadratic still has the global maximum $C_+/24$
at $1/Y$. For the dual weights, $r<\alpha/Y<6/11<1/Y<1$
places both crossings on their required pieces. Step 3 therefore
gives the stated complement $(\alpha-r)/(1-r)=\kappa_+$.
The area $200/11$ of the triangular weight gives the window
claim by integration as in Theorem~\ref{th:allwindow}.
Finally put $\rho=(24-C_+)/(24+C_+)$. Take $r_0=1/4$ in
the proof of Theorem~\ref{th:gapratios}, since now $C_+<12$.
Indeed $1/4<\rho$ and $r_0/(1+\rho)>1/6$, so the decreasing
part of the kernel is still used throughout. The reciprocal
of $\rho$ gives the asserted bound.
\end{proof}

\subsection{Targets of linear logarithmic height}

The polynomial argument of Step 4 also removes the loss from
denominators in the unconditional Bernoulli divisibility.

\begin{corollary}\label{cor:coeffheight}
For Bernoulli residues the coefficient $72$ in
Lemma~\ref{lem:scaleheight} may be replaced by $48$.
For $H(c_X)\le X/1000$ the ordinary lower relative densities
of defined exceptions exceed $26.71\%$ for Bernoulli residues
and $22.51\%$ for Fermat quotients.
\end{corollary}

\begin{proof}
In the Bernoulli case choose the nonzero minor at $c=h/k$ as
in Theorem~\ref{th:allscale}, of size $n'=2m-d$, $d\le2$.
Keep its row and column sets fixed. Before multiplying rows
by $k$, replace $c$ by an indeterminate $z$. The minor becomes
a polynomial $P(z)\in\Z[z]$ of degree at most $n'$, since
each entry is affine with integral coefficients after the
endpoint scalings. All divisibilities in
Lemma~\ref{lem:regbern} hold over $\Zp[z]$. In fact the
operations are independent of the target, and the correction
is integral coefficientwise before extraction. In the
diagonal block the correction has order three and carries
$p^3$ at the selected shift. At distinct shifts neither pole
can have order three. Thus the transformed matrix after the
extractions has coefficients in $\Zp[z]$. The same
Cauchy--Binet expansion as in Theorem~\ref{th:allscale} shows
that each coefficient of the chosen minor is divisible by
$p^{\max(0,2|\mathcal J|-2d)}$. Multiplication by $k^{n'}$
after specialization preserves the bound even when $p\mid k$.
At matching primes, where $p\nmid k$, the additional deficiency
is unchanged. Thus the cost $m\log k$ of excluded primes
in Lemma~\ref{lem:scaleheight} disappears. The remaining cost
$2mH(c)$ gives $48H(c)/Z$ after rescaling.

Put $\eta=1/1000$. As in Corollary~\ref{cor:effectiveheight},
the cost of undefined comparisons is at most $\eta$.
For Bernoulli residues the added cost per unit dual weight
is now $2\eta$. The same finite truncation as there gives
\[
  0.2734192-0.1282(0.0974)^2
        -\big(1+2(0.6940+2(0.5000+0.1652))\big)\eta>0.2671 .
\]
For Fermat quotients use the dual scales $Yr^j$ and constant
weight $w=3Y/5$ in Corollary~\ref{cor:unequalF}, retaining
$j=0,1,2,3$. The omitted kernels vanish outside $[0,Yr^4]$,
so the increase in the positive-part integral is at most
$Yr^4$. By Theorem~\ref{th:unequalF} at $Z=Yr^jX$ the added
cost per unit weight is $2U\eta$ since
$(Z/(24X))48UH(c_X)/Z\le2U\eta$. Hence the bound is at least
\[
  \frac{427074}{1844105}
       -\frac{440000}{368821\cdot6^4}
       -\left(1+8\frac{79}{100}\frac{264000}{368821}\right)
          \frac1{1000}>0.2251 .
\]
\end{proof}

\section{The mixed Bernoulli kernels on multiplicative intervals}\label{sec:bernsharp}

We determine the optimal interval bound from the full family in
\cite[Proposition~4]{OgarkoW}.  The relevant parameter lies strictly
between $0.39649$ and $0.39650$.  The argument also gives a small
refinement of the numerical lower certificate for natural density.

\subsection{The input inequality}

For clarity we spell out the normalization.  Write $y_+=\max(y,0)$.
For $1/3\le h\le1$ and $x\ge0$, put
\[
 u=\min((x-1)_+,1),\qquad v=\min(u,h),\qquad
 j=(u-x/3)_+,\qquad o=\min(v,x/4),
\]
\[
 d=(\min(v,x/3)-x/4)_+,\qquad
 I=(|x-1|,\min(h,x-h,x/2)).
\]
An interval with its right endpoint at or below its left endpoint
has length zero.  Let $L,P,Q$ be the lengths of the intersections
of $I$ with $(0,x/4),(x/4,x/3),(x/3,x/2)$, respectively. Define
\begin{align*}
 z&=u+v+L-x/12+P-Q-2j,\\
 G_h(x)&=2(d+L)+(z-2o)_+,\\
 K_h(x)&=z_+-(z-2o)_+=\min(z_+,2o),\\
 P(h)&=5+8h^2-\int_0^{24}G_h(x)\,dx,\qquad
 R_h=\frac{P(h)}{6(1+h)^2},\\
 k_h(t)&=\frac{2}{1+h}K_h(12(1+h)t).
\end{align*}
The scalar $P(h)$ is distinct from the interval length $P$ in $z$.
Here $k_h$ is continuous, nonnegative and supported in $[1/24,1]$.
Indeed $o=0$ when $x\le1$, and for $x\ge4$ one has
$z=1+h-x/12$.

Let $A_X$ consist of the primes $p>5$ at which $c_X$ is defined
and differs from $b_p$.  For each fixed $r>0$ and $h\in[1/3,1]$,
the estimate of \cite[Proposition~4]{OgarkoW} gives
\begin{equation}\label{eq:bernO}
 \frac{1}{X}\sum_{p\notin A_X} k_h(p/(rX))\log p
 \le rR_h+o(1),\qquad H(c_X)=o(X).
\end{equation}
In this sum the same target is used even for $p>X$.  The height
condition is unchanged on replacing $X$ by $rX$.  Denominator
primes have total logarithmic weight at most $H(c_X)$.
We call a fixed set $A$ admissible if it satisfies
\eqref{eq:bernO} for every fixed $h,r$ with $A_X=A$.

\subsection{An exact threshold}

\begin{theorem}\label{th:sharpBern}
Let $b$ be the smaller root of
\[
 227774100b^2-227086860b+52294397=0.
\]
Put
\begin{gather*}
 A_0=-\frac{131224}{95095},\quad
 B_0=\frac{1144958}{95095},\quad C_0=\frac{74563}{114114},
\\
 h_0=\frac{24(1-b)-B_0}{2(A_0+24b(1-b))},
\quad s_0=1-\frac{2h_0b}{1+h_0}.
\end{gather*}
For every fixed $1/(7s_0)\le a<1$,
\begin{equation}\label{eq:bernI}
 \liminf_{X\to\infty}
 \frac{\#\{aX<p\le X:p\in A_X\}}{\pi(X)-\pi(aX)}
 \ge \frac{(b-a)_+}{1-a}.
\end{equation}
A single admissible set attains equality for all these $a$.
In particular, the proportion on $(x,3x]$ has lower limit
greater than $0.04149494751$. For a fixed rational target, the
successive exceptional primes $q_j$ satisfy
\[
 \limsup_{j\to\infty}\frac{q_{j+1}}{q_j}\le\frac1b<2.770108950.
\]
\end{theorem}

\begin{proof}
We first describe the part of each kernel that can contribute to
a terminal block. Set
\[
 \lambda_h=\frac{4h}{1+h},\qquad d_h=\frac{1-h}{1+h},
 \qquad V_h(t)=\min(\lambda_h,(2-2t)_+).
\]
We have $k_h\le V_h$ since $o\le h$ and $z\le 1+h-x/12$.
For the latter inequality, if $x\ge2$ there are no pairs.
For $1\le x<2$ one has $u=x-1$ and $L+P\le x/2-(x-1)$.
For $x<1$ we have $u=0$ and $L+P\le x/2$.

For $0.39649<h<0.39650$ we claim that
$k_h(t)=V_h(t)$ whenever $t\ge1/7$.
Indeed $x=12(1+h)t>2$, so $u=1$, $v=o=h$ and
$L=P=Q=0$. For $x\le3$ this gives
\[
 z=1+h-x/12-2(1-x/3)=h-1+7x/12\ge 2h .
\]
For $x\ge3$ we have $j=0$ and $z=1+h-x/12$, which gives the
claimed descending branch and its truncation.

On $[1/3,6/13]$ one has $P(h)=A_0h^2+B_0h+C_0$.
We give the rational integration checks below.  The choice of $b$
makes the quadratic
\[
 P(h)-24h(1-b)(1-bh)
  =(A_0+24b(1-b))h^2+(B_0-24(1-b))h+C_0
\]
a positive multiple of $(h-h_0)^2$.  In fact its discriminant is
$4(227774100b^2-227086860b+52294397)/1426425$.
Substitution of rational endpoints gives
\begin{align*}
 0.36099663167846257&<b<0.36099663167846258,\\
 0.39649&<h_0<0.39650,\qquad 0.79500<s_0<0.79503.
\end{align*}
In particular $1/7<bs_0<d_{h_0}<s_0<1$.
Integrating the plateau up to $d_h$ and then the linear branch gives,
when $bs\le d_h\le s\le1$,
\begin{align*}
 \int_{bs}^s V_h(t)\,dt
 &=\lambda_h(d_h-bs)+(1-d_h)^2-(1-s)^2\\
 &=1-d_h^2-(1-s)^2-\lambda_h b s\\
 &=(1-\lambda_h b/2)^2-d_h^2
    -(s-1+\lambda_h b/2)^2 .
\end{align*}
Moreover
\[
 (1-\lambda_h b/2)^2-d_h^2
 =\frac{(1+h-2hb)^2-(1-h)^2}{(1+h)^2}
 =\frac{4h(1-b)(1-bh)}{(1+h)^2}.
\]
The vanishing quadratic at $h_0$ therefore gives
$\int_{bs_0}^{s_0} k_{h_0}(t)\,dt=R_{h_0}$.

Suppose $a<b$ and let $w(u)=k_{h_0}(s_0u)$.
It equals $\lambda_{h_0}$ on $[a,b]$ and is at most this
value on $[b,1]$.  For $aX<p\le X$,
\[
 \lambda_{h_0}\mathbf1_{p\notin A_X}
 \le w(p/X)\mathbf1_{p\notin A_X}
       +(\lambda_{h_0}-w(p/X))\mathbf1_{p>bX}.
\]
Multiply by $(\log p)/X$ and sum. Extend the first sum on the
right to every prime and apply \eqref{eq:bernO} at $r=1/s_0$.
The prime number theorem bounds the resulting right side by
\[
 \frac{R_{h_0}}{s_0}+\lambda_{h_0}(1-b)
      -\int_b^1w(u)\,du+o(1)=\lambda_{h_0}(1-b)+o(1).
\]
Thus the exceptional weight on the interval is at least
$b-a+o(1)$ after division by $X$. Since $\log p=\log X+O_a(1)$
there, this proves \eqref{eq:bernI}.  When $a\ge b$ the assertion
follows from nonnegativity. Take $a=1/3$ for the numerical bound.
For any fixed $a<b$ sufficiently near $b$, apply the positive
bound at $X=q_j/a$.  For all large $j$ there exists an exception
strictly above $q_j$ and at most $q_j/a$.  Let $a$ increase to $b$.

To prove sharpness simultaneously for the entire family we need
\begin{equation}\label{eq:bernblock}
  \int_{bs}^s k_h(t)\,dt\le R_h\qquad(s>0,\ 1/3\le h\le1).
\end{equation}
For $h\le29/50$ we have $d_h\ge b/(1+b)$.
Consider the integral of $V_h$ as a function of $s$.
It increases up to $d_h$, since both endpoints lie on the
plateau. From $d_h$ to $\min(1,d_h/b)$ the completed square
above gives the upper bound $4h(1-b)(1-bh)/(1+h)^2$.
If $d_h/b<1$, then on $[d_h/b,1]$ its derivative is
\[
 (2-2s)-b(2-2bs)=2(1-b)(1-(1+b)s)\le0,
\]
because $d_h/b\ge1/(1+b)$. Beyond $1$ it is nonincreasing.
For $h\ge29/50$ use $k_h(t)\le(2-2t)_+$ throughout.
The integral of this last function on $[bs,s]$ is
$2(1-b)s-(1-b^2)s^2$ up to $s=1$ and is nonincreasing
thereafter.  Its maximum is $(1-b)/(1+b)$.  Thus it suffices to
check
\begin{align}
 P(h)&\ge24h(1-b)(1-bh) &&(1/3\le h\le29/50),\label{eq:bernqA}\\
 P(h)&\ge6(1+h)^2(1-b)/(1+b) &&(29/50\le h\le1).\label{eq:bernqB}
\end{align}

Here are details of the finite checks.  By the piecewise polynomial
calculation of \cite[proof of Theorem~7, upper certificate]{OgarkoW},
$P(h)$ is quadratic on each consecutive interval with endpoints
\[
 1/3,\quad 6/13,\quad 8/15,\quad 6/11,\quad 3/5,
 \quad 5/6,\quad 6/7,\quad 11/12,\quad 1.
\]
For each such interval $[l,r]$ evaluate $P$ at $l,(l+r)/2,r$.
For each evaluation split $[0,24]$ at the isolated intersections
of the lines $0,1,h,x-h,x-1,1-x,x/2,x/3,x/4$.
On each resulting interval $z-2o$ is affine. Insert any interior
sign change by linear interpolation. Now $G_h$ is affine on each
piece, so the trapezoidal sum gives its integral exactly.
If $u,v,w$ are the three values of $P$, its coefficients in
descending powers are
\[
 A=\frac{2(u+w-2v)}{(r-l)^2},\qquad
 B=\frac{w-u}{r-l}-A(r+l),\qquad C=u-l(Al+B).
\]
On the first interval this gives $A_0,B_0,C_0$, where
\eqref{eq:bernqA} follows from the double root.
On the other intervals split again at $29/50$ if necessary.
Replace $b$ on the right by $0.36099663167846257$, which increases
both right sides. Subtract the relevant quadratic from $Ah^2+Bh+C$.
The minimum of the resulting $Dh^2+Eh+F$ is the smaller endpoint
value, with $F-E^2/(4D)$ also tested when $D>0$ and $-E/(2D)$
lies in the interval.  Every one of these minima exceeds $1/1000$,
as verified by \texttt{verify\_bern.py}. This proves
\eqref{eq:bernblock}.

Finally take $X_n=100^n$ for $n\ge1$ and let $A$ contain every
prime outside the union of the blocks $(bX_n,X_n]$.  A support
interval $[rX/24,rX]$ meets at most one block because $100b>24$.
If it meets a block, the left side of \eqref{eq:bernO} equals
\[
 r\int_{bs}^s k_h(t)\,dt+o(1),\qquad s=X_n/(rX).
\]
Indeed partial summation against the prime number theorem gives
uniform error at moving endpoints, since $k_h$ has bounded
variation on its compact support.  Thus \eqref{eq:bernblock}
makes $A$ admissible. At $X=X_n$ the previous block ends at
$X_n/100<aX_n$, so the primes of $A$ in $(aX_n,X_n]$ occupy
precisely $(aX_n,bX_n]$ if $a<b$, and none otherwise.
The prime number theorem gives equality in \eqref{eq:bernI}
along this sequence.  The same empty blocks show sharpness of
the ratio bound for admissible sets.
\end{proof}

\subsection{A refinement of the finite natural-density certificate}

\begin{proposition}\label{th:bernTail}
For $H(c_X)=o(X)$,
\[
 \liminf_{X\to\infty}\frac{\#\{p\le X:p\in A_X\}}{\pi(X)}
 >0.294632312083519224 .
\]
\end{proposition}

\begin{proof}
For a finite list of triples $(h_i,r_i,w_i)$ with $w_i,r_i>0$,
put $T(t)=\sum_i w_i k_{h_i}(t/r_i)$.
On primes up to $X$, the function $\min(1,T(p/X))$ is bounded by
$\mathbf1_{p\in A_X}+T(p/X)\mathbf1_{p\notin A_X}$.
Sum with weights $(\log p)/X$, extend the second sum over every
prime, and use \eqref{eq:bernO} at the indicated scales. The prime
number theorem gives the lower bound
\[
 D=\int_0^1\min(1,T(t))\,dt-\sum_i w_i r_i R_{h_i}.
\]
The conversion to counting proportions uses
$\sum_{p\le X}\log(X/p)=\int_2^X\pi(t)\,dt/t=O(X/\log X)$.

Start with the 69 rows in \texttt{family.txt} of \cite{OgarkoW},
interpreting each integer triple $(i,j,k)$ as
$(i/10^{16},j/10^{17},k/10^{14})$. Append the five triples
\[
 \left(\frac{83639}{100000},\frac{365}{10^{13+n}},
             \frac{17}{25}\right),\qquad 0\le n\le4 .
\]
For exact integration, insert the zeros of $z$ as well as those
of $z-2o$ in the preceding construction and send each abscissa $x$
to $r_i x/(12(1+h_i))$. Combine the resulting knots in $[0,1]$
with both endpoints. If $T$ has values $u,v$ at the ends of a
piece of length $l$, its clipped integral is
\[
 \begin{cases}
 l(u+v)/2,&\max(u,v)\le1,\\
 l,&\min(u,v)\ge1,\\
 l-l(1-\min(u,v))^2/(2|v-u|),&\text{otherwise}.
 \end{cases}
\]
In the last line the missing triangle has height
$1-\min(u,v)$ and base $l(1-\min(u,v))/|v-u|$.
Exact rational arithmetic gives
\[
 \lfloor10^{18}D\rfloor=
 \begin{cases}
 294632312074522264&\text{for the original list},\\
 294632312083519224&\text{after the five additions}.
 \end{cases}
\]
The second value before flooring is strictly greater than its
floor. The accompanying script checks both comparisons.
This refinement stays inside the enclosure of
\cite[Theorem~7]{OgarkoW}. It does not improve the upper end of
that enclosure or the optimal weighted bound.
\end{proof}
\subsection{Moving targets on logarithmic windows}
\begin{corollary}\label{cor:windowB15}
Write $I_h=\int_0^1 k_h(t)\,dt$ and take the constant
\[
 q_*=\max_{1/3\le h\le1}(1-R_h/I_h)=0.41859828281402\ldots
\]
as evaluated in \cite[Lemma~5]{OgarkoW}. Suppose $Y\to\infty$,
$X/Y\to\infty$, and set $L_X=\max(Y,H(c_X))$. If
\[
 \log(L_X/Y)=o(\log(X/Y)),
\]
then
\[
 \liminf\frac{1}{\log(X/Y)}
       \sum_{\substack{Y<p\le X\\p\in A_X}}\frac{\log p}{p}\ge q_*.
\]
This includes $H(c_X)=O(Y)$ and allows larger heights.
\end{corollary}
\begin{proof}
Put $W=\log(X/Y)$, $Z=L_X\exp(\sqrt W)$. Then
$\log(Z/Y)=o(W)$, so $Z<X$ eventually, $H(c_X)/Z\to0$ and
$\log(X/Z)\sim W$. Fix a maximizing $h$.
The estimate for the complementary primes in
\cite[Proposition~4]{OgarkoW} holds uniformly at scales
$Z\le y\le24X$ for this single target $c_X$. Otherwise there
would be a sequence of violating scales tending to infinity
with $H(c_X)/y\le H(c_X)/Z\to0$, contradicting the
varying-target clause of that proposition.
Multiply the estimate in its unnormalized form by $dy/y^2$.
For $Z<p\le X$, substitution gives
\[
 \int_Z^{24X} k_h(p/y)\frac{dy}{y^2}
 =\frac1p\int_{p/(24X)}^{p/Z} k_h(t)\,dt=I_h/p
\]
by the support restriction. Thus the complementary weighted sum
on $(Z,X]$ is at most
$(R_h/I_h+o(1))\log(24X/Z)$. The full weighted sum there is
$\log(X/Z)+O(1)$. Subtract, retain the nonnegative additional
terms on $(Y,Z]$ and divide by $W$. This proves the claim.
The improvement is in the allowed height and interval. The
constant is precisely the earlier kernel optimum.
\end{proof}
\section{Recovering the interval at the origin}\label{sec:tail15}

We keep the unrounded cost of a finite integration and recover a
separate contribution from the omitted primes.
For $\alpha,\beta>0$ put $D_j(v,t)=\min_{k\in 2\mathbb Z+j}|v-kt|$ and
\[
 C_d(t)=\max\left\{
 \begin{aligned}
 &\min(t/3,D_0(\alpha,t),D_1(\beta,t)),\\
 &\min(2t/3,D_1(\alpha,t),D_0(\beta,t))
 \end{aligned}\right\}.
\]
In the arithmetic applications $\alpha=1+d$, $\beta=1-d$.
\begin{lemma}[A saving for every cutoff]\label{lem:tail15}
For $\eta>0$,
\[
 \int_0^\eta C_d(t)\,dt\ \ge\
 B(\eta):=\frac{\eta^2}{8}-
 \frac{\eta^3}{4}\left(\frac1\alpha+\frac1\beta\right).
\]
In \cite[(8.2)]{OgW} one may subtract $B(\eta)$ from each of the
quoted upper costs with its corresponding cutoff $\eta$.
\end{lemma}
\begin{proof}
Set $Y=1/\eta$ and $y=1/t$. Then
$\int_0^\eta C_d(t)\,dt=\int_Y^\infty y C_d(1/y)y^{-3}dy$.
For $0\le u\le1/2$ the second minimum after multiplication by $y$
is at least $u$ unless one of the distances from $\alpha y$ to the
odd integers or from $\beta y$ to the even integers is less than $u$.
For a fixed parity and multiplier $v$, each period of length $2/v$
contributes $2u/v$ to the bad length. Splitting $[Y,z]$
into full periods and one remainder bounds the bad length $A_v(z)$
by $u(z-Y)+2u/v$. Integration by parts yields
\[
 \int_Y^\infty y^{-3}\,dA_v(y)
 =3\int_Y^\infty A_v(y)y^{-4}\,dy
 \le \frac{u}{2Y^2}+\frac{2u}{vY^3}.
\]
The endpoint term vanishes since $A_v(z)\le z-Y$. Subtract both
bad integrals from $1/(2Y^2)$ and integrate the level $u$ from
zero to $1/2$. Tonelli's theorem gives the lower bound
\[
 \int_0^{1/2}
 \left(\frac{1-2u}{2Y^2}-\frac{2u}{Y^3}
       (\alpha^{-1}+\beta^{-1})\right)du=B(\eta).
\]
First use a fixed $0<\delta<\eta$. On $[\delta,\eta)$ the
additional valuation divided by the dimension $n$ is at least
$C_d(p/n)-O_\delta(1/n)$ by \cite[(8.1)]{OgW}. The prime number
theorem, after weighting by $\log p$ and dividing the total
valuation cost by $n^2$, gives the saving
$\int_\delta^\eta C_d(t)\,dt$ in the limit. These primes are below
the cutoff and the other common profiles vanish there.
Take the upper limit in $n$ first and then let $\delta$ decrease to
zero. No uniform error estimate in $\delta$ is required.
\end{proof}

\begin{theorem}[Long logarithmic intervals]\label{th:weighted15}
Let $\mathcal N$ consist of primes $p>5$ with $f_p\ne0$. For any
$Y\to\infty$ and $X/Y\to\infty$ one has
\[
 \liminf \frac{1}{\log(X/Y)}
 \sum_{\substack{Y<p\le X\\p\in\mathcal N}}\frac{\log p}{p}
 >0.4745826489378194.
\]
The same lower bound holds on $(5,X]$ with weights $(\log p)/p$
and $1/p$, normalized by $\log X$ and $\log\log X$, respectively.
\end{theorem}
\begin{proof}
Take $d=808/9951$, $\eta=2^{-19}$, and let
\[
 L=2\sum_{j=0}^{24}\frac{3^{-2j-1}}{2j+1},\quad
 C=\frac{180749538996144423796957}{10^{24}},\quad
 I=\frac{1728}{385}.
\]
The integral of $F(t)=\max(0,\min(11t/12-1,t/3,1-t/12))$ is $I$.
Indeed the vertices have abscissae $12/11,12/7,12/5,12$ and
ordinates $0,4/7,4/5,0$. The three trapezoids contribute
$(12/7-12/11)2/7$, $(12/5-12/7)(2/7+2/5)$ and $(12-12/5)2/5$.
In \cite[\S8.4]{OgW} the lower sum for the truncated common
integral is $C$, and the other common integral is $2/35-2d^2$.
The series for $\log2$ gives $L<\log2$. Consequently
\[
 R=\frac{13+6d+13d^2}{4}-(1+d)^2L-C-\frac2{35}+2d^2-B(\eta)
\]
is an upper cost by Lemma~\ref{lem:tail15}. Clearing denominators gives
\[
 2.35823683801415046\le R<2.35823683801415047,\qquad
 1-R/I>0.4745826489378194 .
\]
With $B(\eta)$ set to zero the last ratio rounded
down to seventeen places is $0.47458264893771816$.

Write $\mathcal W$ for the complementary primes above five.
The estimate and \cite[(8.2)]{OgW} imply
$\sum_{p\in\mathcal W} F(p/y)\log p\le(R+o(1))y$ for real
$y\to\infty$. Indeed round $y$ down to a multiple of
$19902$. The Lipschitz error per weight is $O(1/y)$ on
$p\le12y$ and the total error is $O(1)$ by the prime number theorem.
Integrate against $dy/y^2$ from $Y/12$ to $11X/12$.
Each prime $Y<p\le X$ contributes its entire integral
\[
 \int_{Y/12}^{11X/12}F(p/y)\frac{dy}{y^2}
 =\frac1p\int_{12p/(11X)}^{12p/Y}F(t)\,dt=\frac I p.
\]
All further terms are nonnegative. The right side is at most
$(R+o(1))(\log(X/Y)+\log11)$ since the lower endpoint tends to
infinity. The sum over all primes on the interval is
$\log(X/Y)+O(1)$ by Mertens' estimate. Subtract and divide.
Taking $Y=\log X$ gives the first full-range assertion by positivity.
If $A(x)$ is the full weighted sum for $\mathcal N$, partial
summation gives $A(X)/\log X+\int_5^X A(t)/(t\log^2 t)\,dt$
for the reciprocal-prime sum. Using $A(t)\ge(1-R/I-\epsilon)\log t$
for all sufficiently large $t$ and letting $\epsilon$ decrease to
zero proves the remaining assertion.
\end{proof}
\section{Overlapping dilations for the zero Fermat target}
\label{sec:wieferich-periodic}

Write $\mathcal W=\{p>5:f_p=0\}$ and let $\mathcal N$ be its complement
among primes greater than five. This section concerns the single target
zero. We start from the determinant inequalities of
Ogarko~\cite[\S8.4, (8.2)]{OgW}. In his proof of Theorem~1.1 the
finite combination gives the displayed lower bound $0.336767576949126$.
Geometric repetition for a single profile already enters
\cite[proof of Theorem~7.4]{OgW}. We combine a finite initial list
with an indefinitely repeated group of different dilations and profiles. Adjacent groups
overlap, so integrating each group separately would overcount.
We give an exact formula which uses only two finite calculations.

\begin{theorem}\label{th:wieferich-periodic}
The lower relative natural density satisfies
\[
 \liminf_{X\to\infty}
 \frac{\#\{p\le X:p\in\mathcal N\}}{\pi(X)}
 >0.3367676963 .
\]
With the upper bounds for the costs printed in
\cite[\S8.4]{OgW} alone, the same dilations give a lower bound
strictly greater than $0.33676769505$.
\end{theorem}

\subsection{A general finite calculation for a repeated group}
Let $\mathcal B$ be a subset of the primes. Suppose that for each index
$d$ we have a nonnegative, compactly supported Lipschitz function
$P_d$ on $[0,\infty)$ and a constant $R_d^*$ such that
\begin{equation}\label{eq:wd-cost}
 \sum_{p\in\mathcal B} P_d(p/n)\log p
       \le (R_d^*+o(1))n
\end{equation}
as $n$ tends to infinity through multiples of a fixed positive integer
$m_d$. Given a finite list $L$ of triples $(d,s,y)$ with $s>0$ and
$y\ge0$, define
\[
 H_L(u)=\sum_{L} yP_d(su),\qquad
 T_L=\sum_L yR_d^*/s,\qquad C(v)=\min(1,v).
\]
Here and below sums over lists retain multiplicities. Put
\[
 J(L)=\int_0^1 C(H_L(u))\,du-T_L.
\]
The following finite estimate is the argument of
\cite[proof of Theorem~1.1]{OgW}. We include the details because
the order of the two limits matters.

\begin{lemma}\label{lem:wd-finite}
For every fixed finite list $L$,
\[
 \liminf_{X\to\infty}
 \frac{\#\{p\le X:p\notin\mathcal B\}}{\pi(X)}\ge J(L).
\]
\end{lemma}

\begin{proof}
For one triple put $n=m_d\lfloor X/(s m_d)\rfloor$.
Then $n=X/s+O(1)$ and, uniformly for $p\le X$,
\[
 \left|\frac pn-\frac{sp}X\right|
 =\frac{p|X-sn|}{nX}=O(X^{-1}).
\]
The resulting error in the weighted sum is
$O(X^{-1}\sum_{p\le X}\log p)=O(1)$ by the prime number theorem.
We discard terms with $p>X$ in~\eqref{eq:wd-cost} by nonnegativity,
multiply by $y$, sum over $L$ and divide by $X$. This gives
\[
 X^{-1}\sum_{\substack{p\le X\\p\in\mathcal B}}
 H_L(p/X)\log p\le T_L+o(1).
\]
For any $v\ge0$ we have
$\mathbf 1_{p\notin\mathcal B}\ge C(v)-\mathbf 1_{p\in\mathcal B}v$.
Apply this with $v=H_L(p/X)$. The prime number theorem gives
$X^{-1}\sum_{p\le X}C(H_L(p/X))\log p\to\int_0^1 C(H_L(u))\,du$,
first for step functions by taking differences of prime sums, then
by uniform approximation of the continuous integrand.
It follows that the lower limit of the complementary weighted sum
divided by $X$ is at least $J(L)$. Its numerator is at most
$\log X\cdot\#\{p\le X:p\notin\mathcal B\}$. Since
$\pi(X)\log X/X\to1$, this proves the assertion.
\end{proof}

Let $D_q L$ replace $s$ by $qs$ in every triple. For a fixed
initial list $U$, a nonempty group $V$ and $q>1$, form the concatenation
\[
 L_j=U\sqcup V\sqcup D_q V\sqcup\cdots\sqcup D_{q^j}V,
 \qquad J_j=J(L_j)\quad (j\ge0),
\]
with $L_0=U\sqcup V$. Write $G=H_V$.

\begin{proposition}\label{prop:wd-repeat}
Assume $G$ is supported in $[a,b]\subset(0,1]$ and
$H_U$ vanishes on $[0,c)$, where $c>0$. Choose any integer
$h\ge1$ such that $b/q^h<c$ and $b/q^{h+1}<a$. Then the lower
relative density of primes outside $\mathcal B$ is at least
\begin{equation}\label{eq:wd-repeat}
 \lim_{j\to\infty} J_j=\frac{qJ_h-J_{h-1}}{q-1}.
\end{equation}
\end{proposition}

\begin{proof}
Fix $j\ge h$. The increment in the integral upon appending
$G(q^j u)$ vanishes outside $[a/q^j,b/q^j]$. On this interval
$u\le b/q^h<c$, so the initial list contributes zero.
If $0\le i\le j-h-1$, then
$q^i u\le b/q^{h+1}<a$, so the $i$th copy vanishes as well.
Thus the preceding $h$ copies are the only possible interactions.
Set $v=q^{j-h}u$ and $K(v)=\sum_{i=0}^{h-1}G(q^iv)$.
Since $[a/q^h,b/q^h]\subset[0,1]$, the increment in the integral equals
\[
 q^{h-j}\int_0^1\bigl(C(K(v)+G(q^hv))-C(K(v))\bigr)\,dv.
\]
The increment in the cost is $q^{-j}T_V=q^{h-j}(q^{-h}T_V)$.
At $j=h$ these are exactly the increments defining $J_h-J_{h-1}$.
Consequently $J_j-J_{j-1}=q^{h-j}(J_h-J_{h-1})$. Summing gives
\[
 \lim_{j\to\infty}J_j
 =J_{h-1}+\frac{J_h-J_{h-1}}{1-q^{-1}}
 =\frac{qJ_h-J_{h-1}}{q-1}.
\]
Lemma~\ref{lem:wd-finite} applies for every fixed $j$ before passing
to this limit. No uniform estimate for an increasing number of
determinants is required.
\end{proof}

\subsection{A rational choice of dilations}
\begin{proof}[Proof of Theorem~\ref{th:wieferich-periodic}]
Take $\mathcal B=\mathcal W$. We recall the precise inputs of
\cite[\S\S8.3--8.4]{OgW} needed in this calculation. The symbol $*$
stands for $d=808/9951$, and $x_+=\max(0,x)$. The profiles are
\begin{align*}
 P_*(t)&=\bigl(\min(11t/12-1,t/3,1-t/12)\bigr)_+,\\
 P_d(t)&=\bigl(\min(t-1-d,5t/12-d,1-d,1-t/12)\bigr)_+
       \qquad (d\ne *).
\end{align*}
For each of the five parameters used here, the published upper
bounds $\widehat R_d$ in~\eqref{eq:wd-cost} are as follows.
\[
\begin{array}{c|r}
 d&10^{11}\widehat R_d\\ \hline
 *&235823683802\\
 0.4361&220050114225\\
 0.4364&220012426873\\
 0.4372&219911793214\\
 0.4444&218997822715
\end{array}
\]
The allowed step $m_d$ is twice the denominator of the reduced
fraction $d$. For $\alpha=1+d$, $\beta=1-d$ put
$\eta=2^{-19}$ at $*$ and $\eta=\alpha/4096$ otherwise.
We perform the calculation first with $R_d^*=\widehat R_d$
and then with
\[
 R_d^*=\widehat R_d-
 \left(\frac{\eta^2}{8}-
 \frac{\eta^3}{4}\left(\frac1\alpha+\frac1\beta\right)\right).
\]
The second choice follows from Lemma~\ref{lem:tail15} applied to
the previously omitted integral. We use the cited determinant bounds
in both calculations.

Set $q=5.75116788607$. In the array below, the first eleven rows
constitute $U$ and the last three constitute $V$. Every decimal
in the input is exact.
\[
\begin{array}{crr}
 d&s&y\\\hline
0.4444 & 9.36167532337 & 0.64147636109\\
* & 9.68581636149 & 1.01495377542\\
0.4361 & 52.97174678828 & 0.53910546184\\
* & 54.68305258475 & 0.74596663303\\
* & 56.61850106933 & 0.34321183106\\
0.4372 & 305.24123538252 & 0.56062272989\\
* & 315.14164601827 & 0.67448116201\\
* & 325.06140665646 & 0.39862552389\\
0.4372 & 1755.04668152631 & 0.55638371152\\
* & 1811.59978821064 & 0.68872054599\\
* & 1870.57032066472 & 0.38768156204\\
\hline
0.4364 & 10091.99143515669 & 0.55740366333\\
* & 10422.97674909882 & 0.68584729535\\
* & 10756.85089038709 & 0.38914505697\\
\end{array}
\]
For a row with label $d$ the support is
$[\ell_d/s,12/s]$, where $\ell_*=12/11$ and $\ell_d=1+d$
otherwise. Take $a=\min_V\ell_d/s$, $b=\max_V 12/s$ and
$c=\min_U\ell_d/s$. Direct comparison gives
\[
 0<b/q^2<0.000036<a<0.000102<b/q
       <0.000207<c,\qquad b<0.001190 .
\]
Thus successive copies overlap, and $h=1$ suffices.

For completeness we specify the integration and all rounding.
Start with $0,1$ and insert the interior points $t/s$ for every
row, where the possible values of $t$ are
\[
 \begin{array}{c|l}
 *& 12/11,\ 12/7,\ 12/5,\ 12\\
 d\ne *&1+d,\ 12/7,\ 12/5,\ 12d,\ 12 .
 \end{array}
\]
These are the endpoints and slope changes of the displayed profiles.
On consecutive points $u<v$, let $l=H_{L_j}(u)$, $r=H_{L_j}(v)$.
If $(l-1)(r-1)<0$, insert $w=u+(v-u)(1-l)/(r-l)$.
On each resulting piece $[u',v']$ the integral is
\[
 \frac{v'-u'}2\bigl(C(H_{L_j}(u'))+C(H_{L_j}(v'))\bigr)
\]
because the clipped function is affine there.
For $L_0$ there are 60 intervals before clipping and 14 interior
crossings. For $L_1$ there are 73 intervals and 16 crossings.
Writing $A_j$ for the integral and $T_j$ for the cost, all entries
below are rounded down to 18 places. Thus each displayed entry
bounds the exact value from below with error less than $10^{-18}$.
\[
\begin{array}{c|ccc}
 j&A_j&T_j\text{ before correction}&T_j\text{ after correction}\\\hline
 0&0.817165763567061679&0.480457797660840036&0.480457796407503346\\
 1&0.817278051937985155&0.480520742452847280&0.480520741199363206
\end{array}
\]
In~\eqref{eq:wd-repeat} the coefficient of $J_0$ is negative.
For a lower bound one therefore subtracts an upper bound for $J_0$
and uses a lower bound for $J_1$. Explicitly, with bars denoting
the rounded entries and $e=10^{-18}$, a lower bound is
\[
 \frac{q(\bar A_1-\bar T_1-e)-(\bar A_0+e-\bar T_0)}{q-1}.
\]
This exceeds $0.33676769505$ before correction and
$0.3367676963$ after correction. The accompanying
\texttt{wieferich\_dilates.py} checks both inequalities by rational
arithmetic using the five cited costs as inputs.
\end{proof}

\begin{remark}[Choice of the input]
The calculation can be located by a small constrained search.
Group the rows in successive groups of sizes $2,3,3,3,3$, with
one nonstarred row in each group. Write $z_i=s_i y_i$.
Consider an interval where all arguments of group $A$ lie in
$(12/7,12/5)$, the first two arguments of the next group $B$ lie
on their terminal decreasing pieces and the remaining profiles
vanish. If $i$ is the first row of $A$ and $j$ the first row of $B$,
the sum on this interval is
\[
 -d_i y_i+y_j+y_{j+1}
 +\frac{u}{12}\left(5z_i+4\sum_{k\in A\setminus\{i\}}z_k
                -z_j-z_{j+1}\right).
\]
For a plateau at height one, set the constant term equal to one
and the slope equal to zero. These are linear constraints in
$y,z$. In the final group, $B$ is a dilated copy of $A$, so
$y_j=y_i$, $y_{j+1}=y_{i+1}$ and the slope equation gives
\[
 q=\frac{5z_i+4z_{i+1}+4z_{i+2}}{z_i+z_{i+1}} .
\]
Optimizing under these constraints led to the displayed input.
Rounding can break exact equality on a plateau. The integration
above tests all crossings afresh and does not assume the constraints
or the optimality of the chosen parameters.
\end{remark}
\begin{remark}[Checking the input costs]
The optional program \texttt{verify\_ogarko\_costs.py} recomputes
the five upper bounds by the quadrature of \cite[\S8.4]{OgW}.
For clarity, write $\alpha=A/D$, $\beta=B/D$ with a common denominator
and put $L=\operatorname{lcm}(D,2A,2B,3A,3B,A+B,A-B)$.
With $1/t=Dk/L$, the reciprocal grid is obtained by merging
the multiples of $L/r$ for $r=2A,2B,3A,3B,A+B,A-B$, together
with the endpoints. Write $x=\operatorname{dist}(Ak,2L\mathbb Z)$
and $y=\operatorname{dist}(Bk,2L\mathbb Z)$. Substituting
$t=L/(Dk)$ into the common valuation profile yields
\[
 C_d(t)=\frac{g_k}{3Dk},\qquad
 g_k=\max\{\min(L,3x,3L-3y),\min(2L,3L-3x,3y)\}.
\]
The reciprocal grid includes every change of slope of $C_d$.
For consecutive indices $i<k$, multiply the width
$L(k-i)/(Dik)$ by the mean of the endpoint values. This gives
\[
 \frac{L(k-i)(kg_i+ig_k)}{6(Dik)^2}.
\]
The program rounds this rational number down separately on each
interval, using 24 places at $*$ and 20 at the other parameters.
It also uses $2\sum_{j=0}^{24}3^{-2j-1}/(2j+1)<\log 2$,
by the positive series for $2\operatorname{arctanh}(1/3)$,
and integrates the remaining affine pieces exactly.
Rounding the resulting upper bounds up to multiples of $10^{-11}$
recovers all five cited values.
\end{remark}

\section{Refined costs and a geometric continuation}\label{sec:cost16}

We refine two certificates, retaining the determinant estimates of
\cite{OgarkoW,OgW} as inputs. For Bernoulli residues the change
occurs at the last scales of the finite combination. For Fermat
quotients we retain the scales of Section~\ref{sec:wieferich-periodic}
and reduce the costs at those scales. In the next section a single
one of those reduced costs also gives an interval threshold.

\begin{theorem}\label{th:cost16}
The lower relative natural density of the Bernoulli exceptions for
$H(c_X)=o(X)$ exceeds $0.29463231208360215$. For the Fermat target
zero the lower relative natural density exceeds
$0.33676769703891438$ and the lower density on the logarithmic
windows of Theorem~\ref{th:weighted15} exceeds $0.4745826489378635$.
\end{theorem}
\begin{proof}
\emph{Step 1. A continuation of the Bernoulli combination.}
Use the $69$ triples of \cite{OgarkoW} as in
Proposition~\ref{th:bernTail} and retain their original units.
For $i=0,\ldots,j$, append the triples
\[
 (h,s/q^i,w),\qquad
 h=0.82,\quad s=0.369475\cdot10^{-10},\quad
 w=0.657065,\quad q=8.6051 .
\]
These replace the five additions there. Write $J_j$ for the clipped
integral minus its charge. A row $(h,r,w)$ contributes
$wk_h(u/r)$ before clipping and costs $rwR_h$.
The added row with $i=0$ has support in $[s/24,s]$. If $c$ is
the minimum of $r/24$ over the original rows then
\[
 c=\frac{29827800}{24\cdot10^{17}},\qquad s/q<c,\qquad s/q^2<s/24 .
\]
Hence for $i\ge1$ the newly added row interacts at most with
its immediate predecessor. Its contribution to the increment
in the clipped integral is
\[
 \int_{s/(24q^i)}^{s/q^i}
 \big\{C(wk_h(q^iu/s)+wk_h(q^{i-1}u/s))
           -C(wk_h(q^{i-1}u/s))\big\}\,du,
\]
where $C(v)=\min(1,v)$. Substituting $v=q^{i-1}u$ gives the
increment at $i=1$ multiplied by $q^{1-i}$. The charge scales
by the same factor. For any fixed $j$ the finite combination is admissible.
Writing $\Delta=J_1-J_0>0$ gives
\[
 J_j=J_0+\Delta\sum_{a=0}^{j-1}q^{-a}
   =J_0+\frac{q\Delta}{q-1}(1-q^{-j}).
\]
Take the lower limit in the prime cutoff first for each fixed
$j$, then the supremum of the resulting lower bounds. Thus
the argument does not require an error term uniform in an
unbounded number of scales. The geometric sum gives
\[
 J_\infty=\frac{qJ_1-J_0}{q-1}.
\]
The finite calculation in \texttt{bern\_recurrence.py} uses the
affine knots and slope changes of Proposition~\ref{th:bernTail}.
For an independent check, the floors after multiplication by
$10^{22}$ are
\[
\begin{array}{r|r}
 J_0&2946323120825667607346\\
 J_1&2946323120834818301273\\
 J_2&2946323120835881704828\\
 J_\infty&2946323120836021532517
\end{array}
\]
For each fixed $j$ all the scales in this list are constant
multiples of $X$. The height condition thus suffices for every
use of \eqref{eq:bernO}. We first pass to the lower limit in $X$
and then to the limit in $j$. This proves the first assertion.
The refinement remains within the enclosure in \cite[Theorem~7]{OgarkoW}.

\emph{Step 2. Common quadrature for the five Fermat costs.}
For all five profiles of Section~\ref{sec:wieferich-periodic} take
$\eta=2^{-20}$. Follow the integer quadrature at the end of that
section, terminating the reciprocal grid at $2^{20}$ and rounding
each interval down separately to a multiple of $10^{-26}$.
If $\alpha=A/D$, $\beta=B/D$ and $L$ is the least common multiple
used there, the last index is $L2^{20}/D$. For the consecutive
indices $i<k$ add
\[
 \left\lfloor 10^{26}
 \frac{L(k-i)(kg_i+ig_k)}{6(Dik)^2}\right\rfloor .
\]
The resulting sums $S_d$ and the numbers of intervals are
\[
\begin{array}{c|r|r}
 d&\text{intervals}&S_d\\ \hline
 *&10654983&18074953899668338689750139\\
 0.4361&11399483&44393888219232060222007414\\
 0.4364&11397597&44410768613747670932317655\\
 0.4372&11399274&44455650723431381802174925\\
 0.4444&11414374&44850424747690931749217116
\end{array}
\]
Write $L_2=2\sum_{j=0}^{24}3^{-2j-1}/(2j+1)$.
For the star use $d=808/9951$, $H=(13+6d+13d^2)/4$, $G=0$,
$N=2/35-2d^2$. For the other rows use
\begin{align*}
 H&=2+7\alpha^2/6,\qquad u=11\beta/6-1,\quad v=5\alpha/12-d,\\
 G&=(2\beta-12/11)u/2+(\alpha-2\beta)(u+v)/2,\\
 N&=7(12/7-\alpha)^2/24+(12d-12/5)(1-\alpha/6-\beta)/2 .
\end{align*}
Indeed the two pieces of $G$ have respective endpoint heights
$(0,u)$ and $(u,v)$, and the two triangular pieces of $N$ have
bases $12/7-\alpha$, $12d-12/5$ and heights
$7(12/7-\alpha)/12$, $1-\alpha/6-\beta$. These are precisely
the integrated common profiles of \cite[\S\S8.2--8.4]{OgW}.
Lemma~\ref{lem:tail15} now permits the rational cost
\[
 R_d^\circ=H-\alpha^2L_2-10^{-26}S_d-G-N-B(\eta).
\]
All errors have the correct direction since the common valuations
are subtracted. The script \texttt{extended\_cost.py} builds the
table. Using it, \texttt{periodic.py} gives
\[
 0.474582648937863579
 \ \le\ 1-\frac{385R_*^\circ}{1728}\
 <0.474582648937863580 .
\]
Apply the integration argument of Theorem~\ref{th:weighted15}
with this cost.

\emph{Step 3. Cost propagation.}
In the original list of fourteen dilations, replace each charge
by $yR_d^\circ/s$. Denote the clipped integrals and charges
before and after adjoining the first scaled copy by $A_j,T_j$
for $j=0,1$, respectively. The same exact integration gives
\[
\begin{array}{c|r|r}
 j&\lfloor10^{22}A_j\rfloor&\lfloor10^{22}T_j\rfloor\\\hline
 0&8171657635670616799064&4804577956757156642435\\
 1&8172780519379851554291&4805207404674894940249
\end{array}
\]
Use $q=5.75116788607$ here. Substitution in \eqref{eq:wd-repeat}
with $J_j=A_j-T_j$ gives
\[
 \left\lfloor10^{22}\frac{qJ_1-J_0}{q-1}\right\rfloor
 =3367676970389143899254 .
\]
The script uses the exact rationals before the final floor and
checks $q(J_2-J_1)=J_1-J_0$ independently. This proves the last
natural-density estimate.
\end{proof}

\section{The terminal interval for five Fermat profiles}\label{sec:interval16}

Fix the five kernels $P_d$ above with costs $R_d^\circ$. Say that
a set $\mathcal A$ of primes satisfies their inequalities when
its complement obeys \eqref{eq:wd-cost} for each of these five
choices. By rounding the scale, the inequalities hold for real
scales tending to infinity. The target in this section is zero.
Write
\[
 d_0=0.4444,\quad \beta_0=1-d_0,\quad
 v=\sqrt{d_0^2+R_{d_0}^\circ/6},\qquad b=(1-v)/\beta_0 .
\]
Here $d_0$ denotes the selected decimal in this section only.
The star retains the distinct parameter $808/9951$.

\begin{theorem}[A sharp terminal interval]\label{th:interval16}
For each fixed $1/(5v)\le a<1$ and every set satisfying the five
inequalities,
\[
 \liminf_{X\to\infty}
 \frac{\#\{aX<p\le X:p\in\mathcal A\}}{\pi(X)-\pi(aX)}
 \ge \frac{(b-a)_+}{1-a}.
\]
There is one set attaining equality for every such $a$.
In particular for the base-two non-Wieferich primes $\mathcal N$
the lower proportion on $(x,3x]$ exceeds $0.17496809389848859$.
Their successive elements $p_j$ satisfy
$\limsup p_{j+1}/p_j\le 1/b<2.222328$.
\end{theorem}
\begin{proof}
\emph{Step 1. Endpoint computation.}
The rational cost gives, by squaring the positive endpoints,
\[
 0.44997872926565906<b<0.44997872926565907,\qquad
 1/5<bv<d_0<v<1 .
\]
The inequality with seventeen decimal places for the proportion
below uses the tighter lower bound
$b>0.449978729265659062$, also obtained by squaring.
For $d\ne *$ write $\beta=1-d$. In the variable $z=t/12$ we have
\[
 P_d(12z)\le V_d(z)=\min(\beta,(1-z)_+),
 \qquad P_d(12z)=V_d(z)\quad(z\ge 1/5).
\]
Indeed at $1/5$ the increasing branch $5z-d$ reaches $\beta$
and $12z-1-d\ge\beta$. Hence these branches can be omitted
thereafter. The plateau ends at $z=d$. Direct integration gives
\begin{align*}
 12\int_{bv}^{v}P_{d_0}(12z)\,dz
 &=12\beta_0(d_0-bv)+6\big(\beta_0^2-(1-v)^2\big)\\
 &=6\big((1-\beta_0 b)^2-d_0^2\big)=R_{d_0}^\circ .
\end{align*}
The second equality follows by expanding and using $v=1-\beta_0 b$.

\emph{Step 2. The lower bound.}
It suffices to consider $a<b$. Set $W(u)=P_{d_0}(12vu)$.
Then $W=\beta_0$ on $[a,b]$ and $0\le W\le\beta_0$ afterwards.
For $p\in(aX,X]$ we have
\[
 \beta_0{\bf1}_{p\notin\mathcal A}
 \le W(p/X){\bf1}_{p\notin\mathcal A}
       +(\beta_0-W(p/X)){\bf1}_{p>bX}.
\]
Weight by $(\log p)/X$. Extend the first term on the right to
every prime, using the inequality at scale $X/(12v)$. By the
prime number theorem the upper limit of the sum is at most
\[
 \frac{R_{d_0}^\circ}{12v}+\beta_0(1-b)
       -\int_b^1 W(u)\,du=\beta_0(1-b).
\]
After division by $\beta_0$, subtraction from $1-a$ leaves
$b-a$. Since $\log p=\log X+O_a(1)$ throughout, dividing by
$1-a$ proves the assertion. Put $a=1/3$ for the numerical
consequence. For fixed $a<b$ sufficiently close to $b$, apply
the result at $X=p_j/a$. Some prime of $\mathcal N$ lies above
$p_j$ and at most $p_j/a$ for all sufficiently large $j$. Let
$a$ increase to $b$.

\emph{Step 3. One block satisfies every inequality.}
For $d\ne *$ and $s>0$ consider $12\int_{bs}^s V_d(z)\,dz$.
For $s\le d$ this increases linearly. In the region
$bs\le d\le s\le1$ the integral is
\[
 6\big((1-b\beta)^2-d^2-(s-1+b\beta)^2\big).
\]
The maximum occurs at $s=1-b\beta$ in this region because
$d\ge b/(1+b)$ and $d\le1$. Indeed $b(1-b\beta)\le d$
is equivalent to $b\le(1+b)d$.
If $d/b<1$, the derivative for $d/b\le s\le1$ is
$12(1-b)(1-(1+b)s)\le0$. For $s\ge1$ the integral cannot
increase. Thus the block fits provided
$6((1-b\beta)^2-d^2)\le R_d^\circ$. There is equality for $d_0$.
For the other three decimals substitute the smaller rational
$0.44997872926565906$ on the left, which increases it. The
resulting differences $R_d^\circ-6((1-b\beta)^2-d^2)$ remain
strictly positive by the integer comparisons in \texttt{periodic.py}.

For the star use the larger envelope $(1-z)_+$. Up to $s=1$ its
integral multiplied by twelve is
$12(1-b)s-6(1-b^2)s^2$. Its maximum is
$6(1-b)/(1+b)<R_*^\circ$, attained at $s=1/(1+b)$.
It follows that for every $u>0$ and all five rows,
\[
 \int_{bu}^{u}P_d(t)\,dt\le R_d^\circ .
\]

\emph{Step 4. Simultaneous attainment.}
Delete from the primes the blocks $(b100^j,100^j]$, $j\ge1$.
Since every profile is supported in $[1,12]$ and $100b>12$,
a scaled support meets at most one deleted block. When it meets
one, set $u=100^j/y$ for the current scale $y$. Partial summation
against the prime number theorem gives a normalized cost
$\int_{bu}^uP_d(t)\,dt+o(1)$. The error is uniform in the two
endpoints, since the profiles have bounded variation on a fixed
compact interval. The preceding bound proves admissibility.
At $X=100^j$ the previous deletion ends below $aX$, so the
surviving part of $(aX,X]$ is $(aX,bX]$ for $a<b$ and empty
otherwise. The prime number theorem gives equality along this
sequence. This sharpness concerns only the five specified
inequalities.
\end{proof}

\section{A periodic mean for the Fermat tail}
\label{sec:Vnew17}

\subsection{A refinement of the Fermat constants}

For the rational parameters in Section~\ref{sec:cost16}, a joint
average of the two distances improves Lemma~\ref{lem:tail15}.
Write $\alpha=A/D$, $\beta=B/D$ with $A,B,D$ positive integers,
$g=\gcd(A,B)$, $T=2D/g$ and $m_0=\max(A,B)/g$.

\begin{lemma}\label{lem:Vperiod17}
For the kernel $C_d$ of Section~\ref{sec:tail15} and $Y>0$,
\[
 \frac{(32/81-1/m_0)_+}{2(Y+T)^2}
 \ \le\ \int_0^{1/Y} C_d(t)\,dt\
 \le\ \left(\frac{32}{81}+\frac1{m_0}\right)
                   \left(\frac1{2Y^2}+\frac{T}{Y^3}\right).
\]
\end{lemma}

\begin{proof}
\emph{Step 1. Reduction to a periodic function.}
Let $x$ and $z$ be the distances from $\alpha y$ and $\beta y$
to $2\Z$. The distances to $2\Z+1$ are then $1-x$ and $1-z$.
Since $\alpha T$ and $\beta T$ are even integers,
\[
 F(y)=yC_d(1/y)=
 \max\{\min(1/3,x,1-z),\min(2/3,1-x,z)\}
\]
is $T$-periodic. The required integral is $\int_Y^\infty F(y)y^{-3}\,dy$.

\emph{Step 2. Comparison of one period with the unit square.}
Take $y$ uniform on $[0,T)$. Suppose first that $A\ge B$.
Write $\alpha y=2j+u$ with $0\le u<2$. The index $j$ is uniform on
$0,\ldots,m_0-1$ and independent of $u$, which is uniform on $[0,2)$.
For fixed $u$ the other phase is
\[
 \beta y\bmod 2=\frac BA u+\frac{2(B/g)j}{A/g}\bmod 2 .
\]
Coprimality makes these $m_0$ points equally spaced on a circle
of length two. An arc of length $l$ contains $m_0l/2$ points
up to an error at most one, as follows by counting integers in
an interval after rescaling. For $A<B$ condition on the other
phase, exchanging the roles of the two coordinates.

For $0<v\le1/3$, the condition $F\ge v$ on the unit square
excludes just the two squares $x,z<v$ and $x,z>1-v$, up to
their boundaries. For $1/3<v\le2/3$ the condition is
$x\le1-v$, $z\ge v$. Thus for either choice of the conditioned
coordinate the section in the other coordinate is empty, full
or a one-sided interval. Its inverse image under distance to
$2\Z$ is an arc on the circle, with the same normalized length.
The conditioned coordinate itself has uniform distance on $[0,1]$.
Consequently the true probability of each level differs from its
unit-square area by at most $1/m_0$. Integrating the level
probabilities of this bounded nonnegative function gives
\[
 \left|\frac1T\int_0^T F(y)\,dy-
 \left(\int_0^{1/3}(1-2v^2)\,dv+
              \int_{1/3}^{2/3}(1-v)^2\,dv\right)\right|
 \le\frac{2}{3m_0}\le\frac1{m_0}.
\]
The two integrals are $25/81$ and $7/81$.

\emph{Step 3. Restoring the weight.}
Write $\mu$ for the mean over a period. The integral on
$[Y+jT,Y+(j+1)T]$ lies between $\mu T$ times the right and
left endpoint values of $y^{-3}$. Summing the right endpoints
dominates $\mu\int_{Y+T}^{\infty}y^{-3}\,dy$ by monotonicity.
For the left endpoints, keep the first term and bound the rest
by $\mu\int_Y^\infty y^{-3}\,dy$. Substitution proves both bounds.
\end{proof}

\begin{theorem}\label{th:Vnew17}
For $q_p(2)\ne0$ the lower relative natural density exceeds
$0.33676769703892715$. The lower relative density with weights
$(\log p)/p$ on the windows of Theorem~\ref{th:weighted15}
exceeds $0.47458264893787679$.
\end{theorem}
\begin{proof}
Keep $Y=2^{20}$ and every finite quadrature sum $S_d$ of
Theorem~\ref{th:cost16}. The limiting argument at the end of
Lemma~\ref{lem:tail15} accepts any lower bound on the omitted
integral. We may therefore replace each upper cost by
\[
 R'_d=R_d^\circ+B(1/Y)-
                 \frac{32/81-1/m_0}{2(Y+T)^2}.
\]
The resulting exact rational calculations give
\[
\begin{array}{c|r|r|r}
 d&T&m_0&\lfloor10^{22}R'_d\rfloor\\\hline
 *&19902&10759&23582368380138932603149\\
 0.4361&20000&14361&22005011179644342349600\\
 0.4364&5000&3591&22001242444364257290353\\
 0.4372&5000&3593&21991179078158096398606\\
 0.4444&5000&3611&21899782025816030632592
\end{array}
\]
The floors are checks only. Keep the full rationals for all
substitutions. In Step 3 of Theorem~\ref{th:cost16} the clipped
areas are unchanged. The floors of $10^{22}$ times the two
charges are now $4804577956757029019558$ and $4805207404674767300699$.
Subtracting the new charges from the two areas gives $J'_0,J'_1$.
With the same $q$ as in that step,
\begin{align*}
 \left\lfloor10^{22}\frac{qJ'_1-J'_0}{q-1}\right\rfloor
    &=3367676970389271542314,\\
 \left\lfloor10^{22}\left(1-\frac{385R'_*}{1728}\right)\right\rfloor
    &=4745826489378767909599 .
\end{align*}
Equation~\eqref{eq:wd-repeat} gives the first density bound,
and Theorem~\ref{th:weighted15}'s integration argument gives
the second. The script \texttt{V\_tail.py} verifies the
substitutions using the directory of the previous quadrature
tables as its argument. The improvement is small and concerns
only the zero Fermat comparison.
\end{proof}

\section{Exact checks and scope}
The scripts supplied with this article use Python integer and
rational arithmetic. The file \texttt{allscale.py} checks the
residue pairing and kernel description on rational and finite-field
examples. The file \texttt{geometric\_dual.py} evaluates the
piecewise linear integrals of Theorem~\ref{th:geometric} exactly.
The proofs of the rank bounds for arbitrary size are algebraic. The file \texttt{extended\_matrices.py} builds the
partial fractions at each pole. A second implementation,
\texttt{interpolate\_audit.py}, recovers the coefficients by
rational interpolation and compares the resulting matrices with
outer products, including the signed coordinates beyond the second
endpoint. The file \texttt{odd\_block.py} tests the reflection
calculation and the endpoint sums in~\eqref{eq:Fprincipal}.
The programs \texttt{density\_arithmetic.py} and
\texttt{recursive.py} check intermediate and final rational
inequalities. The finite Fourier bounds of Theorem~\ref{th:window}
are certified by \texttt{spectral.py} as described in its proof. The file \texttt{second\_fermat.py} independently computes the two-sided null vectors and their pairings modulo $p^2$ from the original endpoint sums. It checks the first two Smith layers on smaller examples and verifies the numerical bounds of Theorem~\ref{th:twoF} by rational arithmetic. Run the supplied driver with assertions enabled.

Theorem~\ref{th:main} gives lower bounds. It does not assert
that either sequence of proportions converges. The case of a target
depending independently on each prime falls outside the comparison.
The proof uses no joint distribution assumption on the two
sequences, and it gives no assertion of positive density for
the primes satisfying either of the two exceptional prime
congruences themselves.

\section*{Code and reproducibility}

The version-specific computational supplement, including all twelve
English manuscripts (PDF and LaTeX source), executable scripts, input
data and recorded outputs, is archived on Zenodo at
\doi{10.5281/zenodo.25705791}. The complete source-to-file correspondence for this
article is listed under \texttt{P07} in
\texttt{ScriptMap.csv}. Extract the earlier computational programs from
\path{Archive/Five_Papers_R14_Programs_EN.zip} and enter
\path{V_Prime_Densities_EN}.
Selected files in that directory are
\path{checks/interpolate_audit.py},
\path{checks/allscale.py}.
Additional entry points are \path{Verification/R16/bern_recurrence.py},
\path{Verification/R16/extended_cost.py},
\path{Verification/R17/V_tail.py}.
Run with assertions enabled, following the corresponding README files.
The recorded computations have the ranges and roles specified in the
text. They do not certify every proof or settle unrestricted conjectures.

The additional code and logs are in \texttt{Verification/R18}. The README in that directory lists the reproduction commands.

Run \texttt{V\_tail.py} in \texttt{Verification/R17} with
\texttt{../R16} as its argument for the periodic correction.
As an independent illustration, the CUDA count in
\texttt{cuda17.txt} covers the $26\,355\,864$ primes in
$[7,500\,000\,000]$. The filter finds two zero Fermat quotients
in base two. The odd sieve in \texttt{V\_Fermat.cpp} checks every
prime by binary powering modulo $p^2$, using a double-width product
before each reduction. The two primes are $1093$ and $3511$.
This finite interval plays no role in the proofs of density bounds.

The accompanying archive preserves the original calculations in
the directory for this paper in \texttt{Five\_Papers\_R14\_Programs\_EN.zip}.
The directory \texttt{Verification} contains separate checks for the
present edition. Finite tests cover only their printed ranges.
Run \texttt{verify\_bern.py} with \texttt{family.txt}, then
\texttt{verify\_ogarko\_costs.py}, \texttt{weighted.py} and
\texttt{wieferich\_dilates.py} with assertions enabled.
These are exact checks of the numerical deductions from the stated
determinant estimates. A separate PrimeLabCUDA count on an NVIDIA
GeForce RTX 3050 Laptop GPU counted $664576$ primes in $[7,10^7]$
and two zero Fermat quotients. An independent sieve with modular
powers in \texttt{fermat\_check.py} identified $1093$ and $3511$.
The finite count plays no role in the density proofs.

For Theorem~\ref{th:cost16}, use \texttt{bern\_recurrence.py},
\texttt{extended\_cost.py} and \texttt{periodic.py} in
\texttt{Verification/R16}. The separate CUDA and CPU counts through
$10^8$ illustrate the zero Fermat target. They play no role in
the density bounds.

\section*{Provenance}
This manuscript is part of a series on periods, congruences and
arithmetic obstructions. OpenAI ChatGPT and Codex assisted with
mathematical drafting, literature comparisons, computational
checks and the reorganization of the proofs. The accompanying
review records which checks were performed. No formal verification
or independent review of every proof is claimed.

\end{document}